\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{bm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={David Ganz},
  pdftitle={Monotone approximation of the permanent near the all-ones matrix: a sharp threshold, the partition principle and random formulas},
  pdfsubject={Monotone arithmetic circuits; approximation of permanents},
  pdfkeywords={monotone arithmetic circuits, permanent, hafnian, approximate counting, perfect matchings, lower bounds, random permutations}
}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{claim}{Claim}{Claims}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{problem}{Problem}{Problems}

\newcommand{\per}{\operatorname{per}}
\newcommand{\haf}{\operatorname{haf}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cF}{\mathcal{F}}

\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\title{Monotone approximation of the permanent\\near the all-ones matrix:\\
a sharp threshold, the partition principle and random formulas}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study monotone arithmetic circuits on boxes $[e^{-h},e^h]$ around the all-ones matrix, with $0<h\le1$. Our partition principle concerns weighted matchings on $rn$ vertices of a fixed-uniformity hypergraph. Each matching must miss at most a sufficiently small linear number of vertices, and for every partition into small parts the coefficient mass on matchings with few crossing edges must be exponentially small. A size-$s$ circuit approximating within factor $K$ then satisfies $\log K\ge cnh^2$ or $\log(s+1)\ge cnh-C\log(n+1)$. For fixed $K>1$ this gives the minimum-size law $\log s=\Theta(nh)$ for the permanent and related families when $A'_K/\sqrt n\le h\le1$, with $A'_K$ sufficiently large.

For the permanent at $h=A/\sqrt n$ with $A>0$ fixed, polynomial size suffices exactly when $A\le A_K$, where $M(A_K^2/2)=K^2$ and $M(X)=\min_{0\le q\le1}(e^{Xq}+e^{X(1-q^2)})/2$. Above $A_K$ the minimum size is $\exp(\Theta(\sqrt n))$, even on the all-ones matrix and sign inputs of rank at most two.

For weighted lists of permutation products, the minimum deterministic log length is $2nh+O_K(\log(n+1))$. When $nh^2\to\infty$, the minimum randomised log length for pointwise success probability $2/3$ is $nD(h)+O_K(\sqrt{nh^2})$, where $D(h)=h\coth h-1-\log(h/\sinh h)$. Under the same growth condition the rank-at-most-two randomised rate replaces $D(h)$ by $h\tanh h-\log\cosh h$. We also determine randomised circuit size up to constant factors on polynomially shrinking boxes. On every fixed positive box we obtain polynomial-size random monotone formulas and deterministic approximations with one output division for the permanent, the hafnian and complete directed Hamilton paths and cycles. For these four targets, even two distinct fixed positive weights force exponential size for deterministic monotone circuits.
\end{abstract}

\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Monotone computation and approximate counting}

The permanent $\per(x)=\sum_{\pi\in S_n}\prod_ix_{i\pi(i)}$ is the generating function of perfect matchings in a weighted bipartite graph. Computing it exactly is $\#$P-hard already for $0$--$1$ matrices \cite{valiant1979permanent}, and the permanent is complete for Valiant's algebraic class $\mathrm{VNP}$ over fields of characteristic other than two \cite{valiant1979completeness,burgisser2000}. Exact exponential-time algorithms include Ryser's formula \cite{ryser1963} and Glynn's variant \cite{glynn2010}; for recent improvements of exact arithmetic circuits for permanents and hafnians see \cite{curticapean2026}. Approximation is a different matter. For nonnegative matrices, the Markov chain algorithm of Jerrum, Sinclair and Vigoda \cite{jsv2004}, following Broder \cite{broder1986} and Jerrum and Sinclair \cite{jerrumsinclair1989}, (see also \cite{bsvv2008,sinclair1993,jerrum2003}) gives a fully polynomial randomised approximation scheme, building on the equivalence of approximate counting and sampling \cite{jvv1986} (compare Stockmeyer's approximate counting \cite{stockmeyer1985}). Deterministic algorithms achieve factor $e^n$ by matrix scaling \cite{lsw2000,kalantarikhachiyan1996}, improved to $2^n$ by Gurvits and Samorodnitsky \cite{gurvitssamorodnitsky2014} via Gurvits' approach to the van der Waerden conjecture \cite{gurvits2008,gurvits2005}, while Barvinok's random determinants give a simply exponential factor for permanents and mixed discriminants \cite{barvinok1999}, and $(1+\eps)$-approximation in quasi-polynomial time for matrices with entries in $[\delta,1]$ by Barvinok's method of polynomial interpolation in zero-free regions \cite{barvinok2016complex,barvinok2017hafnians,barvinok2016book}. Positive semidefinite permanents \cite{agos2017,yuanparrilo2022,ccg2017,meiburg2023}, permanents of random matrices with vanishing mean \cite{eldarmehraban2018}, and the role of permanents in boson sampling \cite{aaronsonarkhipov2013} are further directions of current interest.

The cited approximation algorithms permit operations such as subtraction, division or comparisons. This paper studies what can be done without them, by \emph{monotone arithmetic circuits}: straight-line programs with binary addition and multiplication and nonnegative real constants. For exact computation monotone circuits are well understood. Jerrum and Snir \cite{jerrumsnir1982} proved that every monotone circuit computing the permanent has size $2^{\Omega(n)}$, and Schnorr \cite{schnorr1976} and Valiant \cite{valiant1980negation} showed that monotone circuits can be exponentially weaker than general ones; see also Tiwari and Tompa \cite{tiwaritompa1994}, Shamir and Snir \cite{shamirsnir1980}, the separations of monotone $\mathrm{VP}$ and $\mathrm{VNP}$ by Yehudayoff \cite{yehudayoff2019} and Srinivasan \cite{srinivasan2020}, and the communication complexity approach of Chattopadhyay, Datta and Mukhopadhyay \cite{cdm2021}. In the Boolean setting the corresponding theory goes back to Razborov \cite{razborov1985permanent}, Alon and Boppana \cite{alonboppana1987} and Tardos \cite{tardos1988}; see \cite{jukna2012book} for a survey. Exact lower bounds for related restricted models include noncommutative formulas \cite{nisan1991} and multilinear formulas \cite{raz2009}; see \cite{shpilkayehudayoff2010} for the general landscape. The power of subtraction-free computation with division was studied by Fomin, Grigoriev and Koshevoy \cite{fgk2016,grigorievkoshevoy2016}, and approximation by tropical circuits, which model pure dynamic programming, by Jukna and Seiwert \cite{jukna2016tropical,juknaseiwert2020}. Hrube\v s \cite{hrubes2020} showed that strong lower bounds for monotone circuits computing $\eps$-perturbations of polynomials would imply general arithmetic lower bounds, which makes the interplay between monotonicity and approximation particularly delicate.

\subsection{The question}

Examples that motivate the model include importance sampling \cite{kkllm1993,rasmussen1994,chatterjeediaconis2018,beichlsullivan1999,cdhl2005}, the representation of counts as expected permanents of random nonnegative matrices \cite{barvinok2008tables} and dynamic programs that combine nonnegative products of weights. A monotone circuit avoids cancellation, though large degrees can still amplify input errors. Its outputs are partition functions with nonnegative weights, so that they can be composed with other counting procedures without loss of positivity. Finally, monotone approximation is a natural intermediate model between exact monotone computation, where exponential lower bounds are classical, and general approximation, where polynomial algorithms exist.

We ask: \emph{how large must a monotone circuit be that approximates $\per(x)$ within a factor $K$ for all $x$ in the box $\cB_h=[e^{-h},e^h]^{n\times n}$?} For $h=0$ the constant $n!$ is exact, and for $h\le(\log K)/n$ a constant suffices. For every fixed $h>0$, even a constant-factor approximation requires exponential size. The transition as $h$ decreases with $n$ depends on the factor. Our upper bounds are nonuniform.

\subsection{Main results: deterministic circuits}

Our main structural result applies to a large class of matching polynomials. Let $P$ be a polynomial with nonnegative coefficients supported on matchings of an $r$-uniform hypergraph on $rn$ points, with $r\ge2$ fixed, and let $M$ be a random matching drawn with probability proportional to its coefficient. We say that $P$ satisfies the \emph{partition hypothesis} if, for every partition of the points into parts of size at most $\alpha rn$, the probability that fewer than $\rho n$ edges of $M$ cross the partition is at most $e^{-\lambda n}$ (\cref{def:partition}).

\begin{itemize}
\item \textbf{\Cref{thm:A} (partition principle).} For $0<h\le1$, if $P$ satisfies the partition hypothesis with fixed parameters, every matching in its support misses at most $\delta n$ vertices for a sufficiently small $\delta>0$ depending on these parameters and $r$, and a monotone circuit of size $s$ approximates $P$ within factor $K$ on the grid $\cD_h^E$ of \cref{sec:principle} (three values for graphs), then
\[
\log K\ge cnh^2\qquad\text{or}\qquad\log(s+1)\ge cnh-C\log(n+1).
\]
\end{itemize}

The circuit need not be homogeneous, multilinear or of bounded degree. For the complete families in \cref{thm:distortion}, polynomial-size circuits achieve $\log K=O(nh^2)$ (\cref{thm:distortion}), and sampling achieves any factor $1+\eps$ with size $e^{O(nh+\log(n+1))}$ for polynomially many variables (\cref{thm:sampling}). A simple min-entropy condition implies the partition hypothesis (\cref{prop:counting}); it holds for the permanent, the hafnian, multidimensional permanents \cite{taranenko2016}, Hamilton paths and cycles of dense digraphs \cite{bangjensengutin2009}, perfect matchings of complete hypergraphs, and many other families (\cref{ex:families}). For all of these we obtain:

\begin{itemize}
\item \textbf{\Cref{thm:sizelaw} (size law).} For families satisfying the partition hypothesis with fixed parameters, $o(n)$ missed vertices and polynomially many variables, and for fixed $K>1$, the minimum size of a monotone circuit approximating $P$ within factor $K$ on $\cB_h$ satisfies $\log s=\Theta_K(nh)$ for $A'_K/\sqrt n\le h\le1$, with $A'_K$ sufficiently large depending also on the family parameters.
\end{itemize}

At $h\asymp n^{-1/2}$ the two alternatives of \cref{thm:A} meet, and for the permanent we determine the transition exactly.

\begin{itemize}
\item \textbf{\Cref{thm:C} (critical constant).} Fix $A>0$ and $K>1$. Let $h=A/\sqrt n$, $X=A^2/2$ and $M(X)=\min_{0\le q\le1}\frac12(e^{Xq}+e^{X(1-q^2)})$, and let $A_K$ solve $M(A_K^2/2)=K^2$. If $A\le A_K$, monotone circuits of polynomial size approximate $\per$ within factor $K$ on $\cB_h$. If $A>A_K$, the minimum size is $\exp(\Theta(\sqrt n))$, and this holds already on the all-ones matrix together with the sign inputs of rank at most two $e^{hs_it_j}$.
\end{itemize}

For example $A_2=2.12416825\ldots$ (\cref{tab:AK}). The function $M$ has a simple meaning, explained in \cref{ssec:heuristics}: for an input with doubly centred logarithm of row, column and interaction mean squares $R,C,W$, after removing the grand mean and the factor $n!$, the logarithm of the permanent is approximately $\frac n2\cdot$(interaction variance), while an estimator built from a random fraction $q$ of the rows incurs an additional variance $qR+(1-q^2)C$ from rows and columns. The lower bound shows that no circuit of size $\exp(o(\sqrt n))$ can do better than balancing these two errors in the worst case; the upper bound realises the balance by averaging, over a random $m$-subset $Y$ of rows with $m\approx qn$, the elementary symmetric polynomial $e_m$ of the inside column averages times the product of the outside row averages. Proving that this estimator attains the threshold \emph{including} the endpoint $A=A_K$ requires a second-order analysis of cumulants (\cref{lem:cumulant,lem:insidecumulants}) via a zero-free region in the spirit of Barvinok \cite{barvinok2016complex}, a boundary correction of order $\log(n)/n$ (\cref{ssec:boundary}), and a derandomisation by Carath\'eodory's theorem \cite{caratheodory1911}. The lower bound combines a cut-norm argument, independent rounding, a flow orientation based on the max-flow min-cut theorem \cite{fordfulkerson1956,hall1935} and an extremal inequality for maxima of exchangeable variables (\cref{lem:extremal}).

The proofs reduce to a small number of test inputs, and in \cref{sec:corners} we show how far this can be pushed: an upper estimate at the corners and a lower estimate at the centre suffice (\cref{thm:corner}); sign matrices of rank at most two together with the centre force the size law above a sufficiently large multiple of $n^{-1/2}$, for the permanent and for sparse averages of random permutations (\cref{thm:ranktwo}); and on the principal block matrices $aJ+(b-a)\one_S\one_S^{\mathsf T}$ the permanent is easy for monotone circuits, while adding the single input $J$ makes it exponentially hard, although circuits with subtraction remain linear (\cref{thm:principal}). We also deduce that small signed circuits must have exponentially large cancellations (\cref{cor:cancel}) and that unbiased mixtures of small circuits need linearly many random bits (\cref{cor:mixtures}).

In \cref{sec:applications} we apply the partition principle to sparse and structured hosts.

\begin{itemize}
\item \textbf{\Cref{thm:cubic} (cubic threshold).} Perfect matchings of bipartite graphs of maximum degree two have linear exact monotone circuits, while there are cubic bipartite graphs (random superpositions of three perfect matchings, with local sparsity and few short cycles) for which the alternative of \cref{thm:A} holds.
\item \textbf{\Cref{thm:paths} (Hamilton paths and cycles).} The alternative holds for Hamilton paths and cycles in regular tournaments, by the counting theorems of Cuckler \cite{cuckler2007} and Ferber, Krivelevich and Sudakov \cite{fks2017} (compare \cite{thomassen1985,glebovkrivelevich2013}), and in sparse digraphs of degree three and large girth, also for paths of all lengths close to $N$.
\end{itemize}

A collision theorem (\cref{thm:collision}) extends the size law to families with bounded multiplicities, and gives it for rectangular permanents, regular spanning templates, Latin squares and partial Latin squares, and simple $t$-designs of every fixed index; the last case uses Keevash's counting theorem for designs \cite{keevash2018counting,keevash2014existence} and, for Steiner triple systems, the upper bound of Linial and Luria \cite{linialluria2013} on Wilson's conjecture \cite{wilson1974}.

\subsection{Main results: randomised and other relaxed models}

The lower bounds above concern one deterministic circuit that is accurate everywhere. In the second part of the paper we ask how much is gained by relaxing the quantifiers.

\begin{itemize}
\item \textbf{\Cref{thm:lists} (permutation lists).} Fix $K>1$. For weighted lists of permutation products the minimum deterministic log lengths on the full box and on its rank-at-most-two subset are $2nh$ and $n(h-\log\cosh h)$, respectively, up to $O_K(\log(n+1))$. When $nh^2\to\infty$, the corresponding randomised log lengths for pointwise success probability $2/3$ are $nD(h)$ and $nI(h)$ up to $O_K(\sqrt{nh^2})$, where $D(h)=h\coth h-1-\log(h/\sinh h)$ and $I(h)=h\tanh h-\log\cosh h$ (\cref{cor:listwindow}).
\end{itemize}

The randomised rate is the worst-case relative entropy cost of importance sampling, in the sense of Chatterjee and Diaconis \cite{chatterjeediaconis2018}; the proof of uniformity over the box rests on the van der Waerden inequality \cite{egorychev1981,falikman1981} and on Br\'egman's theorem \cite{schrijver1978,radhakrishnan1997}, and the rank-two rate on a mutual information inequality for rank-two tables (\cref{lem:binaryMI}).

\begin{itemize}
\item \textbf{\Cref{thm:onepermutation} and \cref{thm:criticalrandom} (critical scale).} At $h=c/\sqrt n$ the optimally weighted single random permutation product has limiting worst-case success probability $2\Phi(\log K/c)-1$ when $c^2\le\log K$; for $K=2$ the threshold for success probability $2/3$ is $c_*=\log2/\Phi^{-1}(5/6)=0.71648\ldots$. The optimal worst-case number of queries is $\Theta(n)$ at this scale.
\item \textbf{\Cref{thm:shrinking} (shrinking boxes).} For $h\le n^{-\eps}$ the minimum size of a randomised monotone circuit is $\Theta(1+n^2h^2+\log(1+d_*))$, $d_*=\max(0,n-\log K/h)$.
\end{itemize}

Thus for $n^{-1/2}\ll h\le n^{-\eps}$ with fixed $0<\eps<1/2$ deterministic circuits need size $e^{\Theta(nh)}$, randomised lists need length $e^{\Theta(nh^2)}$, and randomised circuits need only size $\Theta(n^2h^2)$. On a fixed box all three relaxations are polynomial:

\begin{itemize}
\item \textbf{\Cref{thm:separation} (four models).} On $[1,B]^{n\times n}$ with $B>1$ fixed, deterministic monotone circuits need size $e^{\Omega(n)}$; random monotone formulas of polynomial size and logarithmic depth have mean exactly $\per$ and succeed pointwise (\cref{thm:randomformulas}); a polynomial list of formulas with $O(\log n)$ random bits succeeds pointwise; and a single division at the output gives a deterministic polynomial-size approximation on the whole box (\cref{thm:onedivision}).
\end{itemize}

The random formulas are based on a recursive balanced split of rows and columns. Their second moment is controlled by \emph{freezing}: a weighted random permutation can be exposed as a random set of frozen edges followed by a uniform completion, which turns the second moment into a counting problem for cycles (\cref{lem:multiway,lem:split}). The one-division construction uses a ratio of consecutive elementary symmetric polynomials, a ``positive median'' that is insensitive to a small fraction of arbitrarily large outliers (\cref{lem:esym}). We also show that rare failures necessarily dominate the mean of any small list (\cref{cor:overshoot}) and that the denominator of any one-division approximation with a subexponential-size numerator must have degree $\Omega(n)$ (\cref{prop:denominator}); the latter is related to Strassen's classical elimination of divisions \cite{strassen1973}.
The same three upper bounds hold for the hafnian on a fixed positive box (\cref{thm:hafsplit}). In this case a split must keep matched vertices together. The proof controls the sizes of the paths remaining after freezing, then estimates how many unions of paths have the required size. Directed Hamilton paths and cycles admit a related construction using a fractional moment (\cref{thm:tours}). For these targets and both perfect matching polynomials, two fixed positive weights already imply the deterministic lower bound without any restriction on degree (\cref{thm:twodense}).
\subsection{Methods and related work}

\paragraph{Sign tests and partitions.} The lower bounds are based on a two-scale analysis of the monomial distribution of a circuit. Random vertex signs detect monomials that use some vertex more or less than once, at cost $h^2$ per defect (\cref{lem:signtest}); this is a form of the second-moment method \cite{alonspencer2008,paleyzygmund1932}. A balanced product decomposition of the circuit, of the kind introduced by Hyafil \cite{hyafil1979}, Valiant, Skyum, Berkowitz and Rackoff \cite{vsbr1983} and Jerrum and Snir \cite{jerrumsnir1982} (compare Brent's depth reduction for formulas \cite{brent1974}), then attaches a fixed vertex partition to most of the mass of each product, and suppressing the crossing edges detects this partition at cost $h$ per crossing edge. The partition hypothesis is a robust version of the entropy counting that underlies the exact lower bound of Jerrum and Snir. The design applications use entropy and projection inequalities \cite{coverthomas2006,cgfs1986,loomiswhitney1949}.

\paragraph{Permutation statistics.} The critical constant is governed by the joint fluctuations of permutation sums $\sum_iz_{i\pi(i)}$, whose central limit theory goes back to Hoeffding \cite{hoeffding1951} and Bolthausen \cite{bolthausen1984}; we use exact variance and third moment formulas, bounded differences for random permutations \cite{mcdiarmid1989,azuma1967,hoeffding1963,blm2013}, Stein's method of exchangeable pairs \cite{stein1986,cgs2011,cdm2005}, and methods related to concentration inequalities of Chatterjee \cite{chatterjee2007} and Talagrand \cite{talagrand1995}. The cumulant expansion in the critical window relies on a zero-free region in the style of Barvinok \cite{barvinok2016complex,barvinok2016book}, in the tradition of the Lee--Yang and Heilmann--Lieb theorems on zeros of partition functions \cite{leeyang1952,heilmannlieb1972}, and on the Borel--Carath\'eodory inequality \cite{lang1999}; compare the zero-free regions used in deterministic counting by Patel and Regts \cite{patelregts2017}, Peters and Regts \cite{peters2019} and Barvinok and Sober\'on \cite{barvinoksoberon2017}. Sharp computational thresholds for counting are known in other settings, notably at the uniqueness threshold for the hard-core model \cite{weitz2006,sly2010}; the threshold of \cref{thm:C} is of a different nature, concerning a restricted model of computation rather than computational intractability. Asymptotics of permanents of doubly stochastic and nearly constant matrices \cite{mccullagh2014,schrijver1998,voorhoeve1979} and of the matching polynomial \cite{godsil1981,heilmannlieb1972} are also relevant.

\paragraph{Counting structures.} The applications rely on lower bounds for the number of perfect matchings and Hamilton cycles: Br\'egman's and Schrijver's theorems \cite{schrijver1978,schrijver1998}, Cuckler's theorem \cite{cuckler2007} and its extension by Ferber, Krivelevich and Sudakov \cite{fks2017}, Glebov and Krivelevich \cite{glebovkrivelevich2013}, and, for designs, Keevash \cite{keevash2014existence,keevash2018counting}, Glock, K\"uhn, Lo and Osthus \cite{gklo2023}, Linial and Luria \cite{linialluria2013} and Kwan's theorem on perfect matchings in random Steiner triple systems \cite{kwan2020}. For random cubic graphs we use three independent permutations (compare the configuration model \cite{bollobas1980,wormald1999,bollobas2001,jlr2000} and expansion properties \cite{hlw2006}). Asymptotic hypergraph matchings go back to Pippenger and Spencer \cite{pippengerspencer1989} while \cite{kuhnosthus2012} surveys methods for directed Hamilton cycles. Brukhman's recent proof of Thomass\'e's conjecture on long directed paths \cite{brukhman2026}, building on Cheng and Keevash \cite{chengkeevash2024}, is discussed in \cref{sec:applications}.

\paragraph{Randomised models.} Lower bounds for randomised algorithms follow the two-point method for sampling algorithms \cite{ceg1995} and use Pinsker's and Hoeffding's inequalities \cite{coverthomas2006,hoeffding1963}. The permanent estimates in \cref{sec:lists} use the Sinkhorn scaling \cite{sinkhorn1964,sinkhornknopp1967,idel2016} and the van der Waerden bound with its recent refinement by Gurvits and Leake \cite{gurvitsleake2026}. For a uniform error estimate in the list rates we use the version of McCullagh's permanent asymptotics \cite{mccullagh2014}, that Divoux and Wang used to determine the maximum number of Hamilton cycles in a tournament \cite{divouxwang2026}.

\subsection{Organisation}

\Cref{sec:prelim} collects the model and the probabilistic tools. \Cref{sec:principle} proves the partition principle, and \cref{sec:dense} derives the size law. \Cref{sec:critical,sec:lower,sec:upper} treat the critical window. \Cref{sec:corners} studies restricted test sets and \cref{sec:applications} the applications to sparse and structured hosts. \Cref{sec:lists,sec:shrinking,sec:formulas} treat randomised and other relaxed models. Open problems are collected in \cref{sec:open}. \Cref{app:formulas} gives exact formulas on two-type sign matrices and \cref{app:numerics} describes the numerical checks.

\paragraph{Conventions.} Logarithms are natural. $P_n=\per/n!$, so that $P_n(\one)=1$. Constants $c,C$ may change from line to line and depend only on the indicated parameters. For a polynomial $F$ with nonnegative coefficients, $\mu_F$ denotes its normalised coefficient distribution (\cref{ssec:sampling}). We write $\cB_h=[e^{-h},e^h]^E$ for the box of radius $h$ and $\one$ for the all-ones point.

\section{Preliminaries}\label{sec:prelim}

\subsection{The computational model}\label{ssec:model}

A \emph{monotone arithmetic circuit} over a set of variables $\{x_e:e\in E\}$ is a directed acyclic graph whose sources are labelled by variables or by nonnegative real constants and whose internal nodes (gates) have fan-in two and are labelled $+$ or $\times$. The \emph{size} of a circuit is its number of nodes, inputs included. Every node computes a polynomial with nonnegative coefficients, and the polynomial $F$ computed at a designated output node is the \emph{output}. Since there is no cancellation, $F$ is a well defined element of $\R_{\ge0}[x_e:e\in E]$; its degree can be as large as $2^{s}$ but its support is finite. Circuits in this model are sometimes called nonnegative or subtraction-free straight-line programs \cite{jerrumsnir1982,schnorr1976,valiant1980negation,fgk2016}; the exact version of the model is surveyed in \cite{shpilkayehudayoff2010,jukna2012book}.

Let $P\in\R_{\ge0}[x]$ be nonzero, let $\cD\subseteq(0,\infty)^E$ and let $K\ge1$. We say that $F$ \emph{approximates $P$ within factor $K$ on $\cD$} if
\begin{equation}\label{eq:approx}
K^{-1}P(x)\le F(x)\le KP(x)\qquad\text{for every }x\in\cD .
\end{equation}
Unless a randomised pointwise guarantee is specified, approximation is \emph{simultaneous}: one deterministic circuit must satisfy \eqref{eq:approx} at all points of $\cD$ at once. The main domains are the boxes
\[
\cB_h=\cB_h(E)=[e^{-h},e^{h}]^{E},\qquad 0<h\le1,
\]
and finite subsets of them. Writing $x_e=e^{w_e}$ we pass freely between multiplicative inputs $x\in\cB_h$ and additive inputs $w\in[-h,h]^E$. The \emph{logarithmic distortion} of $F$ relative to $P$ on $\cD$ is $\sup_{x\in\cD}\abs{\log(F(x)/P(x))}$; approximation within factor $K$ means distortion at most $\log K$.

For a square matrix $x=(x_{ij})_{i,j=1}^n$ the permanent is $\per(x)=\sum_{\pi\in S_n}\prod_{i=1}^n x_{i\pi(i)}$. We write
\[
P_n(x)=\frac{\per(x)}{n!}=\E_\pi\prod_{i=1}^nx_{i\pi(i)},
\]
the expectation being over a uniformly random permutation $\pi$. Then $P_n(\one)=1$ for the all-ones matrix $\one=J_n$. The hafnian of a symmetric $2n\times 2n$ matrix is $\haf(x)=\sum_{M}\prod_{\{i,j\}\in M}x_{ij}$, summed over perfect matchings $M$ of $K_{2n}$.

The upper bounds in this paper are nonuniform existence statements. The circuits use real constants that depend on $n$ (and on the parameters $h$, $K$) but not on the input. Since every circuit constant is nonnegative, any construction remains inside the model after rescaling by a positive constant.

\subsection{Coefficient sampling}\label{ssec:sampling}

For $F=\sum_af_ax^a$ with $f_a\ge0$ and $F(\one)>0$ let $\mu_F$ be the probability distribution on exponent vectors given by $\mu_F(a)=f_a/F(\one)$. We call a random vector with law $\mu_F$ a \emph{monomial of $F$}. The following facts are used constantly.

\begin{lemma}\label{lem:sampling}
Let $F,G$ have nonnegative coefficients and $F(\one),G(\one)>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $w\in\R^E$, $F(e^w)/F(\one)=\E_{a\sim\mu_F}e^{\langle a,w\rangle}$. In particular
\[
\log\frac{F(e^w)}{F(\one)}\ \ge\ \E_{a\sim\mu_F}\langle a,w\rangle .
\]
\item If $a\sim\mu_F$ and $b\sim\mu_G$ are independent then $a+b\sim\mu_{FG}$.
\item $\mu_{F+G}$ is the mixture of $\mu_F$ and $\mu_G$ with weights $F(\one)/(F+G)(\one)$ and $G(\one)/(F+G)(\one)$.
\item The function $w\mapsto\log F(e^w)$ is convex on $\R^E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is the definition, followed by Jensen's inequality. For (ii), $[x^c](FG)=\sum_{a+b=c}f_ag_b$ and $(FG)(\one)=F(\one)G(\one)$; this remains valid when several pairs $(a,b)$ give the same $c$. (iii) is immediate. (iv) is H\"older's inequality: $\log\sum_af_ae^{\langle a,w\rangle}$ is a log-sum-exp of affine functions.
\end{proof}

We also need separate convexity in the multiplicative coordinates.

\begin{lemma}\label{lem:multiaffine}
\begin{enumerate}[label=\textup{(\roman*)}]
\item A polynomial $F$ with nonnegative coefficients is convex in each variable $x_e$ separately on $(0,\infty)^E$.
\item A multiaffine function $\Phi$ \textup{(}affine in each variable separately\textup{)} on a box $\prod_e[\alpha_e,\beta_e]$ attains its minimum and maximum at vertices. Every value $\Phi(x)$ is a convex combination of vertex values with weights $\prod_e\theta_e(x_e)$, $\theta_e(x_e)\in\{(\beta_e-x_e)/(\beta_e-\alpha_e),(x_e-\alpha_e)/(\beta_e-\alpha_e)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\partial^2F/\partial x_e^2$ has nonnegative coefficients. (ii) Interpolate linearly in one variable at a time.
\end{proof}

\subsection{Exponential moments}\label{ssec:moments}

We use the following standard estimates; see \cite{hoeffding1963,azuma1967,mcdiarmid1989,blm2013,alonspencer2008}.

\begin{lemma}[Hoeffding's lemma]\label{lem:hoeffding}
If $Y$ takes values in an interval of length $a$ then $\log\E e^{\lambda(Y-\E Y)}\le\lambda^2a^2/8$ for every real $\lambda$. More generally, if $(Y_k)_{k\le N}$ is a martingale difference sequence with respect to a filtration $(\cF_k)$ and, conditional on $\cF_{k-1}$, $Y_k$ lies in an interval of length $a_k$, then $\log\E e^{\lambda\sum_kY_k}\le\lambda^2\sum_ka_k^2/8$.
\end{lemma}

\begin{proof}
For the first claim, $\psi(\lambda)=\log\E e^{\lambda(Y-\E Y)}$ satisfies $\psi(0)=\psi'(0)=0$ and $\psi''(\lambda)$ is the variance of $Y$ under the exponentially tilted law, which is at most $a^2/4$ because the tilted law is still supported on an interval of length $a$. The martingale statement follows by conditioning successively, starting from the last increment.
\end{proof}

A \emph{transposition} of a permutation $\pi\in S_N$ is a permutation $\pi\circ(k\,l)$. We say that $f:S_N\to\R$ has \emph{transposition sensitivity} at most $c$ if $\abs{f(\pi)-f(\pi\circ\tau)}\le c$ for all $\pi$ and all transpositions $\tau$.

\begin{lemma}[permutation exposure]\label{lem:exposure}
Let $f:S_N\to\R$ have transposition sensitivity at most $c$ and let $\pi$ be uniform. Then
\[
\E f(\pi)\le\log\E e^{f(\pi)}\le\E f(\pi)+\frac{Nc^2}8 .
\]
The same holds for functions of several independent uniform permutations of total length $N$, if changing any one of them by a transposition changes $f$ by at most $c$.
\end{lemma}

\begin{proof}
The left inequality is Jensen's inequality. For the right inequality, reveal $\pi(1),\pi(2),\dots,\pi(N)$ one at a time and let $Y_k$ be the increments of the Doob martingale $\E[f(\pi)\mid\pi(1),\dots,\pi(k)]$. Fix $\pi(1),\dots,\pi(k-1)$ and two admissible values $u\neq u'$ of $\pi(k)$. Swapping the values $u$ and $u'$ in a completion is a bijection between completions with $\pi(k)=u$ and with $\pi(k)=u'$, and it changes $f$ by at most $c$ since it is a transposition (applied on the value side, $\pi\mapsto(u\,u')\circ\pi=\pi\circ(\pi^{-1}(u)\,\pi^{-1}(u'))$). Hence the conditional range of $Y_k$ has length at most $c$, and \cref{lem:hoeffding} applies.
\end{proof}

The lemma is a form of the method of bounded differences for random permutations \cite{mcdiarmid1989}; see also \cite{chatterjee2007,talagrand1995} for sharper concentration of permutation statistics. We also use the multiplicative Chernoff bound \cite{chernoff1952,jlr2000}: if $Y_1,\dots,Y_T$ are independent with values in $[0,1]$ and common mean $\mu$, then for $0<\eps\le1$,
\begin{equation}\label{eq:chernoff}
\Pr\Bigl\{\Bigl|\frac1T\sum_{t\le T}Y_t-\mu\Bigr|>\eps\mu\Bigr\}\le 2\exp(-T\eps^2\mu/3).
\end{equation}
For $[0,1]$-valued variables this follows from the Bernoulli case, because the exponential moment of such a variable is bounded by that of a Bernoulli variable with the same mean (the chord of the convex function $y\mapsto e^{\lambda y}$ through the endpoints dominates it on $[0,1]$).

\subsection{Permutation sums}\label{ssec:permsums}

Let $a=(a_{ij})$ be a real $n\times n$ array and $S=\sum_ia_{i\pi(i)}$ for uniform $\pi$. Decompose
\begin{equation}\label{eq:anova}
a_{ij}=\mu+r_i+c_j+w_{ij},\qquad\sum_ir_i=\sum_jc_j=0,\quad\sum_iw_{ij}=\sum_jw_{ij}=0 ,
\end{equation}
into grand mean, centered row and column means and the doubly centered remainder. These components are orthogonal in $\R^{n\times n}$, so $\frac1{n^2}\sum_{ij}a_{ij}^2=\mu^2+R+C+W$ with
\[
R=\frac1n\sum_ir_i^2,\qquad C=\frac1n\sum_jc_j^2,\qquad W=\frac1{n^2}\sum_{ij}w_{ij}^2 .
\]
Since $\sum_ir_i=\sum_jc_j=0$, the sum $S$ equals $n\mu+\sum_iw_{i\pi(i)}$. The classical computation of Hoeffding \cite{hoeffding1951} gives $\E S=n\mu$ and
\begin{equation}\label{eq:permvar}
\Var S=\frac{1}{n-1}\sum_{ij}w_{ij}^2 .
\end{equation}
We shall also need the third central moment,
\begin{equation}\label{eq:permthird}
\kappa_3(S)=\E(S-\E S)^3=\frac{n}{(n-1)(n-2)}\sum_{ij}w_{ij}^3\qquad(n\ge3).
\end{equation}
To prove \eqref{eq:permthird}, write $V=S-\E S=\sum_iw_{i\pi(i)}$ and expand $\E V^3$ as a sum over ordered triples of rows $(i,i',i'')$; the corresponding columns form a uniformly random ordered triple of columns, distinct whenever the rows are. Triples with all three rows equal contribute $\frac1n\sum_{ij}w_{ij}^3$. For a triple with exactly two equal rows, say $i=i''\neq i'$, the zero row sums give
\[
\E\bigl[w_{i\pi(i)}^2w_{i'\pi(i')}\bigr]=\frac1{n(n-1)}\sum_jw_{ij}^2\sum_{j'\neq j}w_{i'j'}=-\frac1{n(n-1)}\sum_jw_{ij}^2w_{i'j},
\]
and summing over $i'\ne i$ with the zero column sums yields $\frac1{n(n-1)}\sum_jw_{ij}^3$; the three choices of the repeated pair contribute $\frac{3}{n(n-1)}\sum_{ij}w_{ij}^3$. For three distinct rows we have
\[
\sum_{\substack{i,i',i''\\ \text{distinct}}}\ \sum_{\substack{j,j',j''\\ \text{distinct}}}w_{ij}w_{i'j'}w_{i''j''}
=\sum_{i\neq i'}\sum_{j\neq j'}w_{ij}w_{i'j'}\bigl(w_{ij}+w_{i'j}+w_{ij'}+w_{i'j'}\bigr),
\]
obtained by summing first over $j''\notin\{j,j'\}$ and then over $i''\notin\{i,i'\}$ using the zero margins. Each of the four terms on the right equals $\sum_{ij}w_{ij}^3$ after two further applications of the zero margins, so the distinct triples contribute $\frac{4}{n(n-1)(n-2)}\sum w^3$. Altogether
\[
\kappa_3(S)=\sum_{ij}w_{ij}^3\Bigl(\frac1n+\frac3{n(n-1)}+\frac4{n(n-1)(n-2)}\Bigr)=\frac{n}{(n-1)(n-2)}\sum_{ij}w_{ij}^3 .
\]
The variance formula \eqref{eq:permvar} follows in the same way from the two cases of equal and distinct rows. Both identities were also checked by exhaustive enumeration over all permutations, for random arrays with $3\le n\le7$ (\cref{app:numerics}).

The permutation central limit theorem of Hoeffding \cite{hoeffding1951} (with the Berry--Esseen rate of Bolthausen \cite{bolthausen1984}; see also \cite{cgs2011,stein1986}) states that $(S-\E S)/\sqrt{\Var S}$ is asymptotically normal under a Lindeberg-type condition. We shall need instead the exponential moment expansion of \cref{lem:cumulant} below, which we derive from a zero-free region in the spirit of Barvinok \cite{barvinok2016complex,barvinok2017hafnians,barvinok2016book}.

\subsection{Permanent inequalities}\label{ssec:perineq}

We recall the facts about permanents used below; see \cite{vanlintwilson2001,minc1963,ryser1963}. For an $n\times n$ doubly stochastic matrix $D$, the van der Waerden bound proved by Egorychev and Falikman \cite{egorychev1981,falikman1981} states $\per D\ge n!/n^n$; Gurvits \cite{gurvits2008} gave a proof via stable polynomials, and the recent work of Gurvits and Leake \cite{gurvitsleake2026} identifies the unique minimisers in a general setting. For a $0$--$1$ matrix with positive row sums $d_1,\dots,d_n$, Br\'egman's theorem \cite{bregman1973} (Minc's conjecture) gives $\per A\le\prod_i(d_i!)^{1/d_i}$; see Schrijver \cite{schrijver1978} and Radhakrishnan \cite{radhakrishnan1997} for short proofs. Schrijver \cite{schrijver1998} and Voorhoeve \cite{voorhoeve1979} proved lower bounds for regular bipartite graphs. Every matrix with positive entries can be brought to doubly stochastic form by positive diagonal scaling (Sinkhorn \cite{sinkhorn1964,sinkhornknopp1967}; see the review \cite{idel2016}); this scaling is the basis of the deterministic $e^n$-approximation of Linial, Samorodnitsky and Wigderson \cite{lsw2000} and of the improvements of Gurvits and Samorodnitsky \cite{gurvitssamorodnitsky2014}. For a positive matrix in $\cB_h$ the van der Waerden inequality and the elementary bound $\per D\le1$ for doubly stochastic $D$ already give $\per(x)$ within a factor $e^{n}$ of a product of scaling factors; the point of the present paper is the much finer regime in which the factor is a constant and $h\to0$.

We use repeatedly the elementary estimate $n!\ge(n/e)^n$, and the following consequence of Br\'egman's theorem for the number of matchings in a bipartite graph: a bipartite graph with parts of size $n$ and maximum degree $\Delta\ge1$ has at most $(\Delta!)^{n/\Delta}$ perfect matchings.

\subsection{The homogeneous product decomposition}\label{ssec:decomp}

The structural engine behind all lower bounds is a balanced product decomposition of the kind introduced for exact monotone computation by Jerrum and Snir \cite{jerrumsnir1982} and for depth reduction by Hyafil \cite{hyafil1979} and Valiant, Skyum, Berkowitz and Rackoff \cite{vsbr1983}; compare also Shamir and Snir \cite{shamirsnir1980} and the monotone depth lower bounds of Tiwari and Tompa \cite{tiwaritompa1994}.

\begin{lemma}[homogeneous product decomposition]\label{lem:decomp}
For every $\beta\in(0,1)$ there is $C_0=C_0(\beta)$ with the following property. Let $F$ be computed by a monotone circuit of size $s$, let $n\ge 4/\beta$ and let $F_{[n/2,2n]}$ be the sum of the homogeneous components of $F$ of degrees in $[n/2,2n]$. Then
\begin{equation}\label{eq:decomp}
F_{[n/2,2n]}=\sum_{t=1}^{T}\ \prod_{k=1}^{j_t}g_{t,k},\qquad T\le\bigl((s+1)(n+1)\bigr)^{C_0},\quad j_t\le J:=\lceil 4/\beta\rceil+1,
\end{equation}
where every $g_{t,k}$ is a nonzero homogeneous polynomial with nonnegative coefficients of degree at most $\beta n$. Moreover, when $\beta<1/2$ the factors can be ordered so that the first factor $g_{t,1}$ of every term has degree in $(\beta n/2,\beta n]$.
\end{lemma}

\begin{proof}
\emph{Homogenisation.} Replace each node $u$ of the circuit by nodes $u^{(0)},\dots,u^{(2n)}$ computing the homogeneous components of degree $0,\dots,2n$ of the polynomial at $u$. For a sum gate $u^{(d)}=v^{(d)}+v'^{(d)}$, for a product gate $u^{(d)}=\sum_{i+i'=d}v^{(i)}v'^{(i')}$, and inputs are split in the obvious way. Since there is no cancellation this computes the true homogeneous components. The new circuit $\Phi$ is homogeneous (every node computes a homogeneous polynomial, possibly zero), has nonnegative constants and has size $S\le c(s+1)(n+1)^2$ for an absolute constant $c$. Delete nodes computing the zero polynomial.

\emph{One round of splitting.} Let $g$ be a node of a homogeneous monotone circuit $\Psi$ of size $S'$, of degree $d>\beta n$. Define a set of \emph{descent paths} from $g$: at a sum node continue to both children (which have the same degree), at a product node continue to the child of larger degree (ties broken by a fixed rule), and stop at the first node of degree at most $\beta n$. A sum node never stops a path, since its children have its own degree, which exceeds $\beta n$; hence every path stops at a node $v$ reached through a product node $u$ of degree $>\beta n$, and $\deg v\ge\deg u/2>\beta n/2$. Let $\mathcal V$ be the set of stopping nodes, and for $v\in\mathcal V$ let $\mathrm{ctx}_v$ be the sum, over all descent paths from $g$ to $v$, of the product of the siblings left behind at the product nodes along the path. By induction along the paths,
\[
g=\sum_{v\in\mathcal V}g_v\cdot\mathrm{ctx}_v ,
\]
where $g_v$ is the polynomial computed at $v$; each $\mathrm{ctx}_v$ is homogeneous of degree $d-\deg v<d-\beta n/2$ with nonnegative coefficients. All contexts are computed simultaneously by a homogeneous monotone circuit of size at most $4S'$: process the nodes above the threshold in reverse topological order, give $g$ the context $1$, pass the context of a sum node to both children, and pass the context of a product node times the sibling to the heavier child; incoming contributions are added. This is the familiar reverse-mode accumulation of Baur and Strassen \cite{baurstrassen1983}, applied to the descent rule; it is a polynomial identity even when a subcircuit is reused many times.

\emph{Iteration.} Keep any nonzero output of degree at most $\beta n$ as a single factor. For higher degrees apply one round to the output $g=F^{(d)}$ for each $d\in[n/2,2n]$, then apply rounds to each context of degree still exceeding $\beta n$, always in the circuit of size at most $4^\ell S$ computing the contexts of round $\ell$. Each round removes more than $\beta n/2$ from a degree of at most $2n$, so after at most $\lceil4/\beta\rceil$ rounds every context has degree at most $\beta n$. A term of the final expansion is a product of at most $\lceil 4/\beta\rceil$ node polynomials and one final context, so $j_t\le J$; when $\beta<1/2$ all degrees in the range require a split and the first factor, a stopping node of the first round, has degree in $(\beta n/2,\beta n]$. The number of terms for one $d$ is at most $\prod_{\ell=0}^{\lceil4/\beta\rceil-1}(4^\ell S)\le(4^{5/\beta}S)^{5/\beta}$, and there are at most $2n$ degrees. This gives \eqref{eq:decomp} with a suitable $C_0(\beta)$, after deleting zero terms.
\end{proof}

\begin{remark}
The decomposition uses only monotonicity and fan-in two; no degree bound, multilinearity or homogeneity of the original circuit is assumed. By \cref{lem:sampling}(ii),(iii), a monomial of $F_{[n/2,2n]}$ is obtained by choosing a term $t$ with probability proportional to its value at $\one$ and then adding independent monomials of the factors $g_{t,1},\dots,g_{t,j_t}$. This ``independent factor'' description of the monomial law is what the probabilistic arguments below exploit.
\end{remark}

\section{The partition principle}\label{sec:principle}

\subsection{Statement}

Fix an integer $r\ge2$. Let $\mathcal H$ be a simple $r$-uniform hypergraph on a set $V$ of $rn$ points, with one variable $x_e$ for each edge $e$. A \emph{matching} is a set of pairwise disjoint edges; it is identified with the multilinear monomial $\prod_{e\in M}x_e$. For a matching $M$ and a partition $\cB$ of $V$ (into any number of parts), let $X_\cB(M)$ be the number of edges of $M$ meeting more than one part of $\cB$. More generally, for an exponent vector $a\in\Z_{\ge0}^{E}$ let $X_\cB(a)=\sum_{e\text{ crossing}}a_e$.

\begin{definition}[partition hypothesis]\label{def:partition}
Let $P$ be a nonzero polynomial with nonnegative coefficients supported on matchings that miss at most $b$ points of $V$, and let $M\sim\mu_P$ be its monomial. We say that $P$ satisfies the \emph{partition hypothesis} with parameters $(\alpha,\rho,\lambda)\in(0,1)^3$ if for every partition $\cB$ of $V$ into parts of size at most $\alpha rn$,
\begin{equation}\label{eq:partition}
\Pr\{X_\cB(M)<\rho n\}\le e^{-\lambda n}.
\end{equation}
\end{definition}

The hypothesis says that the coefficient distribution of $P$ cannot be concentrated on matchings that respect any partition into small parts. It makes no assumption on the number of parts, nor on the uniformity of the coefficients. Put
\[
\cD_h=\{1\}\cup\bigl\{\exp\bigl((2j-r)h/r\bigr):0\le j\le r\bigr\};
\]
for graphs ($r=2$) this is the three-point set $\{e^{-h},1,e^h\}$, and in general $\cD_h\subseteq[e^{-h},e^h]$.

\begin{maintheorem}[partition principle]\label{thm:A}
Let $r\ge2$ and $\alpha,\rho,\lambda\in(0,1)$ be fixed. There are constants $c,C>0$ and $n_0$, depending only on $r,\alpha,\rho,\lambda$, and a function $b_0(n)=\Omega(n)$, with the following property. Let $n\ge n_0$, $0<h\le1$, and let $P$ satisfy the partition hypothesis with parameters $(\alpha,\rho,\lambda)$ and $b\le b_0(n)$. If a monotone circuit of size $s$ computes $F$ with
\[
K^{-1}P(x)\le F(x)\le KP(x)\qquad\text{for all }x\in\cD_h^{E},
\]
then
\begin{equation}\label{eq:principle}
\log K\ \ge\ c\,nh^2\qquad\text{or}\qquad\log(s+1)\ \ge\ c\,nh-C\log(n+1).
\end{equation}
\end{maintheorem}

\begin{remark}\label{rem:principle}
\begin{enumerate}[label=(\alph*)]
\item The circuit need not be homogeneous, multilinear or of bounded degree, and the coefficients of $P$ need not be equal. The comparison is needed only on the finite grid $\cD_h^E$; for graphs this is $\{e^{-h},1,e^{h}\}^E$.
\item The two alternatives are of different nature: a factor $K$ with $\log K\ge cnh^2$ is achieved by polynomial-size circuits for many targets (\cref{thm:distortion}), and size $e^{O(nh+\log(n+1))}$ suffices for factor $1+\eps$ (\cref{thm:sampling}). Thus \eqref{eq:principle} is sharp up to the values of the constants in both alternatives.
\item In fact the upper bound at all corners and the lower bound at $\one$ suffice by separate convexity (\cref{thm:corner}).
\end{enumerate}
\end{remark}

The proof separates two uses of the input range. Random vertex signs detect \emph{vertex defects} of the monomials of $F$, at scale $h^2$ (\cref{ssec:defects}). Once defects are rare, independent replacement of one factor at a time in the decomposition of \cref{lem:decomp} attaches a fixed partition to a large share of every heavy product (\cref{ssec:fromdefects}). Suppressing the crossing edges then detects this product structure at scale $h$ (\cref{ssec:suppression}).

\subsection{Defects at scale \texorpdfstring{$h^2$}{h\^{}2}}\label{ssec:defects}

For an exponent vector $a$ and a point $v\in V$ let $u_v(a)=\sum_{e\ni v}a_e$ be the number of incidences of $v$ in $a$, counted with multiplicity, and define the \emph{defect}
\[
D(a)=\sum_{v\in V}\abs{u_v(a)-1}.
\]
For a matching missing $b'$ points, $D=b'$. Since every edge has $r$ points, $\sum_vu_v(a)=r\deg a$, hence
\begin{equation}\label{eq:degdefect}
\abs{r\deg(a)-rn}\le D(a).
\end{equation}

\begin{lemma}[sign test]\label{lem:signtest}
Under the hypotheses of \cref{thm:A}, for $0<h\le1$,
\[
\E_{a\sim\mu_F}D(a)\ \le\ b+\frac{2\log K}{\log\cosh(h/r)}\ \le\ b+6r^2h^{-2}\log K .
\]
\end{lemma}

\begin{proof}
Let $(\sigma_v)_{v\in V}$ be independent uniform signs, put $z=h/r$ and $x_e=\exp(z\sum_{v\in e}\sigma_v)$. If $j$ of the $r$ points of $e$ have sign $+1$, then $x_e=\exp((2j-r)h/r)\in\cD_h$. For an exponent vector $a$ we have $x^a=\exp\bigl(z\sum_v\sigma_vu_v(a)\bigr)$, so
\[
\E_\sigma\Bigl[e^{-z\sum_v\sigma_v}x^a\Bigr]=\prod_{v\in V}\cosh\bigl(z(u_v(a)-1)\bigr).
\]
For a nonnegative integer $j$ we have $\cosh(jz)\ge\cosh(z)^j$, by induction from $\cosh((j+1)z)=\cosh(jz)\cosh z+\sinh(jz)\sinh z$. Hence the right-hand side is at least $\cosh(z)^{D(a)}$, and for a matching missing at most $b$ points it equals $\cosh(z)^{b'}\le\cosh(z)^{b}$. Multiply the inequality $F(x)\le KP(x)$ by $e^{-z\sum\sigma_v}$ and average over $\sigma$:
\[
F(\one)\,\E_{\mu_F}\cosh(z)^{D}\ \le\ K\,P(\one)\cosh(z)^b\ \le\ K^2F(\one)\cosh(z)^b ,
\]
using $F(\one)\ge P(\one)/K$. By Jensen's inequality $\cosh(z)^{\E D}\le\E\cosh(z)^D\le K^2\cosh(z)^b$, which is the first bound. For the second, $0<z\le1$ gives $\log\cosh z\ge\log(1+z^2/2)\ge (z^2/2)/(1+z^2/2)\ge z^2/3$.
\end{proof}

Positivity is essential in this argument: a monomial of very high degree incurs a large penalty even if it involves few distinct variables, because $\cosh(jz)$ grows exponentially in $j$.

\subsection{From small defects to a partition}\label{ssec:fromdefects}

Fix $\beta=\alpha/4$ and let $J=J(\beta)$, $C_0=C_0(\beta)$ be as in \cref{lem:decomp}. Put
\[
\gamma=\tfrac12\min(\rho,\lambda),\qquad \eps=\frac1{10(J+1)},
\]
and choose $\delta>0$ so small that $\delta<1/4$ and $(2J+1)\delta<\gamma/4$. Call an exponent vector \emph{good} if $D(a)\le\delta n$.

Assume $\log K<c\,nh^2$, where $c\le\eps\delta/(120r^2)$, and $b\le\eps\delta n/20$. By \cref{lem:signtest},
\[
\E_{\mu_F}D\le\frac{\eps\delta n}{20}+6r^2cn\le\frac{\eps\delta n}{10},
\]
so by Markov's inequality the $\mu_F$-probability of a bad monomial is at most $\eps/10$. By \eqref{eq:degdefect} every good monomial has degree within $\delta n/r<n/4$ of $n$, so it is a monomial of $F_{[n/2,2n]}$. Write $F_{[n/2,2n]}=\sum_tQ_t$ as in \cref{lem:decomp}, with $Q_t=\prod_kg_{t,k}$. The mass of $F$ outside $F_{[n/2,2n]}$ is at most the bad mass $\eps/10$. Products whose conditional probability of a bad monomial exceeds $\eps$ carry total mass at most $1/10$, again by the bound on the bad mass. Hence the \emph{good products}, those $Q_t$ with $\Pr_{\mu_{Q_t}}\{\text{bad}\}\le\eps$, satisfy
\begin{equation}\label{eq:goodmass}
\sum_{t\ \text{good}}Q_t(\one)\ \ge\ \bigl(1-\tfrac{\eps}{10}-\tfrac1{10}\bigr)F(\one)\ \ge\ \tfrac12F(\one).
\end{equation}

\begin{lemma}[one fixed partition per product]\label{lem:onepartition}
Let $Q=g_1\cdots g_j$ be a good product, $j\le J$, with homogeneous factors of degrees at most $\beta n$. There is a partition $\cB$ of $V$ into parts of size at most $r\beta n\le\alpha rn$ such that
\[
\Pr_{a\sim\mu_Q}\bigl\{X_\cB(a)\le(2J+1)\delta n\bigr\}\ \ge\ \tfrac9{10}.
\]
\end{lemma}

\begin{proof}
Let $A=(A_1,\dots,A_j)$ and $B=(B_1,\dots,B_j)$ be independent tuples of independent factor monomials, $A_k,B_k\sim\mu_{g_k}$. By \cref{lem:sampling}(ii) the sum $\sum_kA_k$ has law $\mu_Q$, and so does the sum $A^{(k)}$ of the tuple obtained from $A$ by replacing $A_k$ with $B_k$. Let $p(A)$ be the conditional probability, given $A$, that some $A^{(k)}$ is bad. Then $\E p(A)\le j\eps$, so
\[
\Pr\bigl\{\textstyle\sum_kA_k\text{ bad}\ \text{or}\ p(A)>\tfrac1{10}\bigr\}\le\eps+10j\eps\le(10J+1)\eps<1 .
\]
Fix a realisation $A$ with $\sum_kA_k$ good and $p(A)\le1/10$, and write $U=\sum_ku(A_k)$ for its incidence vector. Whenever all $A^{(k)}$ are good, the triangle inequality gives, for every $k$,
\begin{equation}\label{eq:swapclose}
\norm{u(B_k)-u(A_k)}_1=\norm{u(A^{(k)})-U}_1\le\norm{u(A^{(k)})-\one}_1+\norm{U-\one}_1\le2\delta n .
\end{equation}
Now define $\cB$: assign every point $v$ with $U_v\ge1$ to one factor $k$ with $u_v(A_k)\ge1$, let $P_k$ be the set of points assigned to $k$, and make every point with $U_v=0$ a singleton part. Since $A_k$ has degree at most $\beta n$, it covers at most $r\beta n$ points, so $\abs{P_k}\le r\beta n$. A point with $U_v=m\ge1$ has at most $m-1=\abs{U_v-1}$ incidences in factors other than its own, so the reference tuple has at most
\[
\sum_k\sum_{v\notin P_k}u_v(A_k)\le\sum_v\abs{U_v-1}=D\Bigl(\sum\nolimits_kA_k\Bigr)\le\delta n
\]
incidences outside the parts of their factors. On the event that all $A^{(k)}$ are good, \eqref{eq:swapclose} shows that the tuple $B$ has at most $\delta n+2j\delta n\le(2J+1)\delta n$ incidences $v\in e$, $e\in B_k$, with $v\notin P_k$. An edge of $B_k$ that crosses $\cB$ is not contained in $P_k$, so it has at least one such incidence. Therefore $X_\cB(\sum_kB_k)\le(2J+1)\delta n$ with probability at least $1-p(A)\ge9/10$; since $\sum_kB_k\sim\mu_Q$ the lemma follows.
\end{proof}

\subsection{Suppression on the same grid}\label{ssec:suppression}

\begin{proof}[Proof of \cref{thm:A}]
Assume $\log K<cnh^2$ with $c\le\min\{\eps\delta/(120r^2),\gamma/8\}$. Let $Q$ be a good product, with mass fraction $\omega=Q(\one)/F(\one)$, and let $\cB$ be the partition of \cref{lem:onepartition}. Define $x\in\{e^{-h},1\}^E\subseteq\cD_h^E$ by $x_e=e^{-h}$ if $e$ crosses $\cB$ and $x_e=1$ otherwise. By the partition hypothesis, and since $h\le1$,
\[
\frac{P(x)}{P(\one)}=\E_{\mu_P}e^{-hX_\cB(M)}\le e^{-h\rho n}+e^{-\lambda n}\le2e^{-2\gamma hn}.
\]
On the other hand, by \cref{lem:onepartition} and $(2J+1)\delta<\gamma/4$,
\[
\frac{F(x)}{F(\one)}\ge\omega\frac{Q(x)}{Q(\one)}\ge\frac{9}{10}\,\omega\,e^{-\gamma hn/4}.
\]
The approximation hypothesis gives $F(x)/F(\one)\le K^2P(x)/P(\one)$. Combining, and using $K^2\le e^{2cnh^2}\le e^{\gamma hn/4}$,
\[
\omega\le\frac{20}{9}K^2e^{-2\gamma hn+\gamma hn/4}\le3e^{-\gamma hn}.
\]
By \eqref{eq:goodmass} the good products have total mass fraction at least $1/2$, so there are at least $e^{\gamma hn}/6$ of them. By \cref{lem:decomp} their number is at most $((s+1)(n+1))^{C_0}$. Hence $C_0\log((s+1)(n+1))\ge\gamma hn-\log 6$, which gives the second alternative of \eqref{eq:principle} with $c\le\gamma/(2C_0)$ and a suitable $C$ (for $n\ge n_0$, using $h\le1$ to absorb constants only when $\gamma hn\ge2\log6$; otherwise the second alternative holds trivially after enlarging $C$).
\end{proof}

\subsection{Discussion}\label{ssec:discussion}

The balanced product expansion is in the tradition of Jerrum and Snir \cite{jerrumsnir1982}, whose exact lower bound $2^{\Omega(n)}$ for the permanent rests on the observation that in an exact monotone computation a product $g_1g_2$ contributing to the permanent must split the rows and columns consistently. Approximation on strictly positive inputs permits every monomial; forbidden monomials may carry nonzero mass, and the exact argument breaks down. The sign average of \cref{lem:signtest} and the one-factor replacements of \cref{lem:onepartition} are a quantitative substitute: they show that, unless the distortion is at least of order $nh^2$, the coefficient distribution of every heavy product is close to a ``product of matchings on a fixed partition'', which the suppression test then penalises at scale $h$.

Two further remarks are in order. First, the theorem concerns one deterministic circuit; it does not apply to probability distributions over circuits whose guarantee is pointwise (for that model see \cref{sec:lists,sec:shrinking}). Secondly, division and subtraction are outside the model. Barvinok \cite{barvinok2017hafnians} proved that for every fixed $\delta>0$ the logarithm of the permanent of real matrices with entries in $[\delta,1]$ is approximated within any additive error $\eps$ by a polynomial in the entries of degree $O(\log n-\log\eps)$, computable in quasi-polynomial time. After rescaling, this applies to $\cB_h$ for every fixed $h$. Composing such a polynomial (normalised to vanish at $\one$) with a truncated exponential series evaluated at $p/N$, $N\asymp n$, followed by $\log_2N$ squarings, yields arithmetic circuits \emph{with subtraction} of size $n^{O(\log n-\log\eps)}$ that approximate the permanent within factor $e^{O(\eps)}$ on $\cB_h$; we omit the routine error analysis. By contrast, \cref{thm:A,thm:sizelaw} show that monotone circuits need size $e^{\Theta(n)}$ in this regime. The corresponding Boolean and exact arithmetic separations concern different models \cite{valiant1980negation,tardos1988,razborov1985permanent,yehudayoff2019,srinivasan2020}.

\section{High-entropy families and the size law}\label{sec:dense}

\subsection{A counting criterion}

The partition hypothesis is implied by a simple min-entropy condition.

\begin{proposition}[counting criterion]\label{prop:counting}
Let $r\ge2$ and $A\ge0$ be fixed, and let $P$ be supported on matchings of an $r$-uniform hypergraph on $rn$ points missing at most $b=o(n)$ points. Suppose that every matching has probability at most
\begin{equation}\label{eq:minentropy}
e^{An}\,n^{-(r-1)n}
\end{equation}
under $\mu_P$. Then there is $\alpha=\alpha(r,A)>0$ such that $P$ satisfies the partition hypothesis with parameters $(\alpha,\tfrac14,\tfrac12)$ for all sufficiently large $n$.
\end{proposition}

Equivalently, the min-entropy $-\log\max_M\mu_P(M)$ is at least $(r-1)n\log n-An$. The condition is robust: it survives passing to a subfamily that retains an $e^{-O(n)}$ fraction of a uniform family satisfying \eqref{eq:minentropy}, and any reweighting that changes probabilities by factors $e^{O(n)}$.

\begin{proof}
Fix a partition $\cB$ into parts of size at most $\alpha rn$. We encode a matching $M$ with $X_\cB(M)<n/4$. First record the set of uncovered points: at most $2^{rn}$ choices. Then repeat the following step until all covered points are exhausted: take the first remaining covered point in a fixed order of $V$ and record the other $r-1$ points of its edge; then delete the edge. The number of steps is determined by the uncovered set, and is at most $n$. Record which steps produce crossing edges: at most $2^n$ choices. A step producing an internal edge has at most $(\alpha rn)^{r-1}$ choices, because all its points lie in the part of the first point, and any step has at most $(rn)^{r-1}$ choices. The number of steps is at least $n-b/r$, so if fewer than $n/4$ edges cross and $b=o(n)$, at least $n/2$ steps are internal for large $n$. Therefore the number of such matchings is at most $2^{(r+1)n}(rn)^{(r-1)n}\alpha^{(r-1)n/2}$ and
\[
\Pr\{X_\cB(M)<n/4\}\le 2^{(r+1)n}r^{(r-1)n}e^{An}\alpha^{(r-1)n/2}.
\]
Choosing $\alpha$ with $2^{r+1}r^{r-1}e^{A}\alpha^{(r-1)/2}\le e^{-1}$ gives the bound $e^{-n}$.
\end{proof}

\begin{example}\label{ex:families}
The following families satisfy \eqref{eq:minentropy} with uniform coefficients.
\begin{enumerate}[label=(\alph*)]
\item \emph{Permanent.} The $n!$ perfect matchings of $K_{n,n}$; here $1/n!\le e^nn^{-n}$.
\item \emph{Hafnian.} The $(2n-1)!!\ge n!$ perfect matchings of $K_{2n}$.
\item \emph{Multidimensional permanents.} For fixed $r$, the $(n!)^{r-1}$ perfect matchings of the complete $r$-partite $r$-uniform hypergraph with parts of size $n$, and the at least as many perfect matchings of the complete $r$-uniform hypergraph on $rn$ points; see \cite{taranenko2016} for background on multidimensional permanents.
\item \emph{Directed tours and paths.} Give each vertex $i$ of a digraph an outgoing copy $i^+$ and an incoming copy $i^-$, and identify the arc $i\to j$ with the pair $\{i^+,j^-\}$. A Hamilton cycle is then a perfect matching of the copies and a Hamilton path is a matching missing two points. The complete digraph has $(n-1)!$ tours and $n!$ Hamilton paths; more generally every digraph with at least $e^{-O(n)}n^n$ Hamilton paths or cycles qualifies. By the results of Cuckler \cite{cuckler2007} and of Ferber, Krivelevich and Sudakov \cite{fks2017}, this includes every regular tournament and every oriented graph with all in- and outdegrees $an+o(n)$ for fixed $a>3/8$; compare Alon \cite{alon1990}, Thomassen \cite{thomassen1985}, and the survey of K\"uhn and Osthus \cite{kuhnosthus2012}.
\end{enumerate}
In each case \cref{thm:A} applies with $b\in\{0,2\}$.
\end{example}

\subsection{Three values suffice for partite families}\label{ssec:threevalues}

For an $r$-partite target with parts $V_1,\dots,V_r$ the sign test can be run separately on each part, with $z=h$ instead of $z=h/r$: give random signs $\sigma_v$ to the points of $V_k$ only, and put $x_e=\exp(h\sigma_{v_k(e)})$, where $v_k(e)$ is the point of $e$ in $V_k$. The argument of \cref{lem:signtest} bounds the expected defect restricted to $V_k$ by $b+2\log K/\log\cosh h$. Summing over the $r$ parts changes only constants. Hence for partite targets, in particular for multidimensional permanents, \cref{thm:A} holds with the grid $\{e^{-h},1,e^{h}\}$. For nonpartite graphs the grid $\cD_h$ already has three values; for nonpartite hypergraphs of higher uniformity the corner test of \cref{sec:corners} gives a conclusion using the two corner values and the single extra input $\one$ by separate convexity.

\subsection{An upper bound by sampling}\label{ssec:sampling-ub}

\begin{theorem}[sampling bound]\label{thm:sampling}
Let $P$ be a nonzero multilinear polynomial with nonnegative coefficients and degree at most $n$ in $m$ variables, and let $0<\eps\le1/2$ and $0<h\le1$. There is a sum $F$ of at most $T=\lceil 3\eps^{-2}e^{2nh}(m+2)\rceil$ nonnegatively weighted monomials such that
\[
(1-\eps)P(x)\le F(x)\le(1+\eps)P(x)\qquad\text{for all }x\in\cB_h .
\]
In particular $F$ is computed by a monotone circuit of size $O(nT)$.
\end{theorem}

\begin{proof}
Let $S_1,\dots,S_T$ be independent monomials of $P$ and put $F=P(\one)\frac1T\sum_tx^{S_t}$. Fix a corner $x\in\{e^{-h},e^h\}^m$. The variables $Y_t=x^{S_t}e^{-nh}$ lie in $[0,1]$ and have mean $\mu=e^{-nh}P(x)/P(\one)\ge e^{-2nh}$. By \eqref{eq:chernoff} the probability that $F(x)\notin[(1-\eps)P(x),(1+\eps)P(x)]$ is at most $2\exp(-T\eps^2e^{-2nh}/3)\le2e^{-(m+2)}$. A union bound over the $2^m$ corners shows that some choice of the samples works at all corners simultaneously. The functions $F-(1-\eps)P$ and $(1+\eps)P-F$ are multiaffine, so by \cref{lem:multiaffine}(ii) they are nonnegative on the whole box.
\end{proof}

The sampling estimator is the simplest instance of the Monte Carlo approach to permanents of Karmarkar, Karp, Lipton, Lov\'asz and Luby \cite{kkllm1993} and Rasmussen \cite{rasmussen1994}; compare the importance-sampling analysis of Chatterjee and Diaconis \cite{chatterjeediaconis2018}, the sequential importance sampling of Beichl and Sullivan \cite{beichlsullivan1999} and Chen, Diaconis, Holmes and Liu \cite{cdhl2005}, and Barvinok's random-permanent estimators \cite{barvinok1999,barvinok2008tables}. Here it is used as a deterministic, nonuniform construction: the sample is fixed once and for all.

\subsection{The size law}

\begin{maintheorem}[size law]\label{thm:sizelaw}
Let $P=P_n$ be a family satisfying the partition hypothesis with fixed uniformity and fixed parameters and $b=o(n)$, with $m=n^{O(1)}$ variables and degree at most $n$ \textup{(}for instance any family of \cref{ex:families}\textup{)}. For every fixed $K>1$ there is $A_K'<\infty$ such that, for all sufficiently large $n$, the minimum size $s$ of a monotone circuit approximating $P$ within factor $K$ on $\cB_h$ satisfies
\[
\log(s+1)=\Theta_K(nh)\qquad\text{whenever}\qquad A_K'/\sqrt n\le h\le1 .
\]
The lower bound holds already for approximation on the grid $\cD_h^E$. In particular, at $h=A'_K/\sqrt n$ the size is $\exp(\Theta(\sqrt n))$, although all weights tend to one.
\end{maintheorem}

\begin{proof}
Choose $A'_K$ with $cA_K'^2>\log K$, where $c$ is the constant of \cref{thm:A}. Then the first alternative of \eqref{eq:principle} fails, so $\log(s+1)\ge cnh-C\log(n+1)\ge\frac c2nh$, because $nh\ge A'_K\sqrt n$ dominates $\log n$. For the upper bound apply \cref{thm:sampling} with $\eps$ such that $[1-\eps,1+\eps]\subseteq[K^{-1},K]$: the size is $O(n\eps^{-2}e^{2nh}m)=e^{2nh+O(\log n)}$, and again $\log n=O(nh)$.
\end{proof}

For the permanent every fixed $A'_K>A_K$ works, whereas the endpoint $A_K$ itself has polynomial size (\cref{thm:C}). Indeed, monotonicity of the minimum size in $h$ extends the lower bound at $A'_K/\sqrt n$ up to any larger fixed multiple of $n^{-1/2}$, after which \cref{thm:sizelaw} applies.

\subsection{The distortion scale of polynomial-size circuits}

\begin{theorem}[distortion scale]\label{thm:distortion}
Let $P$ be one of the uniform families of \cref{ex:families} \textup{(}permanent, hafnian, complete uniform or partite hypergraph matchings, complete directed tours or paths\textup{)}, with fixed uniformity $r$. There is a monotone circuit of size $O(m+\log n)$ computing $F$ with
\[
\abs{\log\frac{F(x)}{P(x)}}\le C_rnh^2\qquad(x\in\cB_h) .
\]
Consequently, for every polynomial size budget large enough to contain this construction, the optimal logarithmic distortion on $\cB_h$ is $\Theta(nh^2)$ whenever $nh/\log n\to\infty$.
\end{theorem}

\begin{proof}
Let $d$ be the common degree of the monomials of $P$ ($d=n$, or $d=n-1$ for paths), let $p_e=\Pr_{\mu_P}\{e\in M\}$, so that $\sum_ep_e=d$, and put
\[
F(x)=P(\one)\Bigl(\sum_e\frac{p_e}{d}x_e\Bigr)^{d},
\]
computed with $O(m)$ gates for the linear form and $O(\log d)$ squarings. Write $x_e=e^{w_e}$ with $\abs{w_e}\le h$ and $Z=\sum_{e\in M}w_e$ for $M\sim\mu_P$. Since $\log\sum_e(p_e/d)e^{w_e}$ is the cumulant generating function at $1$ of a variable with values in $[-h,h]$, \cref{lem:hoeffding} and Jensen's inequality give
\[
\E Z=\sum_ep_ew_e\le\log\frac{F(x)}{P(\one)}\le\E Z+\frac{dh^2}{2}.
\]
On the other hand $\log(P(x)/P(\one))=\log\E e^Z$. A uniform matching of the complete $r$-uniform hypergraph on $rn$ points is obtained by cutting a uniform permutation of the points into consecutive blocks of size $r$; each matching has the same number of representations. A uniform partite matching is given by $r-1$ independent uniform permutations, and a uniform tour or path by a uniform ordering of the vertices, closing or not closing the cycle. In all cases a transposition changes at most four edges, hence changes $Z$ by at most $8h$, and \cref{lem:exposure} gives $\E Z\le\log\E e^Z\le\E Z+8rnh^2$. The two estimates together give the claim with $C_r=8r+1$. The converse statement follows from \cref{thm:A}: for polynomial size and $nh/\log n\to\infty$ the size alternative fails, so the distortion is at least $cnh^2$.
\end{proof}

For a fixed factor $K>1$ the theorem exhibits two regimes: for $h$ a sufficiently small constant times $n^{-1/2}$ a single power of a linear form suffices, while for $h$ a sufficiently large constant times $n^{-1/2}$ the $\exp(\Omega(\sqrt n))$ lower bound applies. For the permanent the gap between the two constants is closed in the next three sections.

\section{The critical window for the permanent}\label{sec:critical}

\subsection{Statement}

From now on $P_n=\per/n!$ and $h=A/\sqrt n$ with $A>0$ fixed. Put
\begin{equation}\label{eq:Mdef}
X=\frac{A^2}{2},\qquad \phi_X(q)=\frac{e^{Xq}+e^{X(1-q^2)}}{2},\qquad M(X)=\min_{0\le q\le1}\phi_X(q).
\end{equation}

\begin{maintheorem}[critical constant]\label{thm:C}
For every fixed $A>0$ and $K>1$ let $A_K>0$ be the unique solution of $M(A_K^2/2)=K^2$. Then for all sufficiently large $n$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $A\le A_K$, there is a monotone circuit of size $n^{O(1)}$ approximating $\per$ within factor $K$ on the whole box $\cB_{A/\sqrt n}$;
\item if $A>A_K$, the smallest monotone circuit approximating $\per$ within factor $K$ on $\cB_{A/\sqrt n}$ has size $\exp(\Theta(\sqrt n))$. The lower bound holds already for approximation on the all-ones matrix together with the matrices $x_{ij}=\exp(hs_it_j)$, $s,t\in\{\pm1\}^n$, which have ordinary and nonnegative rank at most two.
\end{enumerate}
In particular $A_2=2.12416825087539\ldots$. More precisely, the limiting optimal approximation factor among circuit sequences of size $\exp(o(\sqrt n))$ is $\sqrt{M(X)}$; it is attained asymptotically by circuits of polynomial size, and the same value is optimal already for the restricted test set in \textup{(ii)}.
\end{maintheorem}

\begin{remark}
\begin{enumerate}[label=(\alph*)]
\item The equality case $A=A_K$ is included in (i). The proof even allows $A=A_K+\gamma_K\log(n)/n$ for a small constant $\gamma_K>0$ (\cref{rem:finite-size}); the precise finite-size window is not determined.
\item Rank-one inputs $x_{ij}=u_iv_j$ are trivial: $\per(x)=n!\prod_iu_i\prod_jv_j$, which a circuit of size $O(n)$ computes exactly. Thus rank two is the smallest rank at which the threshold appears; compare \cref{sec:corners} for further restricted test sets.
\item The upper bound $\exp(O(\sqrt n))$ in (ii) is \cref{thm:sampling}, and the lower bound $\exp(\Omega(\sqrt n))$ for $A>A_K$ is \cref{thm:lower} below, applied to a factor slightly larger than $K$.
\end{enumerate}
\end{remark}

The two halves of \cref{thm:C} are proved in \cref{sec:lower} (lower bound, \cref{thm:lower}) and \cref{sec:upper} (upper bound, \cref{thm:upper}). The rest of this section explains the meaning of $M$ and records its properties.

\subsection{Heuristics}\label{ssec:heuristics}

Write $x_{ij}=e^{hz_{ij}}$ with $\abs{z_{ij}}\le1$ and decompose $z$ as in \eqref{eq:anova}. By the permutation central limit theorem and its exponential refinement (\cref{lem:cumulant}),
\[
\log P_n(x)=hn\mu+\frac{h^2}{2}\Var\Bigl(\sum_iz_{i\pi(i)}\Bigr)+o(1)=hn\mu+XW+o(1),
\]
so the permanent sees only the grand mean and the doubly centered part. The central degree range of a monotone circuit is, by \cref{lem:decomp}, a mixture of products of a bounded number of factors of small degree. A single such product behaves like an independent ``assignment'' experiment: each unit of degree is routed to a row or to a column, and the experiment pays an extra variance $X$ times the mean square of the row effects for the units routed through columns, and conversely. A sign matrix $z_{ij}=s_it_j$ with all row signs equal and balanced column signs has $C=1$ and $R=W=0$, and its transpose has $R=1$. If a fraction $q$ of the mass is routed so as to be insensitive to rows, the two experiments pay excess variances of order $Xq$ and $X(1-q^2)$ respectively (the square arises from the independence of the two endpoints of a cell, see \cref{lem:extremal}), and the best one can do on the symmetrised pair is $\min_q\phi_X(q)$. The lower bound in \cref{sec:lower} makes this heuristic rigorous for every small circuit, and the upper bound in \cref{sec:upper} constructs an estimator achieving it, with a boundary correction that wins the equality case.

\subsection{Properties of \texorpdfstring{$M$}{M}}

\begin{lemma}\label{lem:Mprops}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ is continuous and strictly increasing on $[0,\infty)$, $M(0)=1$, and $e^{X/2}\le M(X)\le(1+e^X)/2$. Hence $A_K$ is well defined for every $K>1$.
\item $\phi_X(0)=\phi_X(1)=(1+e^X)/2$. For $X>0$ the sign of $\phi_X'(q)$ equals the sign of $\psi_X(q)=X(q^2+q-1)-\log(2q)$, which is strictly convex on $(0,1]$.
\item For $X=0$ every $q$ minimises. For $0<X\le\log2$ the two minimisers are $q=0$ and $q=1$. For $X>\log 2$ the minimum is attained at the larger zero $q_X\in(1/2,1)$ of $\psi_X$, and not at the endpoints. In all cases a minimiser $q$ with $q<1$ and $q\neq1-q^2$ exists.
\item Rounded to nine decimal places at $K=2$, $X_2=2.256045379$, $q_{X_2}=0.676414043$ and $A_2=\sqrt{2X_2}=2.124168251$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each $\phi_X(q)$ is continuous and strictly increasing in $X$, and the minimum over the compact interval is attained, so $M$ is continuous and strictly increasing. By the arithmetic--geometric mean inequality $\phi_X(q)\ge e^{X(q+1-q^2)/2}\ge e^{X/2}$, since $q-q^2\ge0$. The upper bound is $\phi_X(0)$.

(ii) $2\phi_X'(q)=Xe^{Xq}-2qXe^{X(1-q^2)}$, whose sign is that of $Xq-\log(2q)-X(1-q^2)=\psi_X(q)$. Convexity is clear.

(iii) For $X=0$ take $q=0$. Now assume $X>0$. At $q=1$ we have $\psi_X(1)=X-\log2$ and $\psi_X(1/2)=-X/4<0$, while $\psi_X(q)\to+\infty$ as $q\downarrow0$. If $X>\log 2$, convexity shows that $\psi_X$ has exactly two zeros $q'_X<1/2<q_X<1$, so $\phi_X$ increases on $(0,q'_X)$, decreases on $(q'_X,q_X)$ and increases on $(q_X,1)$. Since $\phi_X(0)=\phi_X(1)$ and $\phi_X$ increases on $(q_X,1)$, $\phi_X(q_X)<\phi_X(1)=\phi_X(0)$, so the minimum is at $q_X$ only. If $X<\log2$ then $\psi_X(1)<0$ and $\psi_X$ has exactly one zero $q'_X<1/2$; $\phi_X$ increases on $(0,q'_X)$ and decreases on $(q'_X,1)$, so the minimum is at an endpoint, with a tie between $0$ and $1$; we choose $q=0$. At $X=\log 2$ the chosen minimiser is again $0$ (tied with $1$). In all cases the chosen minimiser satisfies $q<1$. If $q=1-q^2$, then $q=(\sqrt5-1)/2$ would be an interior minimiser with $\phi_X'(q)=\frac X2e^{Xq}(1-2q)\neq0$, which is impossible.

(iv) $M(2)\le\phi_2(0.65)<3.43<4$ and $M(3)\ge e^{3/2}>4$, so $X_2\in(2,3)$, where by (iii) the minimiser is the larger zero of $\psi_X$. Nested bisection in $q$ and in $X$ gives the stated values; see \cref{app:numerics}, where they are confirmed by two independent implementations.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
$K$ & $X_K=A_K^2/2$ & $A_K$ & minimiser $q$\\
\midrule
$1.05$ & $0.186479567$ & $0.610703802$ & $0$\\
$1.10$ & $0.350656872$ & $0.837444770$ & $0$\\
$1.25$ & $0.754912776$ & $1.228749589$ & $0.948493574$\\
$1.50$ & $1.329718296$ & $1.630777910$ & $0.744912314$\\
$2$ & $2.256045379$ & $2.124168251$ & $0.676414043$\\
$3$ & $3.566424285$ & $2.670739330$ & $0.650569745$\\
$4$ & $4.496855345$ & $2.998951599$ & $0.642735603$\\
$10$ & $7.461307368$ & $3.862980033$ & $0.631988058$\\
\bottomrule
\end{tabular}
\caption{The critical constants $A_K$ of \cref{thm:C}. For $K^2<3/2$, that is $X_K<\log 2$, the chosen estimator in \cref{sec:upper} has no inside part.}\label{tab:AK}
\end{table}

\begin{remark}
As $X\to\infty$ the minimiser $q_X$ decreases to $q_0=(\sqrt5-1)/2$, the solution of $q=1-q^2$, consistent with the slowly decreasing values in \cref{tab:AK}: indeed $\phi_X(q)$ is then governed by $\max(e^{Xq},e^{X(1-q^2)})$. Correspondingly $\log M(X)\sim q_0X$, so $A_K\sim\bigl(8\log K/(\sqrt5-1)\bigr)^{1/2}$ as $K\to\infty$ (for $K=10$ this gives $3.86$). As $K\downarrow1$ we have $X_K<\log 2$, $M(X)=(1+e^X)/2$, $X_K=\log(2K^2-1)$ and $A_K\sim\sqrt{8\log K}$.
\end{remark}

\section{The critical constant from below}\label{sec:lower}

\begin{theorem}\label{thm:lower}
Fix $A>0$, let $h=A/\sqrt n$ and $X=A^2/2$. Suppose monotone circuits $F_n$ of sizes $s_n$ satisfy
\[
K_n^{-1}\per(x)\le F_n(x)\le K_n\per(x)
\]
for $x=\one$ and for all $x$ of the form $x_{ij}=\exp(hs_it_j)$ with $s,t\in\{\pm1\}^n$. If $\log(s_n+1)=o(\sqrt n)$ then $\liminf_nK_n^2\ge M(X)$.
\end{theorem}

In particular, for fixed $K$ with $K^2<M(X)$ the required size is $\exp(\Omega(\sqrt n))$: otherwise a subsequence of sizes $\exp(o(\sqrt n))$ would contradict the theorem. Throughout the proof we pass to a subsequence along which $K_n$ converges to $\liminf K_n<\infty$, and we write $o(1)$, $o(n)$ for quantities that tend to zero, respectively are $o(n)$, along this subsequence, uniformly over all products considered, for fixed auxiliary parameters $\beta,\eta$.

\subsection{What a heavy product must look like}

Let $F=F_n$ and let $a\sim\mu_F$. Since $P_n(\one)=1$ the comparison at $\one$ gives $F(\one)\in[K_n^{-1}n!,K_nn!]$, and for every test matrix $x$
\begin{equation}\label{eq:normcomp}
\frac{F(x)}{F(\one)}\le K_n^2P_n(x).
\end{equation}
At the all-$(+)$ and all-$(-)$ sign matrices, $x=e^{\pm h}\one$, this reads $\E e^{\pm h(\deg a-n)}\le K_n^2$, so $\Pr\{\deg a\notin[n/2,2n]\}\le2K_n^2e^{-hn/2}=o(1)$.

Fix $0<\beta<1/4$ and apply \cref{lem:decomp}: $F_{[n/2,2n]}=\sum_{t\le T}Q_t$ with $T=\exp(o(\sqrt n))$ and at most $J=O(1/\beta)$ factors per product. Call $Q_t$ \emph{retained} if $Q_t(\one)\ge F(\one)/(nT)$; the products that are not retained have total mass at most $F(\one)/n$. Fix a retained product $Q=g_1\cdots g_j$ and let $a=\sum_ka^{(k)}$ with independent $a^{(k)}\sim\mu_{g_k}$. Define
\[
L^k_{ij}=\E a^{(k)}_{ij},\qquad L=\sum_kL^k,\qquad U_{ij}=\frac1n .
\]
For a row or column $v$ let $m_{vk}$ be the corresponding marginal sum of $L^k$ and $m_v=\sum_km_{vk}$.

\begin{lemma}[cut-norm control]\label{lem:cutnorm}
Uniformly over retained products,
\begin{equation}\label{eq:cutnorm}
\max_{I,H\subseteq[n]}\Bigl|\sum_{i\in I,\,j\in H}(L_{ij}-U_{ij})\Bigr|=o(n),\qquad\sum_v\abs{m_v-1}=o(n),
\end{equation}
where $v$ ranges over all rows and columns. Moreover $\deg Q=n+o(n)$.
\end{lemma}

\begin{proof}
For signs $s,t$ let $x_{ij}=e^{hs_it_j}$. By \cref{lem:sampling}(i) and \eqref{eq:normcomp},
\[
h\sum_{ij}L_{ij}s_it_j\le\log\frac{Q(x)}{Q(\one)}\le\log\Bigl(nT\frac{F(x)}{F(\one)}\Bigr)\le\log(nTK_n^2)+\log P_n(x).
\]
The function $\pi\mapsto h\sum_is_it_{\pi(i)}$ has transposition sensitivity at most $4h$, so by \cref{lem:exposure}, $\log P_n(x)\le h\sum_{ij}U_{ij}s_it_j+2nh^2$. Hence
\[
\sum_{ij}(L_{ij}-U_{ij})s_it_j\le\frac{\log(nTK_n^2)}{h}+2nh=o(n),
\]
since $\log T=o(\sqrt n)$ and $h=A/\sqrt n$. Replacing $s$ by $-s$ gives the same bound for the negative, and since the left side is bilinear the bound extends to $s,t\in[-1,1]^n$, in particular to indicator vectors of $I$ and $H$. For the second claim take $t=\one$ and $s_i=\sgn(m_i-1)$, which gives $\sum_i\abs{m_i-1}=o(n)$ for rows, and symmetrically for columns. Finally $\deg Q=\sum_im_i=n+o(n)$.
\end{proof}

\subsection{Sign averages and independent rounding}

For a row $i$ let $N_i=\sum_ja_{ij}$ be its total multiplicity in the sampled monomial, and similarly $N_j$ for a column. Take the column signs all equal to $+1$ and the row signs uniformly random. Then $P_n(x)=\prod_ie^{hs_i}$, and averaging $Q(x)/(Q(\one)P_n(x))$ over $s$ gives
\[
B_R(Q)=\E_{\mu_Q}\prod_i\cosh\bigl(h(N_i-1)\bigr).
\]
Define $B_C(Q)$ in the same way with columns. For each side keep only the vertices with $m_v\le2$, and put
\[
R(Q)=\frac1n\sum_{i:\,m_i\le2}\ \sum_km_{ik}^2,\qquad C(Q)=\frac1n\sum_{j:\,m_j\le2}\ \sum_km_{jk}^2 .
\]

\begin{lemma}\label{lem:BRBC}
Uniformly over retained products, $\log B_R(Q)\ge X(1-R(Q))-o(1)$ and $\log B_C(Q)\ge X(1-C(Q))-o(1)$.
\end{lemma}

\begin{proof}
We treat rows. By Jensen's inequality $\log B_R\ge\sum_i\E\log\cosh(h(N_i-1))$, and since $\log\cosh\ge0$ we may drop the rows with $m_i>2$. Fix a remaining row $i$. Its multiplicity is $N_i=\sum_kN_{ik}$ with independent nonnegative integer summands $N_{ik}$ of means $m_{ik}$. If $N$ is an integer-valued random variable with mean $m$ and $\tilde N$ takes the values $\lfloor m\rfloor,\lceil m\rceil$ with mean $m$, then $\E g(N)\ge\E g(\tilde N)$ for every convex $g$ on the integers: the chord $\ell$ of $g$ through $\lfloor m\rfloor$ and $\lceil m\rceil$ lies below $g$ at all integers, so $\E g(N)\ge\E\ell(N)=\ell(m)=\E g(\tilde N)$. Applying this to one summand at a time, conditionally on the others, we may replace the $N_{ik}$ by independent two-point variables $\tilde N_{ik}$ with the same means; this can only decrease $\E\log\cosh(h(N_i-1))$. No joint rounding across rows is needed. The rounded sum $\tilde N_i$ is bounded by $2J$, and since $z^2\ge z$ for integers $z\ge0$,
\[
\Var\tilde N_i=\sum_k\Var\tilde N_{ik}\ge\sum_k(m_{ik}-m_{ik}^2).
\]
Using $\log\cosh y\ge y^2/2-y^4/12$,
\[
\E\log\cosh\bigl(h(\tilde N_i-1)\bigr)\ge\frac{h^2}2\E(\tilde N_i-1)^2-O_J(h^4)\ge\frac{h^2}2\sum_k(m_{ik}-m_{ik}^2)-O_J(h^4).
\]
Summing over the retained rows, and using that by \cref{lem:cutnorm} these rows carry total marginal mass $n-o(n)$, we get $\log B_R\ge\frac{h^2}2(n-o(n)-nR)-O_J(nh^4)=X(1-R)-o(1)$.
\end{proof}

\subsection{Orienting the mass}

\begin{lemma}\label{lem:orient}
For every $\eta\in(0,1)$ and every retained product there are numbers $p_{ij}\in[0,1]$ such that, with $a_i=\frac1n\sum_jp_{ij}$ and $b_j=\frac1n\sum_i(1-p_{ij})$,
\begin{equation}\label{eq:orient}
R(Q)\le\frac1n\sum_ia_i^2+E,\qquad C(Q)\le\frac1n\sum_jb_j^2+E,\qquad E=4\Bigl(\eta+\frac{\beta}{\eta^2}\Bigr)+o(1).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Orientation.} Send each contribution $L^k_{ij}$ to the endpoint ($i$ or $j$) with the larger marginal in factor $k$, breaking ties arbitrarily. Let $z_{vk}$ be the mass received by $v$ in factor $k$ and $z_v=\sum_kz_{vk}\le m_v$. For a retained vertex ($m_v\le2$) the loss $m_{vk}^2-z_{vk}^2=(m_{vk}-z_{vk})(m_{vk}+z_{vk})$ is at most $2\eta m_{vk}$ if $m_{vk}<\eta$, and at most $4(m_{vk}-z_{vk})$ otherwise. In the second case the lost mass consists of entries $L^k_{vw}$ sent to an endpoint $w$ with $m_{wk}\ge m_{vk}\ge\eta$. Since $\sum_im_{ik}=\sum_jm_{jk}=d_k:=\deg g_k$, at most $d_k/\eta$ rows and at most $d_k/\eta$ columns have marginal at least $\eta$ in factor $k$. By \cref{lem:cutnorm} the mass of $L^k\le L$ in the rectangle they span is at most $d_k^2/(n\eta^2)+o(n)$. Summing over $k$ and using $d_k\le\beta n$ and $\sum_kd_k=n+o(n)$, the total loss on one side is at most
\[
2\eta(n+o(n))+\frac{4\beta(n+o(n))}{\eta^2}+o(n)\le nE .
\]
Since $\sum_kz_{vk}^2\le z_v^2$, we obtain $nR(Q)\le\sum_{i:\,m_i\le2}z_i^2+nE$ and similarly for columns.

\emph{Transfer to uniform capacities.} Build a network with a source, one node for each row and each column, one node for each cell $(i,j)$, and a sink. The source is joined to vertex $v$ with capacity $z_v$, each vertex to its $n$ incident cells with infinite capacity, and each cell to the sink with capacity $1/n$. For any set $S$ of vertices, the demand $\sum_{v\in S}z_v$ is at most the $L$-mass of the cells incident to $S$. These cells form the complement of a rectangle, so by \cref{lem:cutnorm} their $L$-mass exceeds their number divided by $n$ by at most $o(n)$. Every finite cut with source side containing the vertex set $S$ must contain all cells incident to $S$, so its capacity is at least $\sum_{v\notin S}z_v+\sum_{v\in S}z_v-o(n)$. By the max-flow min-cut theorem \cite{fordfulkerson1956} there is a flow leaving total unmet demand $o(n)$. Assign the unused capacity of each cell arbitrarily to one of its endpoints, so that every cell distributes exactly $1/n$, and let $p_{ij}$ be $n$ times the amount assigned to row $i$ in cell $(i,j)$. Then each row $i$ receives $a_i\ge z_i-\theta_i$ and each column $j$ receives $b_j\ge z_j-\theta_j$, where $\theta_v\ge0$ is the unmet demand and $\sum_v\theta_v=o(n)$. For retained vertices $z_v\le2$, so $z_v^2\le a_v^2+4\theta_v$ (with $a_v$ replaced by $b_v$ for columns). This proves \eqref{eq:orient}.
\end{proof}

\subsection{The extremal square}

\begin{lemma}\label{lem:extremal}
Let $W\in[0,1]$ be a random variable with $\E W^2=r$ and let $W'$ be an independent copy. Then
\[
\E\max(W,W')\ \ge\ \min\bigl(\sqrt r,\ 2r-r^2\bigr).
\]
Moreover, for $p_{ij}$, $a_i$, $b_j$ as in \cref{lem:orient}, if $W$ is a uniformly chosen $a_i$, then $\frac1n\sum_jb_j^2\le1-\E\max(W,W')$.
\end{lemma}

\begin{proof}
For the second claim, expand $\frac1n\sum_jb_j^2=\frac1{n^2}\sum_{i,i'}\frac1n\sum_j(1-p_{ij})(1-p_{i'j})$. For fixed $i,i'$ the inner average is at most both $1-a_i$ and $1-a_{i'}$, hence at most $1-\max(a_i,a_{i'})$.

For the first claim, $\E\max(W,W')=\int_0^1(1-F_W(t)^2)\dd t$ is a concave function of the law of $W$, and the set of laws on $[0,1]$ with $\E W^2=r$ is convex and weakly compact, with extreme points supported on at most two points \cite{winkler1988}. A concave, weakly continuous functional attains its minimum at an extreme point, so it suffices to consider laws with at most two atoms. A single atom is at $\sqrt r$ and gives $\sqrt r$. Two atoms $u<v$ must bracket $\sqrt r$, and with the weights determined by $\E W^2=r$,
\[
\E\max(W,W')=v-\frac{(v^2-r)^2}{(v-u)(v+u)^2}.
\]
For fixed $v>\sqrt r$ the function $u\mapsto(v-u)(v+u)^2$ is log-concave on $[0,\sqrt r]$, so the expression is minimised at an endpoint. The endpoint $u=\sqrt r$ gives $\sqrt r$. The endpoint $u=0$ gives $g(v)=2r/v-r^2/v^3$, and $g'(v)=rv^{-4}(3r-2v^2)$, so $g$ is unimodal and its minimum over $[\sqrt r,1]$ is at an endpoint: $g(\sqrt r)=\sqrt r$ and $g(1)=2r-r^2$.
\end{proof}

The extremal inequality was also tested on $2\times10^5$ random laws with up to five atoms, with minimal slack $0$ attained at the predicted extremisers (\cref{app:numerics}).

\begin{corollary}\label{cor:square}
In the setting of \cref{lem:orient}, with $r=\frac1n\sum_ia_i^2$,
\[
\frac12\Bigl(e^{X(1-r)}+e^{X(1-\frac1n\sum_jb_j^2)}\Bigr)\ \ge\ M(X).
\]
\end{corollary}

\begin{proof}
By \cref{lem:extremal} the left side is at least $\frac12(e^{X(1-r)}+e^{X\min(\sqrt r,2r-r^2)})$. If the minimum is $\sqrt r$, put $q=\sqrt r$: the expression is $\phi_X(q)$. If it is $2r-r^2$, put $q=1-r$: then $1-q^2=2r-r^2$ and the expression is again $\phi_X(q)$.
\end{proof}

The two branches correspond to assigning a strip of the unit square of cells to one class of endpoints; the two coordinate directions are interchangeable.

\subsection{Proof of \texorpdfstring{\cref{thm:lower}}{the lower bound}}

Let $Q$ be retained. By \cref{lem:BRBC,lem:orient} and \cref{cor:square},
\[
\frac{B_R(Q)+B_C(Q)}2\ge e^{-XE-o(1)}\cdot\frac12\Bigl(e^{X(1-r)}+e^{X(1-\frac1n\sum_jb_j^2)}\Bigr)\ge e^{-XE-o(1)}M(X).
\]
On the other hand, averaging \eqref{eq:normcomp} over random row signs (with column signs $+1$), and over random column signs (with row signs $+1$), gives
\[
\sum_t\frac{Q_t(\one)}{F(\one)}\cdot\frac{B_R(Q_t)+B_C(Q_t)}2\le K_n^2 ,
\]
because the omitted part of $F$ has nonnegative contribution. The retained products have total mass fraction at least $1-o(1)-1/n$. Therefore $K_n^2\ge(1-o(1))e^{-XE}M(X)$. Letting $n\to\infty$ along the subsequence, then $\beta\to0$ with $\eta=\beta^{1/3}$ (so $E\to0$), gives $\lim K_n^2\ge M(X)$. \qed

\begin{remark}
The inputs used are the all-ones matrix and the two families $e^{hs_i}$ (rows) and $e^{ht_j}$ (columns) in the sign averages, together with the full rank-two family $e^{hs_it_j}$ in \cref{lem:cutnorm}. All of them have nonnegative rank at most two: a matrix $e^{hs_it_j}$ has at most two distinct rows and two distinct columns, and it is a blow-up of the positive $2\times2$ matrix $\bigl(\begin{smallmatrix}e^h&e^{-h}\\ e^{-h}&e^h\end{smallmatrix}\bigr)$, which is the sum of its two (nonnegative) rows placed as rank-one matrices. In \cref{sec:corners} the test set is reduced further.
\end{remark}

\section{The critical constant from above}\label{sec:upper}

\begin{theorem}\label{thm:upper}
Fix $A>0$, $h=A/\sqrt n$, $X=A^2/2$. There are monotone circuits $F_n$ of size $n^{O(1)}$ and a constant $c_A>0$ such that for all sufficiently large $n$
\[
\frac{\sup_{x\in\cB_h}F_n(x)/P_n(x)}{\inf_{x\in\cB_h}F_n(x)/P_n(x)}\ \le\ M(X)-c_A\frac{\log n}{n}.
\]
In particular, after rescaling, $F_n$ approximates $\per$ within factor $\sqrt{M(X)}\,(1-c'_A\log(n)/n)$ on $\cB_h$, and part \textup{(i)} of \cref{thm:C} holds, including the case $A=A_K$.
\end{theorem}

Throughout, $x_{ij}=e^{hz_{ij}}$ with $\abs{z_{ij}}\le1$, and $z$ is decomposed as in \eqref{eq:anova} with mean squares $R,C,W$, so that $\mu^2+R+C+W\le1$. Fix a minimiser $q\in[0,1)$ of $\phi_X$ with $q\neq1-q^2$ (\cref{lem:Mprops}(iii)), let $m$ be the nearest integer to $qn$ and $p=m/n$. Constants implied by $O(\cdot)$ depend on $A$ (and $q$) only, never on $z$ or $n$.

\subsection{The estimator}\label{ssec:estimator}

Let $Y$ be a uniformly random $m$-subset of the rows (the \emph{inside} rows). Given $Y$, run the following experiment.
\begin{enumerate}[label=(\arabic*)]
\item Each \emph{outside} row $i\notin Y$ chooses a uniformly random column $J_i$, independently.
\item A uniformly random $m$-subset $\mathcal J$ of the columns is chosen, and each $j\in\mathcal J$ chooses an independent uniformly random row $\iota(j)\in Y$.
\end{enumerate}
The experiment selects $n$ entries (with repetitions allowed), namely $(i,J_i)$ for $i\notin Y$ and $(\iota(j),j)$ for $j\in\mathcal J$. Let $S=\sum z$ over the selected entries. The conditional expectation of the product of the selected entries is
\begin{equation}\label{eq:estimator}
\E\bigl[e^{hS}\bigm|Y\bigr]=\prod_{i\notin Y}\Bigl(\frac1n\sum_{j}x_{ij}\Bigr)\cdot\binom nm^{-1}e_m(y_1,\dots,y_n),\qquad y_j=\frac1m\sum_{i\in Y}x_{ij},
\end{equation}
where $e_m$ is the elementary symmetric polynomial of degree $m$ (for $m=0$ the second factor is $1$). It is computed by a monotone circuit of size $O(n^2)$, using the recurrence $e_k(y_1,\dots,y_l)=e_k(y_1,\dots,y_{l-1})+y_le_{k-1}(y_1,\dots,y_{l-1})$. Note that $\binom nm^{-1}e_m(y)=P_n(\tilde y)$ for the matrix $\tilde y$ with $m$ rows equal to $y$ and $n-m$ rows equal to $\one$.

The experiment has the right mean: $\E[S\mid Y]=\frac1n\sum_{i\notin Y}\sum_jz_{ij}+\sum_j\frac mn\cdot\frac1m\sum_{i\in Y}z_{ij}=n\mu$, exactly as for the permutation sum $S_*=\sum_iz_{i\pi(i)}$. The subset $Y$ balances two errors: in the variance excess of $S$ over $S_*$, row fluctuations enter with coefficient $p$ and column fluctuations with coefficient $1-p^2$ (\cref{lem:variance}). Averaging the construction with its transpose exchanges $R$ and $C$. We shall modify step (1) slightly (\cref{ssec:boundary}) and replace the uniform choice of $Y$ by a fixed distribution on polynomially many subsets (\cref{ssec:derand}).

\subsection{A zero-free region and the cumulant expansion}\label{ssec:zerofree}

\begin{lemma}\label{lem:zerofree}
Let $\delta=0.06$ and $\theta=0.3$, and let $\mathcal U_N$ be the set of complex $N\times N$ matrices with $\abs{a_{ij}-1}\le\delta$ for all $i,j$. Then for every $N\ge1$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\per a\neq0$ for every $a\in\mathcal U_N$;
\item if $a,b\in\mathcal U_N$ differ in a single row or a single column, the angle between the complex numbers $\per a$ and $\per b$ is at most $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $N=1$, (a) is clear and the angle in (b) is at most $2\arcsin\delta<\theta$. Let $N\ge2$, and let $a,b\in\mathcal U_N$ differ only in row $1$ (columns are handled by transposition, as $\per a=\per a^{\top}$). Expanding along row $1$, $\per a=\sum_ja_{1j}\per a_j$ and $\per b=\sum_jb_{1j}\per a_j$, where $a_j\in\mathcal U_{N-1}$ is obtained by deleting row $1$ and column $j$. For $j\neq j'$, after reordering columns, $a_j$ and $a_{j'}$ differ in one column; reordering columns does not change permanents. By induction all $\per a_j$ are nonzero and pairwise within angle $\theta<\pi/2$, so they lie in a closed sector of opening $\theta$. Let $\sigma=\sum_j\per a_j$. Projecting onto the direction of any one of the $\per a_j$ gives $\abs\sigma\ge\cos\theta\sum_j\abs{\per a_j}$. Then
\[
\abs{\per a-\sigma}=\Bigl|\sum_j(a_{1j}-1)\per a_j\Bigr|\le\delta\sum_j\abs{\per a_j}\le\frac{\delta}{\cos\theta}\abs\sigma ,
\]
so $\per a\neq0$ and the angle between $\per a$ and $\sigma$ is at most $\arcsin(\delta/\cos\theta)$; the same holds for $\per b$. Hence the angle between $\per a$ and $\per b$ is at most $2\arcsin(\delta/\cos\theta)<0.126<\theta$.
\end{proof}

This is a variant, with different constants, of Barvinok's argument \cite{barvinok2016complex} (see also \cite{barvinok2017hafnians,barvinok2016book}), which yields zero-freeness for $\abs{a_{ij}-1}\le0.19$ and is the basis of his quasi-polynomial algorithms; for subsequent developments of the polynomial interpolation method see \cite{patelregts2017,barvinoksoberon2017} and, for the role of zero-free regions in statistical physics, \cite{leeyang1952,heilmannlieb1972}. We need only a small fixed radius.

A \emph{permanental experiment} is a random variable $S=\sum z$ over a random selection of entries such that, for complex $u$, $\E e^{uS}$ is a product of normalised permanents of (possibly rectangular, completed by rows of ones) matrices whose entries are averages of the numbers $e^{uz_{ij}}$. The uniform permutation sum, the experiment of \cref{ssec:estimator} conditional on $Y$, and its modification in \cref{ssec:boundary} conditional on $Y$ and the grouping, are permanental experiments, each with $n$ selected entries.

\begin{lemma}[cumulant expansion]\label{lem:cumulant}
For a permanental experiment $S$ with $n$ selected entries and $0\le h\le A/\sqrt n$,
\begin{equation}\label{eq:cumulant}
\log\E e^{hS}=h\E S+\frac{h^2}2\Var S+\frac{h^3}6\kappa_3(S)+O_A(n^{-1}),
\end{equation}
where $\kappa_3(S)=\E(S-\E S)^3$. Moreover $\Var S$ and $\kappa_3(S)$ are $O(n)$.
\end{lemma}

\begin{proof}
For $\abs u\le0.05$ and $\abs{z}\le1$ we have $\abs{e^{uz}-1}\le e^{0.05}-1<0.06$, and averages of such numbers satisfy the same bound. By \cref{lem:zerofree}, $\E e^{uS}\neq0$ on the disc $\abs u<0.05$, so $f(u)=\log\E e^{uS}$ is analytic there with $f(0)=0$. Since $\abs S\le n$, $\operatorname{Re}f(u)\le\log\E e^{\abs u\abs S}\le0.05n$. Write $f(u)=\sum_{k\ge1}c_ku^k$. On the circle $\abs u=\rho=0.04$ the harmonic function $0.05n-\operatorname{Re}f$ is nonnegative with mean $0.05n$, and for $k\ge1$, $c_k\rho^k=\frac1\pi\int_0^{2\pi}\operatorname{Re}f(\rho e^{it})e^{-ikt}\dd t=-\frac1\pi\int_0^{2\pi}(0.05n-\operatorname{Re}f(\rho e^{it}))e^{-ikt}\dd t$, so $\abs{c_k}\le0.1n\rho^{-k}$ (the Borel--Carath\'eodory argument, see e.g.\ \cite{lang1999}). The coefficients $c_1,c_2,c_3$ are the mean, half the variance and one sixth of the third cumulant, which is the third central moment. For $h\le A/\sqrt n\le\rho/2$ the tail is $\sum_{k\ge4}\abs{c_k}h^k\le0.2n(h/\rho)^4=O(A^4/n)$.
\end{proof}

\subsection{Variance and third moments}\label{ssec:moments-est}

For the inside experiment let $u_j,v_j,d_j$ be the mean, variance and third central moment of the numbers $(z_{ij})_{i\in Y}$, and write $\langle\cdot\rangle$ for averages over columns $j\in[n]$, with $\Var(u)=\langle(u-\langle u\rangle)^2\rangle$ and $\Cov(u,v)$ defined likewise.

\begin{lemma}\label{lem:insidecumulants}
Conditional on $Y$ (with $m\ge3$), the inside sum $S_{\rm in}$ and the outside sum $S_{\rm out}$ are independent, and
\begin{align*}
\frac1n\Var S_{\rm in}&=p\langle v\rangle+p(1-p)\frac n{n-1}\Var(u),\\
\frac1n\kappa_3(S_{\rm in})&=p\langle d\rangle+3p(1-p)\frac n{n-1}\Cov(u,v)+p(1-p)(1-2p)\frac{n^2}{(n-1)(n-2)}\langle(u-\langle u\rangle)^3\rangle,
\end{align*}
while $\Var S_{\rm out}$ and $\kappa_3(S_{\rm out})$ are the sums over $i\notin Y$ of the variance and the third central moment of the row $(z_{ij})_{j\le n}$.
\end{lemma}

\begin{proof}
Condition on $\mathcal J$. Then $S_{\rm in}$ is a sum of independent variables with means $u_j$, variances $v_j$ and third central moments $d_j$, $j\in\mathcal J$. By the laws of total variance and total cumulance,
\[
\Var S_{\rm in}=\E\sum_{j\in\mathcal J}v_j+\Var\sum_{j\in\mathcal J}u_j,\qquad \kappa_3(S_{\rm in})=\E\sum_{j\in\mathcal J}d_j+3\Cov\Bigl(\sum_{\mathcal J}u_j,\sum_{\mathcal J}v_j\Bigr)+\kappa_3\Bigl(\sum_{\mathcal J}u_j\Bigr).
\]
For a uniform $m$-subset the inclusion indicators have joint means $(m)_k/(n)_k$ for $k=1,2,3$ distinct indices, and the classical formulas for sampling without replacement give $\Var\sum_{\mathcal J}u_j=\frac{m(n-m)}{n-1}\Var(u)$, $\Cov(\sum_{\mathcal J}u,\sum_{\mathcal J}v)=\frac{m(n-m)}{n-1}\Cov(u,v)$ and $\kappa_3(\sum_{\mathcal J}u_j)=\frac{m(n-m)(n-2m)}{(n-1)(n-2)}\langle(u-\langle u\rangle)^3\rangle$. Dividing by $n$ gives the formulas. The outside statement is immediate from independence.
\end{proof}

The formulas of \cref{lem:insidecumulants} were checked by exhaustive enumeration for small $n$ (\cref{app:numerics}). Put
\[
L_Y=\frac{\Var S-\Var S_*}{n},\qquad B_Y=\frac{\kappa_3(S)-\kappa_3(S_*)}{n},\qquad T=R+C,\qquad U=1-\max(R,C).
\]
Note that $T+U\ge1$.

\begin{lemma}[variance excess]\label{lem:variance}
$L_Y=pR+(1-p^2)C+E_Y$ with $\abs{\E E_Y}+\E E_Y^2=O(1/n)$, the expectation being over $Y$.
\end{lemma}

\begin{proof}
If $m=0$ there is no randomness: the outside variance is $\frac1n\sum_i\frac1n\sum_j(c_j+w_{ij})^2=C+W$ and $\Var S_*/n=W\frac n{n-1}$ by \eqref{eq:permvar}, so $E_Y=O(1/n)$. Let $m\ge1$, so $p\ge q/2>0$ for large $n$. The outside contribution is $\frac1n\sum_{i\notin Y}V_i$ with $V_i=\frac1n\sum_j(c_j+w_{ij})^2\in[0,4]$; its mean over $Y$ is $(1-p)\frac1n\sum_iV_i=(1-p)(C+W)$, because $\sum_iw_{ij}=0$. In the inside contribution replace $u_j$ by the full column mean $\mu+c_j$ and the raw second moment $\frac1m\sum_{i\in Y}z_{ij}^2$ by its full-column analogue; this replaces $\langle v\rangle$ by $\frac1n\sum_j\frac1n\sum_i(r_i+w_{ij})^2=R+W$ and $\Var(u)$ by $C$, giving $p(R+W)+p(1-p)C+O(1/n)$. Finally $\Var S_*/n=W+O(1/n)$. Summing, the main term is $(1-p)(C+W)+p(R+W)+p(1-p)C-W=pR+(1-p^2)C$.

It remains to control the replacement errors. Each sample mean over $Y$ of numbers bounded by $1$ is an unbiased estimator of the full mean with mean square error $O(1/m)=O(1/n)$, by the two-index inclusion formula; the same holds for the outside average, which is a sample mean over the complement of $Y$. Every error term is a difference $\Pi(\hat\xi)-\Pi(\xi)$ where $\Pi$ is a product of at most two bounded sample means $\hat\xi$ with population values $\xi$, averaged over columns. For such a term $\abs{\Pi(\hat\xi)-\Pi(\xi)}\le C'\sum\abs{\hat\xi-\xi}$, and its expectation is $\Cov$-type, bounded by $O(1/n)$ by the Cauchy--Schwarz inequality. Averaging over columns and applying Jensen's inequality, $\E E_Y^2\le C''\max\E(\hat\xi-\xi)^2=O(1/n)$.
\end{proof}

\begin{lemma}[cubic excess]\label{lem:cubic}
$\E\abs{B_Y}\le O(\sqrt T+n^{-1/2})$ and $\E\abs{B_Y}\le O(\sqrt U+n^{-1/2})$.
\end{lemma}

\begin{proof}
All normalised cubic quantities in \cref{lem:insidecumulants} and in \eqref{eq:permthird}, divided by $n$, are Lipschitz functions of the array with respect to the mean absolute entry difference $\frac1{n^2}\sum_{ij}\abs{z_{ij}-z'_{ij}}$, uniformly in $Y$, with constants depending only on $q$: expand each into averages of products of at most three bounded entries, using $n/m=O(1)$ for the inside terms (or noting that the inside is absent when $m=0$). Adding a constant to the array changes no central moment.

\emph{First estimate.} Replace $z$ by $\mu+w$. Since $\frac1{n^2}\sum\abs{r_i+c_j}\le(R+C)^{1/2}=\sqrt T$ by orthogonality, this costs $O(\sqrt T)$. For the doubly centered array $w$ the outside third moments are the raw averages $\frac1n\sum_jw_{ij}^3$. The inside column means satisfy $\E_Y\abs{u_j}\le(\E_Yu_j^2)^{1/2}=O(n^{-1/2})$ because the full column means vanish; every term of \cref{lem:insidecumulants} involving $u$ therefore costs $O(n^{-1/2})$ in expectation, and the remaining inside term is $p\langle\frac1m\sum_{i\in Y}w_{ij}^3\rangle=\frac1{n^2}\sum_{i\in Y}\sum_jw_{ij}^3$. Together with the outside terms this gives $\frac1{n^2}\sum_{ij}w_{ij}^3$ for every $Y$, which equals $\kappa_3(S_*)/n$ up to $O(1/n)$ by \eqref{eq:permthird}.

\emph{Second estimate.} Suppose $R\ge C$, so $U=1-R$. Replace $z_{ij}$ by its raw row mean $a_i=\mu+r_i$; by orthogonality this costs $O((C+W)^{1/2})\le O(\sqrt U)$. For the array $(a_i)$ the permutation sum is constant, the outside terms vanish (each outside row is constant), all columns coincide, so $\Var(u)=\Cov(u,v)=0$, and $B_Y=p\,d_Y$, where $d_Y$ is the third central moment of $(a_i)_{i\in Y}$. Since $d_Y$ is a Lipschitz function of the sample means of $a,a^2,a^3$ over $Y$, $\E\abs{d_Y-d}=O(n^{-1/2})$, where $d$ is the population third central moment of $(a_i)_{i\le n}$. Finally $\abs d=O(\sqrt U)$: indeed $a_i\in[-1,1]$, $\abs{\bar a}=\abs\mu\le\sqrt{1-R}=\sqrt U$, and $\frac1n\sum_i\abs{a_i^3-a_i}\le\frac1n\sum_i(1-a_i^2)\le1-R=U$, so
\[
d=\overline{a^3}-3\bar a\,\overline{a^2}+2\bar a^3=\bar a\bigl(1-3\overline{a^2}\bigr)+2\bar a^3+O(U)=O(\sqrt U).
\]
If $C>R$, use the raw column means $b_j=\mu+c_j$ instead. Then the outside terms equal $(1-p)$ times the third central moment of $(b_j)$, the inside columns are constant over $Y$, and only the last term of \cref{lem:insidecumulants} survives; both are $O(\sqrt U)$ by the same computation.
\end{proof}

\subsection{A correction at the boundary}\label{ssec:boundary}

Put $b=\lceil\log n\rceil$. Modify step (1) as follows: permute the outside rows uniformly at random, split them into consecutive groups of size $b$ (the last group may be shorter), and let the rows of each group choose their columns \emph{without replacement}, independently between groups. Write $S'$ for the modified sum and fix $Y$ and the grouping $\mathcal G$. The expected product over a group $G$ is
\[
\frac1{(n)_{\abs G}}\sum_{\tau:G\hookrightarrow[n]}\prod_{i\in G}x_{i\tau(i)},
\]
the sum over injections divided by a falling factorial. It is computed by a monotone circuit of size $O(nb2^b)=O(n^{2}\log n)$: scan the columns, and for every subset $G'\subseteq G$ maintain the sum over injections of $G'$ into the columns scanned so far; the next column is either unused or assigned to one row of $G'$. The modified experiment is again permanental.

Let $D=D(Y,\mathcal G)=\sum\Cov_j(z_{ij},z_{i'j})$, the sum over ordered pairs $i\neq i'$ of outside rows lying in a common group, where $\Cov_j$ is the covariance over a uniform column $j$.

\begin{lemma}\label{lem:correction}
For fixed $Y$ and $\mathcal G$,
\[
\log\E[e^{hS'}\mid Y,\mathcal G]-\log\E[e^{hS}\mid Y]=-\frac{XD}{n(n-1)}+o(1/n),
\]
and over the random choice of $Y$ and $\mathcal G$,
\[
\E D=(1-p)n(b-1)C+O(b^2).
\]
\end{lemma}

\begin{proof}
For two distinct rows $i,i'$ of a group, the columns $(J_i,J_{i'})$ form a uniform pair of distinct columns, and a direct computation gives
\[
\Cov(z_{iJ_i},z_{i'J_{i'}})=\frac{n\bar z_i\bar z_{i'}-\sum_jz_{ij}z_{i'j}}{n(n-1)}=-\frac{\Cov_j(z_{ij},z_{i'j})}{n-1}.
\]
Means are unchanged. Hence the variance of a group sum changes by $-\frac1{n-1}$ times its contribution to $D$, and the quadratic term of the expansion changes by $-\frac{h^2}2\frac{D}{n-1}=-\frac{XD}{n(n-1)}$. For the higher-order terms compare, group by group, the law of the group sum under independent draws and under draws without replacement. Conditioning independent draws on having no collision shows that the two laws are within total variation distance $\binom b2/n\le b^2/n$. Under exponential tilting by $e^{uS_G}$, $0\le u\le h$, this remains $O(b^2/n)$ because $\abs{uS_G}\le hb=o(1)$. Let $g(u)$ be the difference of the two log moment generating functions of the group sum. Then $g(0)=g'(0)=0$, $g''(0)$ is the variance difference computed above, and $g'''(\xi)$ is the difference of the third central moments of the two tilted laws of a variable bounded by $b$, hence $O(b^3\cdot b^2/n)$ after expanding into raw moments. By Taylor's theorem, the cubic remainder is $O(h^3b^5/n)$ per group, hence $O(h^3b^4)=O(n^{-3/2}\log^4n)=o(1/n)$ over the at most $\lceil n/b\rceil$ groups. Summing over groups (which are independent) proves the first claim.

For the second claim, by symmetry every ordered pair of distinct rows has the same probability of lying in a common outside group, and the number of such ordered pairs is $(n-m)(b-1)+O(b^2)$. The average of $\Cov_j(z_{ij},z_{i'j})$ over ordered pairs $i\neq i'$ is
\[
\frac{1}{n(n-1)}\Bigl(\sum_{i,i'}\Cov_j(z_{ij},z_{i'j})-\sum_i\Var_j(z_{ij})\Bigr)=\frac{n^2C-n(C+W)}{n(n-1)}=C+O(1/n),
\]
since $\sum_{i,i'}\Cov_j(z_{ij},z_{i'j})=\frac1n\sum_j\bigl(\sum_i(c_j+w_{ij})\bigr)^2=n^2C$. Multiplying gives $\E D$.
\end{proof}

The size of the correction was confirmed numerically: at the extremal sign input (all row signs equal, half of the column signs positive) the exactly computed decrease of the symmetrised ratio agrees with the predicted $\frac12e^{X(1-q^2)}X(1-q)(b-1)/n$ to within $1\%$ at $n=6400$ (\cref{app:numerics}).

\subsection{Derandomisation}\label{ssec:derand}

All the estimates used so far persist if the uniform choice of $(Y,\mathcal G)$ is replaced by a suitable distribution on $O(n^2)$ choices. Consider, for each pair $(Y,\mathcal G)$, the vector consisting of the indicators $\one[i\in Y]$, the products $\one[i\in Y]\one[i'\in Y]$ and the indicators that $i,i'$ lie in a common outside group, for all rows $i,i'$. The average of these vectors under the uniform choice lies in their convex hull in a space of dimension $O(n^2)$, so by Carath\'eodory's theorem \cite{caratheodory1911} it is a convex combination of $O(n^2)$ of them. Under the resulting distribution:
\begin{itemize}
\item the proofs of \cref{lem:variance,lem:cubic} use only the means and second moments of sample means over $Y$ (even for products of several bounded sample means, which were controlled through $\abs{\Pi(\hat\xi)-\Pi(\xi)}\le C'\sum\abs{\hat\xi-\xi}$), hence only single and pairwise inclusion probabilities;
\item the computation of $\E D$ uses only the probabilities that pairs lie in a common group;
\item \cref{lem:cumulant} and the first part of \cref{lem:correction} hold for every fixed $(Y,\mathcal G)$.
\end{itemize}
The distribution does not depend on the input $z$, and its weights are nonnegative circuit constants.

\subsection{The ratio before symmetrisation}

Let $\mathcal F(x)$ be the average of the modified estimator over the derandomised distribution of $(Y,\mathcal G)$, and $H(z)=\mathcal F(x)/P_n(x)$. Put $a=qR+(1-q^2)C$ and $d=X(1-q)>0$.

\begin{lemma}\label{lem:ratio}
Uniformly over $z\in[-1,1]^{n\times n}$,
\begin{equation}\label{eq:ratio}
H(z)=e^{Xa}\Bigl(1-\frac{d(b-1)}nC\Bigr)+O\Bigl(\frac1n+\frac{\min(\sqrt T,\sqrt U)}{\sqrt n}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
For fixed $(Y,\mathcal G)$, \cref{lem:cumulant} applied to $S$ and $S_*$ together with \cref{lem:correction} gives
\[
\ell_{Y,\mathcal G}:=\log\frac{\E[e^{hS'}\mid Y,\mathcal G]}{P_n(x)}=XL_Y+\frac{A^3}{6\sqrt n}B_Y-\frac{XD}{n(n-1)}+O(1/n).
\]
Write $\ell=Xa+\eta$. Replacing $p$ by $q$ costs $O(1/n)$. By \cref{lem:variance,lem:cubic,lem:correction},
\[
\E\eta=-\frac{X(1-q)(b-1)C}{n}+O\Bigl(\frac1n+\frac{\min(\sqrt T,\sqrt U)}{\sqrt n}\Bigr),
\]
and $\E\eta^2=O(1/n)$, because $\E E_Y^2=O(1/n)$, $B_Y$ is bounded and $\abs D=O(nb)$. Since $\ell$ is uniformly bounded, $e^\eta=1+\eta+O(\eta^2)$, and $H=e^{Xa}\E e^{\eta}$ gives \eqref{eq:ratio}.
\end{proof}

\subsection{Closing the inequalities}

Let $H_s(z)=\frac12(H(z)+H(z^\top))$, the ratio for the average of the construction and its transpose. Transposition exchanges $R$ and $C$, so the leading term of $H_s$ is
\[
G(R,C)=\frac12\Bigl(e^{X(qR+(1-q^2)C)}+e^{X(qC+(1-q^2)R)}\Bigr).
\]

\begin{lemma}\label{lem:Gbounds}
On the triangle $R,C\ge0$, $R+C\le1$, there are constants $c_1,c_2>0$ with
\[
1+c_1T\le G(R,C)\le M(X)-c_2U .
\]
\end{lemma}

\begin{proof}
By $e^t\ge1+t$ and $q+1-q^2\ge1$, $G\ge1+\frac X2(q+1-q^2)T\ge1+\frac X2T$. For the upper bound, on the segment $R+C=1$ write $R=t$, $C=1-t$. The two exponents are affine in $t$ with slopes $\pm X\kappa$, $\kappa=q-(1-q^2)\neq0$, so $\frac{\dd^2}{\dd t^2}G\ge X^2\kappa^2$, while the endpoint values are both $\phi_X(q)=M(X)$. Hence $G(t,1-t)\le M-\frac{X^2\kappa^2}2t(1-t)$. For a general point with $T>0$, convexity of $G$ and $G(0,0)=1$ give
\[
G(R,C)\le(1-T)+T\,G(R/T,C/T)\le M-(1-T)(M-1)-\frac{X^2\kappa^2}{2}\frac{RC}{T}.
\]
Since $RC/T\ge\min(R,C)/2$ and $(1-T)+\min(R,C)=U$, the claim follows with $c_2=\min(M-1,X^2\kappa^2/4)$, which is positive as $M(X)>1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:upper}]
By \cref{lem:ratio} and symmetrisation,
\[
H_s=G(R,C)-\frac{d(b-1)}{2n}\Bigl(e^{X(qR+(1-q^2)C)}C+e^{X(qC+(1-q^2)R)}R\Bigr)+O\Bigl(\frac1n+\frac{\min(\sqrt T,\sqrt U)}{\sqrt n}\Bigr),
\]
and the subtracted term lies between $d(b-1)T/(2n)$ and $e^Xd(b-1)T/(2n)$.

\emph{Lower end.} For large $n$, $e^Xd(b-1)/(2n)\le c_1/2$, so by \cref{lem:Gbounds}
\[
H_s\ge1+\frac{c_1}2T-C_1\Bigl(\frac1n+\sqrt{\frac Tn}\Bigr)\ge1-\frac{C_2}n ,
\]
by completing the square in $\sqrt T$.

\emph{Upper end.} Absorbing $C_1\sqrt{U/n}\le\frac{c_2}2U+\frac{C_1^2}{2c_2n}$,
\[
H_s\le M-\frac{c_2}2U-\frac{d(b-1)}{2n}T+\frac{C_3}n\le M-\frac{d(b-1)}{2n}(T+U)+\frac{C_3}n\le M-\frac{d(b-1)}{2n}+\frac{C_3}{n},
\]
where we used $c_2/2\ge d(b-1)/(2n)$ for large $n$, and $T+U\ge1$.

Hence $\sup H_s/\inf H_s\le(M-\frac{d(b-1)}{2n}+\frac{C_3}n)/(1-\frac{C_2}n)\le M-\frac{d\log n}{4n}$ for large $n$, since $b\to\infty$. Multiplying the circuit by the reciprocal of the geometric mean of the explicit bounds $1-C_2/n$ and $M-\frac{d(b-1)}{2n}+\frac{C_3}n$ yields a factor $<\sqrt{M(X)}$, and multiplying by $n!$ gives an approximation of $\per$. The size is $O(n^2)$ choices of $(Y,\mathcal G)$ times $O(n^3)$ gates per choice, times two for the transpose.
\end{proof}

\begin{remark}[beyond the threshold by $\log n/n$]\label{rem:finite-size}
In fact, for each fixed $\gamma>0$ one may take $A=A_K+\gamma\log(n)/n$, allowing the exponent of the polynomial size to depend on $\gamma$. Keep $q$ fixed at a minimiser for $X_K=A_K^2/2$ with $q<1$, and use $b=\lceil L\log n\rceil$ for fixed $L\ge1$. The error $O(h^3b^4)$ in \cref{lem:correction} is still $o(1/n)$ and $2^b=O(n^{L\log2})$. In \cref{lem:Gbounds} replace $M(X)$ by $\phi_X(q)$, since the proof uses only the endpoint value. The constants in that lemma stay bounded away from zero near $X_K$. Thus the ratio of extrema is at most
\[
 \phi_X(q)-\frac{X(1-q)L\log n}{4n}
 \le K^2+\left(C_K\gamma-\frac{X_K(1-q)L}{4}\right)\frac{\log n}{n}
\]
for all sufficiently large $n$, by the mean value theorem. Choosing $L>4C_K\gamma/(X_K(1-q))$ proves the assertion.
\end{remark}

\begin{remark}[numerical illustration]\label{rem:numerics-upper}
The unmodified estimator (without boundary correction, with uniform $Y$ and $m=\mathrm{round}(qn)$) can be evaluated exactly on the two-type sign matrices $x_{ij}=e^{hs_it_j}$ through hypergeometric sums (\cref{app:formulas}). At $A=A_2$ the ratio of the largest to the smallest value of $H_s$ over a $21\times21$ grid of sign counts equals $4.155$, $4.071$, $4.032$, $4.016$ and $4.008$ for $n=50,100,200,400,800$, converging to $M(X_2)=4$ from above; the excess is close to $6.4/n$. The largest value occurs when all row signs are equal and about half of the column signs are positive, as predicted by the analysis. The boundary correction lowers the supremum by an amount of order $\log(n)/n$, which dominates the excess of order $1/n$ and pushes the ratio below $4$; see \cref{app:numerics}.
\end{remark}

\section{Restricted test sets}\label{sec:corners}

The lower bounds of \cref{sec:principle,sec:lower} use comparisons on specific finite sets of inputs. In this section we show that much smaller and more structured test sets suffice, and we draw consequences for signed circuits and for randomised mixtures.

\subsection{An asymmetric corner test}

Let $V_h=\{e^{-h},e^h\}^m$ be the set of corners of $\cB_h$ in $m$ variables; the point $\one$ is their coordinatewise geometric midpoint.

\begin{theorem}[corner test]\label{thm:corner}
Let $P$ be multilinear and satisfy the hypotheses of \cref{thm:A} \textup{(}arbitrary fixed uniformity $r$\textup{)}, and let $F$ be computed by a monotone circuit of size $s$ with $F(\one)>0$. Put
\[
\mathcal R=\frac{\max_{v\in V_h}F(v)/P(v)}{F(\one)/P(\one)} .
\]
Then $\log\mathcal R\ge c\,nh^2$ or $\log(s+1)\ge c\,nh-C\log(n+1)$, with constants as in \cref{thm:A} \textup{(}$c$ possibly halved\textup{)}.
\end{theorem}

The test only asks how much the circuit can overshoot at some corner given its value at one interior point. No lower estimate at any corner is used.

\begin{proof}
By \cref{lem:multiaffine}(i) $F$ is convex in each variable separately, while $P$ is affine in each variable. Let $B=\max_vF(v)/P(v)$. If $F\le BP$ at all points whose first $k$ coordinates are arbitrary in $[e^{-h},e^h]$ and whose remaining coordinates are corners, then for the $(k+1)$-st coordinate the chord of $F$ lies above $F$ and below $BP$; by induction $F\le BP$ on the whole box. In particular $\mathcal R\ge1$, and after normalisation at $\one$,
\[
\frac{F(x)}{F(\one)}\le\mathcal R\frac{P(x)}{P(\one)}\qquad(x\in\cB_h).
\]
In the proof of \cref{thm:A}, the only comparisons used, in \cref{lem:signtest} and in the suppression step, are of exactly this form with $K^2$ in place of $\mathcal R$. Repeating the proof with $\mathcal R$ in place of $K^2$ proves the claim.
\end{proof}

\begin{remark}[why interpolation alone needs the centre]
A lower estimate at the midpoint does not follow by convexity from lower estimates at the corners. In one variable let $a=e^{-h}$, $b=e^h$, $D\ge2$, and interpolate $x$ at $a$ and $b$ by $F(x)=u+vx^D$ with $v=(b-a)/(b^D-a^D)$ and $u=a-va^D$. Since $(b^D-a^D)/(b-a)=\sum_{k<D}a^kb^{D-1-k}>a^{D-1}$ we have $u>0$, and $F(1)=a+v(1-a^D)\to a=e^{-h}$ as $D\to\infty$. Products of independent copies over $m$ variables are exact at all corners and have a ratio tending to $e^{-hm}$ at $\one$. Thus interpolation alone cannot recover the interior estimate. For the high-entropy examples \cref{thm:twodense} supplies a different proof on corners alone. Under a degree restriction the interior test can be dispensed with for bipartite perfect matchings (\cref{thm:twovalue}).
\end{remark}

\subsection{What cancellation buys}

Let $G$ be an arithmetic circuit with addition, subtraction, multiplication and arbitrary real constants. Let $G^\sharp$ be obtained by replacing every subtraction by an addition and every constant by its absolute value. Then $G^\sharp$ is monotone, has the same size, and $G^\sharp(x)\ge\abs{G(x)}$ for $x\ge0$. The polynomial $G^\sharp$ records the total absolute contribution, before cancellation, of the distributive expansion of the circuit (counting repeated uses of gates).

\begin{corollary}[cancellation alternative]\label{cor:cancel}
Let $P$ be as in \cref{thm:corner} and suppose $\abs{G(\one)}\ge P(\one)/K$ and $\abs{G(v)}\le KP(v)$ for all corners $v$. Then either $\log(s+1)\ge cnh-C\log(n+1)$, or at some corner $v$
\[
G^\sharp(v)\ge e^{cnh^2}P(v)/K\qquad\text{and}\qquad G^\sharp(v)\ge e^{cnh^2}K^{-2}\abs{G(v)} .
\]
\end{corollary}

\begin{proof}
Apply \cref{thm:corner} to $G^\sharp$, using $G^\sharp(\one)\ge\abs{G(\one)}\ge P(\one)/K$: at a corner $v$ attaining $\mathcal R$ we get $G^\sharp(v)/P(v)\ge e^{cnh^2}G^\sharp(\one)/P(\one)\ge e^{cnh^2}/K$, and $\abs{G(v)}\le KP(v)$.
\end{proof}

Thus a small signed circuit approximating within factor two at these inputs must, for fixed $h>0$, exhibit an exponentially large ratio of absolute contributions to output at some corner. This is a statement about a specified distributive expansion, not about the numerical stability of floating-point evaluation; the connection between cancellation and monotone complexity is a classical theme \cite{valiant1980negation,schnorr1976,jukna2016tropical,hrubes2020}.

\subsection{Finite mixtures and the source of randomness}

\begin{corollary}[mixtures]\label{cor:mixtures}
Let $P$ satisfy the hypotheses of \cref{thm:corner}. Suppose a random choice among $D$ monotone circuits of size at most $s$ has expected output at least $P(\one)/K$ at $\one$ and at most $KP(v)$ at every corner $v$. Then
\[
2\log K\ge cnh^2\qquad\text{or}\qquad\log D+\log(s+4)\ge cnh-C\log(n+1).
\]
\end{corollary}

\begin{proof}
The expected output is computed by a monotone circuit of size at most $D(s+3)$, weighting the $D$ outputs by their probabilities and adding. Its corner ratio is $\mathcal R\le K^2$, and \cref{thm:corner} applies.
\end{proof}

For example, for fixed $h>0$ a factor-two estimate \emph{in expectation} on these inputs, built from polynomial-size branches, needs $\Omega(n)$ random bits. Sampling a uniform permutation (with entropy $\log_2(n!)$ bits) and multiplying its weight by the number of matchings gives an unbiased estimator, so the bound concerns the number of branches rather than unbiasedness. A guarantee with high probability, without control of the mean, is outside the scope of this corollary; it is treated in \cref{sec:lists,sec:shrinking}.

\subsection{Rank two suffices at every radius}

For the permanent, \cref{thm:lower} shows that the sharp critical constant is already forced by the all-ones matrix and the sign matrices $e^{hs_it_j}$. We now show that the same inputs also force the size law $\log s=\Omega(nh)$ in the whole range $A/\sqrt n\le h\le1$, with a short self-contained argument that applies to sparse averages of permutations as well.

For $m\ge1$ independent uniform permutations $\pi_1,\dots,\pi_m$ (repetitions allowed) let
\[
P^{(m)}(x)=\frac1m\sum_{k=1}^m\prod_{i=1}^nx_{i\pi_k(i)}.
\]
We write $\mathcal T_t$ for the set of sign matrices $e^{ts_it_j}$ of radius $t$.

\begin{theorem}[rank-two size law]\label{thm:ranktwo}
There is an absolute constant $A_0$ such that the following hold for $A_0/\sqrt n\le h\le1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every monotone circuit approximating $\per$ within factor two on $\{\one\}\cup\mathcal T_h$ has size $e^{\Omega(nh)}$.
\item With probability $1-o(1)$ over the permutations, simultaneously for all $h\in[A_0/\sqrt n,1]$, the minimum size $s$ of a monotone circuit approximating $P^{(m)}$ within factor two on $\{\one\}\cup\bigcup_{0<t\le h}\mathcal T_t$ satisfies
\[
\log(s+1)=\Theta\bigl(\log n+\min(\log m,nh)\bigr).
\]
\end{enumerate}
\end{theorem}

The upper bound in (ii) follows from direct summation, size $O(mn)$, or from \cref{thm:sampling}, size $e^{2nh+O(\log n)}$, whose union bound over corners covers all the test inputs.

\subsubsection{One product per multiplication gate}

Normalise at $\one$: for the monomial law $\mu_F$ of the circuit and the target law $\mu_P$ (uniform on the permutations, or on the $m$ sampled permutations), every test input $x$ satisfies $\E_{\mu_F}x^a\le4\,\E_{\mu_P}x^a$. Let $d$ be the degree and $\Delta$ the total absolute deviation of the row and column counts from one. Testing row signs and column signs separately, as in \cref{lem:signtest}, gives
\begin{equation}\label{eq:rank2defect}
\E_{\mu_F}\Delta\le\frac{2\log4}{\log\cosh h}\le\frac{8\log 4}{h^2},
\end{equation}
since $\log\cosh h\ge h^2/4$ for $0<h\le1$; for the sampled target this uses that each permutation contributes $\prod_ie^{hs_i}$ under a row-sign test. Moreover $\abs{d-n}\le\Delta$.

We use a simpler decomposition than \cref{lem:decomp}. At each node split the polynomial into its \emph{low} part (degrees $<n/3$) and \emph{high} part (degrees $\ge n/3$). Sums propagate high parts linearly, and at a product node with children $U,V$,
\[
(UV)_{\rm high}=U_{\rm high}V+U_{\rm low}V_{\rm high}+(U_{\rm low}V_{\rm low})_{\rm high}.
\]
Inputs have no high part for $n>3$. Unfolding this linear recurrence and grouping all paths ending at the same base term $(U_{\rm low}V_{\rm low})_{\rm high}$ writes $F_{\rm high}$ as a sum of at most $s$ products, one for each multiplication gate, of a \emph{first factor} with all degrees in $[n/3,2n/3)$ and a nonnegative context. Sampling from a product samples its two factors independently.

Put $\delta=1/2000$. Choosing $A_0$ large, \eqref{eq:rank2defect} and Markov's inequality show that the products with conditional mean defect at most $\delta n$ carry at least half of the total mass; the low part of the output has defect larger than $2n/3$ and therefore small mass.

\subsubsection{Finding the test}

Fix a product as above. For every row or column $v$ let $x_v$ be the probability that the first factor hits $v$ and $y_v$ the probability that the context hits $v$, and colour $v$ \emph{plus} if $x_v\ge1/2$ and \emph{minus} otherwise. Let $b_v=\E\abs{N_v-1}$ be the local expected defect, where $N_v$ is the multiplicity of $v$. By independence of the factors,
\[
b_v\ge x_vy_v+(1-x_v)(1-y_v)\ge\min(x_v,1-x_v).
\]
Call the context the \emph{wrong} factor at a plus vertex and the first factor the wrong factor at a minus vertex. The probability that the wrong factor hits $v$ is at most $2b_v$ (use $b_v\ge x_vy_v\ge y_v/2$ at a plus vertex, and $b_v\ge x_v$ at a minus vertex). Since every multiplicity above one is charged to the defect, the expected wrong multiplicity is at most $3b_v$, and the expected multiplicity of $v$ in the first factor differs from the plus indicator by at most $3b_v$ (at a plus vertex use $1-x_v\le b_v$). Summing over rows, the number of plus rows differs from the expected degree of the first factor by at most $3\delta n$, and likewise for columns. Hence both plus classes have size in $[n/4,3n/4]$.

Let $\Gamma$ be the number of selected entries (with multiplicity) joining a plus vertex to a minus vertex. Every such entry has a wrong endpoint, so $\E\Gamma\le3\delta n$. On the sign test $s_i=\pm1$ for plus/minus rows, $t_j=\pm1$ for plus/minus columns, at radius $t$, the logarithm of a monomial is $t(d-2\Gamma)$, so by Jensen the normalised product value is at least
\begin{equation}\label{eq:prodvalue}
\exp\bigl(t\,\E(d-2\Gamma)\bigr)\ge e^{(1-7\delta)nt}.
\end{equation}

\subsubsection{Uniform and empirical cuts}

\begin{lemma}\label{lem:uniformcut}
For a balanced colouring \textup{(}classes of sizes in $[n/4,3n/4]$ on both sides\textup{)}, let $\Gamma_\pi$ be the number of rows $i$ whose colour differs from that of $\pi(i)$. Then for $0<t\le1$,
\[
\E e^{-2t\Gamma_\pi}\le\Bigl(1-\frac{1-e^{-2t}}4\Bigr)^{n/4}\le e^{-nt/20}.
\]
\end{lemma}

\begin{proof}
The plus rows, at least $n/4$ of them, are mapped to a uniformly random set of columns of the same size. At least a quarter of the entire column population is minus. Give minus columns the weight $e^{-2t}$ and plus columns the weight $1$. The expectation of the product of the weights of a uniform $k$-subset is the normalised elementary symmetric mean $e_k(w)/\binom nk$, which is at most the $k$-th power of the arithmetic mean by Maclaurin's inequality \cite{hlp1952}. The mean is at most $1-(1-e^{-2t})/4$. For the last step use $1-e^{-2t}\ge(1-e^{-2})t$ for $t\le1$, by concavity.
\end{proof}

\begin{proof}[Proof of \cref{thm:ranktwo}\textup{(i)}]
For the uniform target, \cref{lem:uniformcut} with $t=h$ shows that the target value at the sign test of the chosen product is at most $e^{nh-nh/20}$. Comparing with \eqref{eq:prodvalue}, a product of mass fraction $\omega$ satisfies $\omega e^{(1-7\delta)nh}\le4e^{nh-nh/20}$, so $\omega\le4e^{-nh(1/20-7\delta)}$. The retained products have total mass at least $1/2$ and number at most $s$, so $s\ge\frac18e^{0.0465\,nh}$.
\end{proof}

For the empirical target a sharper estimate is needed when $m$ is small. Applying \cref{lem:uniformcut} at $t=1$ and Markov's inequality, $\Pr\{\Gamma_\pi<n/100\}\le e^{0.02n-0.05n}=e^{-0.03n}$ for each balanced colouring. Call the permutation $\pi_k$ \emph{exceptional} for a colouring if $\Gamma_{\pi_k}<n/100$.

\begin{lemma}\label{lem:empirical}
With probability $1-o(1)$, for every balanced colouring the fraction of exceptional permutations among $\pi_1,\dots,\pi_m$ is at most $100/m+2e^{-0.005n}$.
\end{lemma}

\begin{proof}
There are at most $4^n$ colourings. If $m\le e^{0.01n}$, the probability that some colouring has at least $100$ exceptional permutations is at most $4^n\binom m{100}e^{-3n}\le4^nm^{100}e^{-3n}\le(4e^{-2})^n=o(1)$. If $m>e^{0.01n}$ let $k=\lceil me^{-0.005n}\rceil$; the probability that some colouring has at least $k$ exceptional permutations is at most $4^n\binom mke^{-0.03nk}\le4^n(eme^{-0.03n}/k)^k\le4^n(e^{1-0.025n})^{k}=o(1)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:ranktwo}\textup{(ii)}, lower bound]
On the event of \cref{lem:empirical}, the target value at radius $t$ of the sign test of a retained product is at most $e^{nt}\bigl(100/m+2e^{-0.005n}+e^{-nt/50}\bigr)$, and the comparison with \eqref{eq:prodvalue} at radius $t$ bounds the mass fraction of the product by
\[
\omega\le4e^{7\delta nt}\bigl(100/m+2e^{-0.005n}+e^{-nt/50}\bigr).
\]
Comparison directly at radius $h$ could lose an exponential factor when $m$ is small; this is why the test set contains all radii $t\le h$, while the defect estimate \eqref{eq:rank2defect} still uses radius $h$. For $m\ge2$ put $t=\min(h,100\log(m)/n)$. Then $1/m\le e^{-nt/100}$, $e^{-0.005n}\le e^{-0.005nt}$ and $7\delta<0.005$, so $\omega\le412e^{-0.0015nt}$. Summing over retained products gives $\log s\ge0.0015\,nt-O(1)=\Omega(\min(nh,\log m))$. For every $m\ge1$, a retained product has expected defect at most $\delta n$, while every row that its monomials never use contributes $1$ to the defect; hence it reads at least $(1-\delta)n$ distinct rows, and the circuit has at least $(1-\delta)n$ input nodes. This gives the term $\log n$.
\end{proof}

\begin{remark}
In the critical window $h=A/\sqrt n$ with $A$ fixed, \cref{thm:ranktwo} requires $A\ge A_0$, while \cref{thm:lower} gives the sharp constant from the same inputs. Conversely \cref{thm:ranktwo} covers the full range $A_0/\sqrt n\le h\le1$ with explicit constants and applies to sparse targets, where the decomposition of \cref{lem:decomp} and the extremal analysis of \cref{sec:lower} are not needed.
\end{remark}

\subsection{A single extra input on a rank-two positive semidefinite family}\label{ssec:principal}

Let $J=J_N$ be the all-ones matrix, $0<h\le1$, $a=e^{-h}$, $b=e^h$ and
\[
X_S=aJ+(b-a)\one_S\one_S^\top\qquad(S\subseteq[N]).
\]
Each $X_S$ is positive semidefinite with nonnegative rank at most two, and so is every positive entrywise power; its larger entries form a principal block.

\begin{theorem}[principal blocks]\label{thm:principal}
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the family $\{X_S\}$ alone, monotone circuits of size $O(N^2)$ approximate $\per$ within factor $1.21$.
\item On the family $\{X_S\}\cup\{J\}$, the minimum size of a monotone circuit approximating $\per$ within factor two is $\exp(\Theta(Nh))$ for $A_0/\sqrt N\le h\le1$, for a sufficiently large constant $A_0$.
\item On the family $\{X_S\}\cup\{J\}$, arithmetic circuits with subtraction of size $O(N)$ compute $\per$ exactly.
\end{enumerate}
\end{theorem}

Thus a single additional input, the all-ones matrix, turns a polynomial problem into an exponential one for monotone circuits, while circuits with subtraction remain linear.

\begin{proof}[Proof of \textup{(i)} and \textup{(iii)}]
Choosing $k$ rows and $k$ columns in $S$ that use the second summand, matching them, and completing the permutation gives
\begin{equation}\label{eq:perXS}
\per(X_S)=\sum_{k=0}^N(N-k)!\,k!\,a^{N-k}(b-a)^ke_k(\one_S)^2 .
\end{equation}
Replace each indicator $\one_S(i)$ by $v_i=(X_{ii}/b)^{2N}$, which equals $1$ on $S$ and $z=e^{-4hN}$ elsewhere. The right side of \eqref{eq:perXS} with $v$ in place of $\one_S$ equals $\per(aJ+(b-a)vv^\top)$, and every entry of this matrix exceeds the corresponding entry of $X_S$ by a factor at most $1+(e^{2h}-1)z$. Hence the permanent increases by a factor at most
\[
\exp\bigl(N(e^{2h}-1)e^{-4hN}\bigr)\le\exp\bigl(2hNe^{-2hN}\bigr)\le e^{1/e}<1.45 .
\]
The vector $v$ costs $O(N\log N)$ gates by repeated squaring, all $e_k(v)$ cost $O(N^2)$ gates by the recurrence adjoining one variable at a time, and \eqref{eq:perXS} adds $O(N)$ gates with nonnegative constants. Rescaling by $1.45^{-1/2}$ gives factor $1.45^{1/2}<1.21$. This proves (i).

For (iii), $\per(X_S)$ depends only on $\abs S$, and the traces $\operatorname{tr}X_S=Na+\abs S(b-a)$ are distinct. Let $f$ be the interpolation polynomial of degree at most $N$ with $f(\operatorname{tr}X_S)=\per X_S$, and output
\[
f(\operatorname{tr}X)+(N!-f(N))\frac{\sum_i(X_{ii}-a)(X_{ii}-b)}{N(1-a)(1-b)} .
\]
The correction vanishes at every $X_S$ and equals $N!-f(N)$ at $J$, whose trace is $N$; Horner's rule gives linear size.
\end{proof}

The lower bound in (ii) holds in a more general setting. Let $D\ge1$ be fixed and let $P$ be the edge polynomial of a permutation-invariant probability distribution on loopless $D$-regular multigraphs on $[N]$: each graph contributes its probability times its edge monomial, with multiplicity. Put $n=DN/2$. Examples are the normalised hafnian ($D=1$), undirected Hamilton cycles ($D=2$), and uniform relabellings of any regular template. For the normalised permanent take $D=2$, $n=N$, and the multigraph $\{\{i,\pi(i)\}:i\in[N]\}$ of a uniform permutation, where loops are kept and count twice towards the degree; on symmetric matrices this polynomial is $\per(X)/N!$.

\begin{theorem}\label{thm:principal-lower}
For either choice there is $c=c(D)>0$ such that the following holds. If a monotone circuit of size $s$ computes $F$ with $F(J)\ge1/K$ and $F(X_S)\le KP(X_S)$ for all $S\subseteq[N]$, where $K\ge1$, then
\[
\log K+1\ge cnh^2\qquad\text{or}\qquad\log(s+n)\ge cnh .
\]
\end{theorem}

The upper bound $\exp(O(Nh))$ in \cref{thm:principal}(ii) follows from the sampling argument of \cref{thm:sampling} with a union bound over the $2^N+1$ inputs, and the lower bound from \cref{thm:principal-lower} with $cA_0^2>\log2+1$.

\begin{proof}[Proof of \cref{thm:principal-lower}]
It suffices to derive a contradiction from a sequence along which $\log K+1=o(nh^2)$ and $\log(s+n)=o(nh)$. Let $\mu_F$ be the monomial law of $F$ normalised at $J$; opposite orientations of a pair $ij$ are identified, since $X$ is symmetric. Write $d$ for the degree, $u_i$ for the incidence counts (a loop counts twice), $\Delta=\sum_i\abs{u_i-D}$ and $L=2\log K$. The hypothesis becomes $\E_{\mu_F}X_S^a\le e^LP(X_S)$. The empty and full blocks give, by Jensen's inequality, $h\abs{\E d-n}\le L$. Note $2\abs{d-n}\le\Delta$.

\emph{Step 1: incidence errors.} Fix $q\in(0,1/2)$, $p=1-q$, and let $B_i$ be independent Bernoulli variables of mean $p$, $S=\{i:B_i=1\}$ and $\xi_i=B_i-p$. Since $(X_S)_{ij}=e^{h(2B_iB_j-1)}$ and $B_iB_j=p^2+p(\xi_i+\xi_j)+\xi_i\xi_j$ (also for loops, as $B_i^2=B_i$), dividing both sides of the comparison by $\exp\bigl(h(2p^2-1)n+2hpD\sum_i\xi_i\bigr)$ turns the logarithm of a monomial into
\[
H=h(2p^2-1)(d-n)+2hp\sum_i(u_i-D)\xi_i+2h\sum_{ij\in a}\xi_i\xi_j ,
\]
edges counted with multiplicity. For a target graph only the last term survives. Its nonloop edges can be greedily coloured with $R=2D-1$ colours into matchings; on a matching the summands $\xi_i\xi_j$ are independent, centred, bounded by $1$ and have second moment $p^2q^2$. By $e^y\le1+y+y^2e^{\abs y}/2$ at $y=2Rh\xi_i\xi_j$ and H\"older's inequality across colours, the nonloop part has exponential moment at most $\exp(C_Dnh^2q^2)$. In the permutation case the loops are the fixed points, which are disjoint from the nonloop edges; their number $Z$ satisfies $\E\binom Zk=1/k!$, so $\E e^{2Z}\le\exp(e^2-1)$. Consequently
\begin{equation}\label{eq:pb-upper}
\log\E_{a\sim\mu_F,\,S}e^{H}\le L+C_Dnh^2q^2+e^2-1 .
\end{equation}
For a fixed monomial $a$ change the means of the Bernoulli variables to $p_i=p+\kappa hpq\,\sgn(u_i-D)$, $0<\kappa<1$. By the Gibbs variational principle (Donsker--Varadhan \cite{donskervaradhan1975}), $\log\E e^H\ge\E'H-\mathrm{KL}$, where the relative entropy is at most $\sum_i(p_i-p)^2/(pq)\le N\kappa^2h^2pq$ by $\log y\le y-1$. Under the changed law $\E'\xi_i=\kappa hpq\sgn(u_i-D)$, so the linear term has expectation $2\kappa h^2p^2q\Delta$, nonloop quadratic terms have expectation at least $-\kappa^2h^2p^2q^2$ each, and loops contribute nonnegatively. Applying Jensen's inequality over $\mu_F$ and comparing with \eqref{eq:pb-upper},
\[
-L+2\kappa h^2p^2q\,\E\Delta-2\kappa^2h^3p^2q^2\,\E d-N\kappa^2h^2pq\le L+C_Dnh^2q^2+e^2-1 .
\]
Dividing by $2\kappa h^2p^2qn$ and using $L+e^2=o(nh^2)$, $\E d/n\to1$, we obtain $\limsup\E\Delta/n=O_D(\kappa+q/\kappa)$. Taking $q=\kappa^2$ and letting $\kappa\to0$ gives $\E_{\mu_F}\Delta=o(n)$.

\emph{Step 2: a principal block.} Fix a small $\beta>0$ and apply \cref{lem:decomp} to the degrees in $[n/2,2n]$, which carry mass $1-o(1)$. There are at most $(s+n)^{O_\beta(1)}=\exp(o(nh))$ products, and by Markov's inequality those with conditional mean defect $o(n)$ carry mass $1-o(1)$. Fix such a product, with first factor of degree in $(\beta n/2,\beta n]$. Sample the first factor twice, $A_1,A_1'$, with a common independent sample of the remaining factors. By the triangle inequality through the demand vector $D\one$, $\E\norm{u(A_1)-u(A'_1)}_1=o(n)$, so some fixed first draw $\alpha$ satisfies $\E\norm{u(\alpha)-u(A_1')}_1=o(n)$. Let $S$ be the set of vertices covered by $\alpha$; then $\abs S\le2\beta n$, and a fresh first draw has in expectation at least $\beta n/2-o(n)$ edges inside $S$. Since $\log(X_S)_{ij}=h$ inside $S$ and $-h$ elsewhere, Jensen's inequality shows that the normalised product value at $X_S$ is at least $\exp(-hn+\beta hn-o(hn))$.

For the target, $P(X_S)=e^{-hn}\E e^{2hI}$ where $I$ counts edges inside $S$. In the loopless case relabel uniformly; in a colour class (a matching) the probability that $k$ specified edges all land inside $S$ is at most $(\abs S/N)^{2k}$, and expanding the exponential moment in indicators and applying H\"older across colours gives $\log\E e^{2hI}\le(n/R)(e^{2Rh}-1)(\abs S/N)^2$. For permutations, the probability that $k$ specified rows of $S$ are mapped into $S$ is at most $(\abs S/N)^k$, giving $\log\E e^{2hI}\le\abs S^2(e^{2h}-1)/N$. Both bounds are $O_D(\beta^2hn)$, which is at most $\beta hn/4$ for small $\beta$. The comparison therefore bounds the mass of every retained product by $e^{L-3\beta hn/4+o(hn)}\le e^{-\beta hn/2}$ for large $n$. Their number is $\exp(o(hn))$, contradicting their total mass $1-o(1)$.
\end{proof}

\section{Applications: sparse graphs, Hamilton paths, collisions and designs}\label{sec:applications}

\subsection{A degree threshold for bipartite perfect matchings}

For a bipartite graph $G$ with parts of size $n$ let $P_G$ be the sum of the edge monomials of its perfect matchings.

\begin{maintheorem}[cubic threshold]\label{thm:cubic}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G$ has maximum degree at most two, $P_G$ has an exact monotone circuit of linear size.
\item There are simple cubic bipartite graphs $G_n$ on $n+n$ vertices, for all sufficiently large $n$, such that for every $0<h\le1$ every monotone circuit of size $s$ approximating $P_{G_n}$ within factor $K$ on $\{e^{-h},1,e^h\}^{E(G_n)}$ satisfies $\log K\ge cnh^2$ or $\log(s+1)\ge cnh-C\log(n+1)$, with absolute constants $c,C>0$. In particular, for every fixed $0<h\le1$, factor-two approximation requires size $e^{\Omega(n)}$.
\end{enumerate}
\end{maintheorem}

This is a worst-case threshold: disjoint copies of a fixed cubic graph remain easy, since the permanent of a block-diagonal matrix is the product of the block permanents. The theorem is in the spirit of classical complexity dichotomies for counting perfect matchings by degree; compare the $\#$P-completeness of the permanent \cite{valiant1979permanent}, the lower bounds for perfect matchings in regular bipartite graphs \cite{schrijver1998,voorhoeve1979}, and the matching polynomial of sparse graphs \cite{godsil1981,heilmannlieb1972}.

\begin{proof}[Proof of \textup{(i)}]
The components of $G$ are isolated vertices, paths and cycles. A path on an even number of vertices has a unique perfect matching, an even cycle has two, and an odd component has none. Multiply the component polynomials; if some component has none, output the constant $0$.
\end{proof}

\subsubsection{A deterministic criterion}

Let $a=\log(3/e)>0$. Choose $\eps>0$ and an integer $L$ with $(3\eps+2/L)\log2<a/4$.

\begin{lemma}\label{lem:cubic-criterion}
Let $G$ be a simple cubic bipartite graph on $2n$ vertices such that, for a constant $\alpha>0$,
\begin{enumerate}[label=\textup{(\alph*)}]
\item every set of $s\le2\alpha n$ vertices induces at most $(1+\eps)s$ edges, and
\item $G$ has at most $\eps n$ cycles of length at most $L$.
\end{enumerate}
Then the uniform distribution on perfect matchings of $G$ satisfies the partition hypothesis with parameters $(\alpha,\rho,a/2)$, for any $0<\rho<1$ with $\rho\log(3e/\rho)<a/4$.
\end{lemma}

\begin{proof}
By the van der Waerden bound applied to the doubly stochastic matrix $\frac13\mathrm{Adj}(G)$, $G$ has at least $3^nn!/n^n\ge e^{an}$ perfect matchings \cite{egorychev1981,falikman1981}; see also \cite{gurvitsleake2026}. Fix a partition into parts of size at most $2\alpha n$ and let $D$ be the set of edges internal to the parts. The cycle space of $D$ over $\mathbb F_2$ has dimension $\sum(m_\kappa-v_\kappa+1)$ over the components $\kappa$ of $D$, with $v_\kappa$ vertices and $m_\kappa$ edges. Trees contribute $0$. Every component lies in a part, so by (a) a component containing a cycle contributes at most $\eps v_\kappa+1$. Components with at most $L$ vertices that contain a cycle contain distinct short cycles, so there are at most $\eps n$ of them by (b), and there are at most $2n/L$ components with more than $L$ vertices. Hence $\dim\le3\eps n+2n/L$.

Fix the set of crossing edges used by a perfect matching. The symmetric difference of two perfect matchings with the same crossing set lies in $D$ and has even degrees, hence lies in the cycle space; subtracting a fixed completion injects the completions into the cycle space. So at most $2^{(3\eps+2/L)n}<e^{an/4}$ perfect matchings use a given crossing set. The number of crossing sets of size less than $\rho n$ is at most $\sum_{i<\rho n}\binom{3n}i\le(3e/\rho)^{\rho n}<e^{an/4}$. Therefore at most $e^{an/2}$, i.e.\ at most an $e^{-an/2}$ fraction, of the perfect matchings have fewer than $\rho n$ crossing edges, uniformly in the partition.
\end{proof}

\subsubsection{Existence by three permutations}

\begin{lemma}\label{lem:cubic-exist}
For suitable $\alpha>0$ and all large $n$, the superposition of three independent uniform perfect matchings of $K_{n,n}$ is, with probability bounded away from zero, a simple cubic graph satisfying \textup{(a)} and \textup{(b)}.
\end{lemma}

\begin{proof}
\emph{Simplicity.} Given the first matching, the permutations avoiding it are counted by the permanent of the complement of a permutation matrix, which by van der Waerden is at least a fraction $(1-1/n)^n\to e^{-1}$ of all permutations; given two disjoint matchings, a fraction at least $(1-2/n)^n\to e^{-2}$ avoids both. So simplicity has probability at least $e^{-3}-o(1)$.

\emph{Local sparsity.} Fix a set of $s\le2\alpha n$ vertices, $u$ on the left and $v$ on the right, and let $t=\lfloor(1+\eps)s\rfloor+1$. If at least $t$ edges are induced, then some $t$ of the $3u$ coloured left slots land in the $v$ right vertices. For given slots this has probability at most $(v/n)^t$, since within a colour the images are sampled without replacement and the colours are independent. By a union bound the probability that some set of size $s$ violates (a) is at most
\[
\binom{2n}s2^{3s}\Bigl(\frac sn\Bigr)^{(1+\eps)s}\le\Bigl[16e\Bigl(\frac sn\Bigr)^{\eps}\Bigr]^s .
\]
Choose $\alpha$ with $16e(2\alpha)^\eps<1/2$. The sum over $s\le\sqrt n$ is $O(n^{-\eps/2})$ and the sum over $\sqrt n<s\le2\alpha n$ is at most $2^{1-\sqrt n}$.

\emph{Short cycles.} For fixed even $\ell\ge4$ there are at most $(2n)^\ell3^\ell$ prescriptions of the vertices and colours of an $\ell$-cycle; a consistent prescription fixes $\ell$ distinct values of the three permutations and has probability at most $(n-\ell)^{-\ell}$. So the expected number of $\ell$-cycles is $O(6^\ell)$, and by Markov's inequality there are at most $\eps n$ cycles of length at most $L$ with probability $1-o(1)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cubic}\textup{(ii)}]
Combine \cref{lem:cubic-criterion,lem:cubic-exist} with \cref{thm:A} (for $r=2$ the grid is $\{e^{-h},1,e^h\}$). The graphs do not depend on $h$ or $K$.
\end{proof}

\subsubsection{Two values under a degree restriction}

\begin{theorem}[two values]\label{thm:twovalue}
Let $P$ be a bipartite perfect matching family satisfying the partition hypothesis. If the output polynomial of an approximating circuit has degree at most $n$, then the conclusion of \cref{thm:A} holds for approximation on $\{1,e^h\}^E$, with modified constants.
\end{theorem}

\begin{proof}
Work with $\tilde F(x)=F(e^hx)$ and $\tilde P(x)=P(e^hx)$, i.e.\ sample the monomials of $F$ at the all-high input, weighting each coefficient by $e^{h\deg}$. Give each edge incident to a left vertex $v$ the weight $e^{h(1+\sigma_v)/2}\in\{1,e^h\}$ with independent signs $\sigma_v$. Divide by the value at the all-high input and multiply by $\exp(\frac h2\sum_v(1-\sigma_v))$. For a target matching this gives exactly $1$. For a circuit monomial of degree $d$ with left incidences $u_v$, the sign average of the result is
\[
e^{h(n-d)/2}\prod_{v\ \text{left}}\cosh\Bigl(\frac h2(u_v-1)\Bigr)\ \ge\ \prod_{v\ \text{left}}\cosh\Bigl(\frac h2(u_v-1)\Bigr),
\]
since $d\le n$. Hence the argument of \cref{lem:signtest} bounds the expected left defect under the tilted law by $2\log K/\log\cosh(h/2)$; repeat on the right. The product decomposition is unchanged, with masses evaluated at the all-high point, and lowering the crossing edges from $e^h$ to $1$ is exactly the suppression test of \cref{ssec:suppression}.
\end{proof}

\subsection{Two levels without a degree restriction}

We can remove the degree restriction for a high-entropy family. The proof also covers partial matchings of vanishing density. A marked edge below is an edge whose increment above the lower input level is used in the expansion. Multiple uses of the same edge produce just one mark.

\begin{theorem}\label{thm:twodense}
Fix $r\ge2$, $A\ge0$ and $B_0>1$. Let $P$ have nonnegative coefficients supported on matchings of size $k$ in a simple $r$-uniform hypergraph on $rn$ vertices, $1\le k\le n$. Assume
\[
 \max_M\mu_P(M)\le e^{Ak}(k/n^r)^k .
\]
For $1<B\le B_0$ put $q=1-1/B$. There are constants $c,C>0$ depending only on $r,A,B_0$ such that, if $q^2k^2/n\ge C$, a monotone circuit of size $s$ approximating $P$ within factor $K$ on $\{1,B\}^E$ satisfies
\[
 \log K\ge c q^2 k^2/n \quad\text{or}\quad \log(s+1)\ge c qk .
\]
The lower comparison need only hold in expectation under independent, equally likely input levels.
\end{theorem}

\begin{proof}
Write $x_e=1+(B-1)z_e$ for bits $z_e$. Expanding the circuit without collecting terms gives contributions $w\one_{\{S\subseteq H\}}$, where $w\ge0$, $H$ is the set of high inputs, and $S$ is the set of edges marked by choosing the increment. Let $Z=\E F$, $\mu=\E P$ under independent fair bits. Sample a term with probability $w2^{-|S|}/Z$, force its marked bits high and toss fair bits elsewhere. Equivalently $H$ has density $F_H/Z$ relative to fair bits, and given $H$ one samples proportionally to the contributions at $H$. At this fixed input a sum gate selects a child proportionally to its value, a product gate takes the union of independent child samples, and a high variable marks its edge with probability $q$. Low variables and constants never mark. Independent samples are used for different occurrences of a shared gate.

\emph{Detecting distinct conflicts.}
Let $D(S)=\sum_v(\deg_S(v)-1)_+$. Independently assign each edge to one of its $r$ vertices uniformly, then give all edges assigned to a vertex the same fair bit, independent between vertices. For each fixed assignment, matchings see independent bits. A term's expectation increases by $2^{D'}$, where $D'$ counts excess marks assigned to vertices. Hence $\E 2^{D'}\le K\mu/Z\le K^2$ under the original term law. At a vertex incident to $d>0$ marked edges choose one distinguished edge. Each of the other $d-1$ edges contributes to a lower bound on the excess when both it and that distinguished edge are assigned there, with probability $1/r^2$. By Jensen, $\E e^{tD(S)}\le K^2$ for $t=(\log 2)/r^2$. Under the biased law of $H$ the event $F_H<\mu/(4K)$ has probability at most $1/4$. By Markov we may fix $H$ with
\[
 F_H\ge\mu/(4K),\qquad \E_H e^{tD(S)}\le4K^2 ,
\]
where $\E_H$ refers to the conditional law.

\emph{Suppressing marks.}
For a small fixed $\eta>0$ and any set $L$ of at most $\eta n^r$ edges, the probability under $\mu_P$ of at least $j=\lceil k/8\rceil$ hits in $L$ is at most
\[
 e^{Ak}(k/n^r)^k\binom kj(\eta n^r)^j((rn)^r)^{k-j}/k!
 \le (2er^r e^A)^k\eta^{k/8}\le e^{-(2+\log B_0)k}.
\]
Indeed, order the edges, specify $j$ positions, ignore compatibility and divide by $k!$. Keep all high bits inside $L$ and independently retain each high bit outside $L$ with probability $u=1/(64B_0)$. Writing $\ell=\log B$, the mean target value is at most
\[
 P(\one)(1+u(B-1))^k(B^{k/8}+B^k e^{-(2+\log B_0)k})
 \le2P(\one)e^{9k\ell/64}.
\]
Since $\mu=P(\one)((1+B)/2)^k\ge P(\one)e^{k\ell/2}$, the upper comparison and the fixed choice of $H$ give, simultaneously for all such $L$,
\begin{equation}\label{eq:marked-supp}
 \E_H u^{|S\setminus L|}\le 8K^2e^{-7kq/64}.
\end{equation}

\emph{Stopping in the circuit.}
We now work with circuits of laws of sets, whose operations are binary mixtures and unions of independent draws. Choose $\alpha>0$ small and $J=\lceil3r/\alpha\rceil+2$ so $2J\alpha^r\le\eta/2$. Put $p=\kappa qk/n$ for a small fixed $\kappa>0$. For any one law call a vertex active if it is nonisolated and, after excluding any single incident edge, the probability of hitting a remaining incident edge is at least $p$. Call a law broad if it has at least $\alpha n$ active vertices. Otherwise call it narrow. For each narrow law designate all edges inside the active vertices and one exceptional incident edge per nonisolated inactive vertex leaving hit probability below $p$. There are at most $(\alpha n)^r+rn$ designated edges. The expected number of inactive vertices with a nonexceptional hit is at most $rnp$.

From a broad root descend along one path. At a mixture follow the sampled child if broad, otherwise stop, recording the narrow child. At a union follow a fixed broad child if there is one, otherwise stop and record both narrow children. Leaves are narrow. The context is the union of the other children at unions passed on the way. Conditional on reaching gate $g$ (event $R_g$), this context is independent of the draw at $g$. Its law is unchanged on conditioning further on a particular stop record there. Indeed, previous choices do not constrain the independent randomness at the occurrence reached, and every path to $g$ gives the same internal law. For a circuit of size $s'$ this conditional context has a circuit of size $O(s'+1)$. Propagate reach probabilities from the root, adding an independent sibling by union at each product passage. At merges mix incoming context laws proportionally to their reach probabilities. This adds at most a constant number of operations per wire.

Let $h_g$ be the conditional probability of stopping at $g$ given $R_g$, and $W$ the sum of $h_g$ over visited gates. Then $\E W=1$ and $\E W^2\le2$. Indeed, writing $W_{<g}$ for the previous sum, conditioning on the past gives
\[
 \E\sum_{g\ {\rm visited}}h_g W_{<g}
 =\E W_{<{\rm stop}}
 =1-\E\sum_{g\ {\rm visited}}h_g^2 .
\]
Expand the square to obtain the bound.

\emph{Extracting independent factors.}
Maintain two lists of independent laws, each with a further independent residual draw from the same residual law. Initially both lists are empty and the residual has the output law. The union in list one, including its residual, is a component of the output mixture with weight $w$, initially one. List two is auxiliary. Let $D_i$ be the excess of the respective union. Initially $\sum_i\E e^{tD_i}\le8K^2$.

If the residual is narrow, append it to the first list and finish. Otherwise run the descent on its circuit. For a stop record at $g$, append the recorded narrow factors to list one and the full law of $g$ to list two. Replace the residual by the conditional context. The new first union has the previous law conditioned on this record, so multiply $w$ by the record probability. The new second union has its previous law conditioned only on $R_g$. These assertions use the context independence just proved, and remain valid after replacing the context by its law circuit.

If the previous moment sum with exponent $t'$ was at most $M$, average the new moments with exponent $t'/2$ over records. The first average is at most $\sqrt M$ by Cauchy--Schwarz. The second is
\[
 \sum_g\Pr(R_g)h_g\E[e^{t'D_2/2}\mid R_g]
 =\E[W e^{t'D_2/2}]\le\sqrt{2M}.
\]
There are at most $2s'$ records, so those of probability below $1/(4(s'+1))$ have total mass at most $1/2$. By Markov, one may choose a record of at least this probability and moment sum at most $12\sqrt M$. For up to $J$ iterations, context sizes remain $O_J(s+1)$, exponents are at least $t/2^J$, and logarithms of moment sums are at most $\log(8K^2)+2\log12$. Hence
\[
 \E D_i\le C_1(1+\log K),\qquad w\ge[C_2(s+1)]^{-J}.
\]

Assume $\log K<c_0q^2k^2/n$. If $J$ records are extracted, the auxiliary factors have more than $3rn$ active memberships. Some pair shares at least $rn/\binom J2$ active vertices. At each, one factor hits with probability at least $p$, and independently the other hits a different edge with conditional probability at least $p$. Thus $\E D_2\ge rnp^2/\binom J2$, a contradiction for small $c_0$ and large $q^2k^2/n$.

The first list now contains fewer than $2J$ narrow factors. Their designated edges form a set $L$ of size at most $\eta n^r$ for large $n$. Assign each marked edge outside $L$ to an inactive endpoint witnessing a nonexceptional hit in a factor using it. Assignments beyond the first at each vertex are bounded by its excess. Thus the expected number of such edges is at most $2Jrnp+C_1(1+\log K)$. Positivity, Jensen and \eqref{eq:marked-supp} yield
\[
 w u^{2Jr\kappa qk+C_1(1+\log K)}\le8K^2 e^{-7qk/64}.
\]
Choose $\kappa$ so $2Jr\kappa\log(1/u)<1/64$, then $c_0$ small enough also that $(2+C_1\log(1/u))c_0<1/64$. Since $q^2k^2/n\le qk$, increasing the threshold absorbs fixed constants and yields $w\le e^{-qk/32}$. The lower bound on $w$ proves the size alternative.
\end{proof}

\begin{corollary}\label{cor:partial}
For complete $r$-partite hosts with $n$ vertices in each class, and complete $r$-uniform hosts on $rn$ vertices, write $P$ for the uniform $k$-matching polynomial. At fixed factor $K>1$ the minimum log size is $\Theta(qk)$ on either $\{1,B\}^E$ or $[1,B]^E$ if $qk\ge A_K''\sqrt n$ for sufficiently large $A_K''$. If $qk\le a_K\sqrt n$ for sufficiently small $a_K>0$, a power of the mean entry times $P(\one)$ suffices.
\end{corollary}

\begin{proof}
Each host has at least $\binom nk^r(k!)^{r-1}\ge e^{-(r-1)k}(n^r/k)^k$ matchings. Apply \cref{thm:twodense}. Sampling as in \cref{thm:sampling}, dividing each term by $B^k$ at a corner, gives size $\exp(O_K(qk+\log(n+1)))$ since $\ell=\log B\le B_0q$.

Let $\bar x$ be the mean of the $m$ edge weights and $Z_i$ the mean weight product of a uniform $i$-matching. We show $|\log Z_k-k\log\bar x|=O_{r,B_0}(q^2 k^2/n)$. For $k>n/2$ generate $k$ edges from independent permutations of the parts or by grouping a single permutation of all vertices. A transposition changes the log product by at most $2\ell$. Its log moment and $k\log\bar x$ both differ from the mean log product by $O_r(n\ell^2)$ by \cref{lem:exposure,lem:hoeffding}, as required.

For $i<k\le n/2$ every $i$-matching leaves a fraction $f_i$ of edges available, equal to $(1-i/n)^r$ or $\binom{r(n-i)}r/\binom{rn}r$, bounded below in terms of $r$. Let $p_e$ be the probability that $e$ is available under the product-weighted $i$-matching law. Appending a uniform available edge to a uniform matching gives a uniform matching, whence
$Z_{i+1}/Z_i=\sum_e p_e x_e/(mf_i)$ and $\sum_e p_e=mf_i$.
Swapping two vertices within a class changes at most two weights, so each vertex has coverage probability at most $B^2 i/n$ by comparison with the average. In the nonpartite case use all vertices as a single class. Transporting $e$ to $e'$ by at most $r$ disjoint swaps changes a matching weight by a factor in $[B^{-2r},B^{2r}]$ and only if some moved vertex is covered. Therefore
$|p_e-p_{e'}|\le(B^{2r}-1)2rB^2 i/n=O_{r,B_0}(qi/n)$.
The same bound holds for $|p_e-f_i|$. Subtracting $\bar x$ from the displayed ratio leaves $\sum_e(p_e-f_i)(x_e-1)/(mf_i)=O_{r,B_0}(q^2i/n)$. Both quantities compared are at least one, so summing their log differences proves the claim.
\end{proof}

\subsection{Hamilton paths and cycles}

A path or cycle monomial is the product of the variables of its arcs; paths are counted in traversal order and cycles once modulo rotation. Splitting each vertex $i$ into an outgoing point $i^+$ and an incoming point $i^-$ turns arc sets of Hamilton cycles into perfect matchings, and arc sets of Hamilton paths into matchings missing two points (\cref{ex:families}(d)).

\begin{maintheorem}[Hamilton paths and cycles]\label{thm:paths}
Throughout, $0<h\le1$ and $N$ is sufficiently large.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $G_N$ be regular tournaments on $N$ vertices, or more generally oriented graphs whose in- and outdegrees are all $aN+o(N)$ for a fixed $a>3/8$. For the Hamilton path polynomial and for the Hamilton cycle polynomial of $G_N$, every monotone circuit approximating it within factor $K$ on $\{e^{-h},1,e^h\}^{E(G_N)}$ satisfies $\log K\ge cNh^2$ or $\log(s+1)\ge cNh-C\log(N+1)$. The same holds after keeping an arbitrary $e^{-O(N)}$ fraction of the paths or cycles.
\item For every fixed $g\ge3$ there are strongly connected oriented graphs on $N=gn$ vertices, for all large $n$, with all in- and outdegrees equal to three and directed girth at least $g$, for which the same alternative holds for Hamilton paths and cycles. Moreover there is $\xi_g>0$ such that the alternative holds, with uniform constants, for the polynomial of directed paths of every length between $N-1-\lfloor\xi_gN\rfloor$ and $N-1$.
\end{enumerate}
\end{maintheorem}

\begin{proof}[Proof of \textup{(i)}]
By the theorem of Ferber, Krivelevich and Sudakov \cite{fks2017}, extending Cuckler's theorem for regular tournaments \cite{cuckler2007}, $G_N$ has $(aN/e)^N(1+o(1))^N$ Hamilton cycles. Cutting a cycle at an arc gives a Hamilton path, which determines the cycle through its closing arc, so there are at least as many Hamilton paths. Distinct paths (cycles) have distinct arc sets, so after splitting vertices the largest normalised coefficient is at most $e^{O(N)}N^{-N}$, and \cref{prop:counting,thm:A} apply with $r=2$.
\end{proof}

\begin{remark}[Brukhman's directed path theorem]
Brukhman \cite{brukhman2026} gave an elementary proof of Thomass\'e's conjecture that every oriented graph of minimum outdegree $d$ contains a directed path of length $2d$; the bound is sharp for regular tournaments on $2d+1$ vertices, see also Cheng and Keevash \cite{chengkeevash2024} for earlier progress. In the cyclic tournament on $\Z_{2d+1}$ (with $i\to i+1,\dots,i+d$) following successive residues gives a path of the sharp length $2d$, and \cref{thm:paths}(i) shows that even approximating the total weight of all such paths within factor two needs $\exp(\Omega(d))$ monotone gates for every fixed $0<h\le1$. Cheng and Folz \cite{chengfolz2026} prove the stronger length $2d+1$ outside disjoint unions of regular tournaments of order $2d+1$. The approximation lower bound uses the abundance of paths and is independent of these existence results.
\end{remark}

\begin{example}[layered hosts]
Split $N=gd$ vertices into $g\ge3$ cyclically ordered layers of size $d$ and include every arc from a layer to the next. A Hamilton cycle chooses bijections between successive layers whose composite on the first layer is a single $d$-cycle. There are exactly $(d!)^{g-1}(d-1)!$ choices: the first $g-1$ bijections are free, the composite is one of the $(d-1)!$ cyclic permutations, and it determines the last bijection. For fixed $g$ this is $N^Ne^{-O_g(N)}$, so the cycle polynomial satisfies the alternative.
\end{example}

\begin{proof}[Proof of \textup{(ii)}]
Let $B$ be a cubic bipartite graph on $n+n$ vertices as in \cref{lem:cubic-criterion}, with $p\ge e^{an}$ perfect matchings. Take $g$ layers of size $n$ and place a relabelled copy of $B$ between each layer and the next, with the left side in the departing layer. All in- and outdegrees are three, there are no reverse pairs, and every directed cycle has length divisible by $g$.

\emph{Many Hamilton cycles.} There are $p^g$ tuples of perfect matchings of the transitions. Apply a uniformly random permutation to the destination labels of the last transition. For every fixed tuple the composite bijection on the first layer becomes uniform, so it is a single cycle with probability $(n-1)!/n!=1/n$. Averaging, some labelling yields at least $p^g/n$ Hamilton cycles; in particular the graph is strongly connected.

\emph{Partition hypothesis for cycles.} After splitting vertices, the incidence graph is the disjoint union of the $g$ copies of $B$. Fix a partition of the $2N$ points into parts of size at most $(\alpha/g)2N=2\alpha n$. Its restriction to the first transition has parts of size at most $2\alpha n$, so among all $p^g$ tuples a fraction at most $e^{-an/2}$ has fewer than $\rho n$ crossings on this transition. Hence at most a fraction $ne^{-an/2}$ of the Hamilton cycles have fewer than $\rho n=(\rho/g)N$ crossings.

\emph{Paths.} A Hamilton path makes $gn-1$ steps, so it starts in the layer following its end layer; exactly one transition carries a matching missing one left and one right point, and all others carry perfect matchings. By the proof of \cref{lem:cubic-criterion}, on each transition the number of matchings with prescribed unmatched points and fewer than $\rho n$ crossings on that transition is at most $e^{an/2}$. With at most $N^2$ choices of the endpoints, at most $N^2e^{aN/2}$ Hamilton paths have fewer than $\rho n$ crossings, while there are at least $p^g/n\ge e^{aN}/n$ Hamilton paths. Thus both families satisfy the partition hypothesis with parameters depending only on $g$.

\emph{Many lengths.} For a length $N-1-j$, cut every Hamilton cycle at a fixed opening and keep the prefix of that length. Each prefix has at most $3^{j+1}$ completions to a Hamilton cycle, by the outdegree bound, so there are at least $e^{aN}/(n3^{j+1})$ such paths; their matchings miss $2(j+1)$ points. For a prescribed set of missing points the even-subgraph count of \cref{lem:cubic-criterion} applies to every transition, so the fraction of these paths with fewer than $\rho n$ crossings is at most
\[
n3^{j+1}\binom{2N}{2j+2}e^{-aN/2}\le e^{-aN/4}
\]
for $0\le j\le\xi_gN$ with $\xi_g$ small, by $\binom mk\le(em/k)^k$. Since \cref{thm:A} allows up to $b_0(n)=\Omega(n)$ missing points, decreasing $\xi_g$ further gives the claim.
\end{proof}

For each fixed $K>1$, \cref{thm:sampling} and \cref{thm:paths} give logarithmic size $\Theta(Nh)$ on the whole box for $A'_K/\sqrt N\le h\le1$, for all these hosts. The lower bound needs only three values per arc.

\subsection{Collisions of independent factors}\label{ssec:collisions}

A partial matching may leave most points uncovered, and counting deviations from perfect coverage then loses the signal. We measure repeated incidences instead. Let the variables represent $r$-sets of points among at most $Bn$ points (different labels may represent the same set), and let $P$ be homogeneous of degree $n$ with nonnegative coefficients. Write $u_v$ for incidence counts. Assume one of:
\begin{itemize}
\item \emph{partial matchings}: $u_v\le1$ for all target monomials; put $b_v=0$;
\item \emph{fixed demands}: $u_v=b_v$ for prescribed integers $b_v\in[0,D]$ and all target monomials.
\end{itemize}
Here $r,B,D$ are constants.

\begin{definition}[collision hypothesis]\label{def:collision}
For every small $\tau>0$ there are $\beta\in(0,1)$ and $\lambda>0$ such that for every list of at most $8/\beta$ sets of at most $r\beta n/\tau$ points each, the set $W$ of labels lying wholly inside at least one listed set satisfies, for large $n$,
\begin{equation}\label{eq:collision}
\Pr_{\mu_P}\{\text{at least }n/8\text{ occurrences in }W\}\le e^{-\lambda n}.
\end{equation}
\end{definition}

\begin{theorem}[collision theorem]\label{thm:collision}
Under the collision hypothesis, for $0<h\le1$, every monotone circuit of size $s$ approximating $P$ within factor $K$ on $\cB_h$ satisfies $\log K\ge cnh^2$ or $\log(s+n)\ge cnh$, with $c>0$ depending on $r,B,D$ and the hypothesis. If $P$ is multilinear with polynomially many variables, the minimum size for factor two is $\exp(\Theta(nh))$ for $A/\sqrt n\le h\le1$ with $A$ large.
\end{theorem}

\begin{proof}
Suppose, along a sequence, $\log K=o(nh^2)$ and $\log(s+n)=o(nh)$; in particular $nh/\log n\to\infty$. Normalise at $\one$, so $\E_{\mu_F}x^a\le K^2\E_{\mu_P}x^a$. The inputs $e^{\pm h}\one$ give $\Pr\{\abs{d-n}>\eps n\}\le2K^2e^{-\eps nh}=o(1)$ for every fixed $\eps>0$.

Fix $\tau$ small and $\beta,\lambda$ from \eqref{eq:collision}. By \cref{lem:decomp} the degrees in $[n/2,2n]$ split into $(s+n)^{O_\beta(1)}=e^{o(nh)}$ products of at most $8/\beta$ factors of degree at most $\beta n$. For fixed $\eta>0$, products of mass below $e^{-\eta nh}$ have total mass $o(1)$; retain the others with $\abs{d-n}\le\eps n$.

\emph{Light incidences.} In a retained product let $\mu_{iv}$ be the mean incidence of factor $i$ at $v$, and $S_i=\{v:\mu_{iv}>\tau\}$, so $\abs{S_i}\le r\beta n/\tau$. Let $W$ be the labels inside some $S_i$ and give them the log weight $t=h\min(1,\lambda/2)$, all others weight $0$. By \eqref{eq:collision} the normalised target value is at most $e^{tn/8}+e^{tn-\lambda n}\le2e^{tn/8}$. By Jensen the product's expected number of occurrences in $W$ is at most $n/8+(\log2+2\log K+\eta nh)/t\le n/4$ for small $\eta$ and large $n$. An occurrence outside $W$ in factor $i$ has an endpoint $v$ with $\mu_{iv}\le\tau$. Writing $\ell_v=\sum_{i:\mu_{iv}\le\tau}\mu_{iv}$, we get $\sum_v\ell_v\ge d-n/4\ge n/2$.

\emph{Sign test.} Let $\sigma_v$ be fair signs, put the log weight $z\sum_{v\in e}\sigma_v$ on the label $e$ with $z=ah/r$ for a small constant $a\in(0,1]$, multiply by $\exp(-z\sum_vb_v\sigma_v)$ and average. With $f(y)=\log\cosh(zy)$, Jensen gives
\begin{equation}\label{eq:collision-sign}
\E_{\mu_F}\sum_vf(u_v-b_v)\le2\log K+\Lambda,\qquad \Lambda=\begin{cases}rn\,f(1)&\text{(partial matchings)},\\0&\text{(fixed demands)},\end{cases}
\end{equation}
because a target partial matching of degree $n$ covers exactly $rn$ points.

\emph{Lower bound per product.} At a point $v$ round each independent factor count to adjacent integers preserving its mean; as in \cref{lem:BRBC} this decreases $\E f(u_v-b_v)$. The rounded sum $Y$ has mean $m_v=\sum_i\mu_{iv}$, $\Var Y\ge(1-\tau)\ell_v$, and, since $Y(Y-1)$ counts ordered pairs and distinct light factors contribute at least $\ell_v^2-\tau\ell_v$, $\E Y^2\ge m_v+\ell_v^2-\tau\ell_v$. Fix $\xi>0$, let $H=(1-\xi)z^2/2$ and $M=4D+10$ (with $D=1$ for matchings). For $m_v\le M$ we have $Y\le M+8/\beta$, and if $a$ is small then $f(y)\ge Hy^2$ on the relevant range, which gives
\[
\E f(Y)\ge H\bigl[m_v+\min(\ell_v^2,\ell_v)-\tau\ell_v\bigr]\quad\text{and}\quad \E f(Y-b_v)\ge H(1-\tau)\ell_v .
\]
For $m_v>M$ use Jensen and $f(m_v-b_v)\ge2Hm_v$. This holds at $m_v=M$ by Taylor expansion, since $(M-b_v)^2\ge2M$, and for larger $m_v$ because $y\mapsto f(y-b)/y$ is nondecreasing for $y\ge M$: its derivative has the sign of $yz\tanh w-\log\cosh w$ with $w=z(y-b)\ge0$, and $yz\tanh w\ge w\tanh w\ge\log\cosh w$. Since $\ell_v\le m_v$, the displayed bounds also hold for $m_v>M$.

\emph{Conclusion.} By the Cauchy--Schwarz inequality and $\sum_v\ell_v\ge n/2$, with at most $Bn$ points,
\[
\sum_v\min(\ell_v^2,\ell_v)\ge\sum_v\frac{\ell_v^2}{1+\ell_v}\ge\frac{(\sum_v\ell_v)^2}{Bn+\sum_v\ell_v}\ge\frac{n}{4B+2}.
\]
Since $\sum_vm_v=rd\ge r(1-\eps)n$ and $\sum_v\ell_v\le rd\le2rn$, the product's contribution to the left side of \eqref{eq:collision-sign} is, for partial matchings, at least
\[
Hn\Bigl[r(1-\eps)+\frac1{4B+2}-2r\tau\Bigr]\ \ge\ \Lambda+\frac{z^2n}{2}\Bigl[\frac{1-\xi}{4B+2}-r(\xi+\eps)-2r\tau\Bigr],
\]
using $\Lambda\le rnz^2/2$; for $\eps,\tau,\xi$ small in terms of $B,r$ the bracket is a positive constant. For fixed demands the light incidences alone give at least $H(1-\tau)n/2$. The retained products have mass $1-o(1)$ and all other contributions are nonnegative, while $\Lambda=O(nz^2)$; so \eqref{eq:collision-sign} gives $\log K=\Omega(nz^2)=\Omega(nh^2)$, a contradiction. The upper bound for multilinear $P$ is \cref{thm:sampling}.
\end{proof}

\begin{remark}
In an earlier formulation of this argument the matching case used $\Lambda=nf(1)$; the correct value is $rnf(1)$, the number of covered points being $rn$. The surplus $\frac{z^2n}{2}\cdot\frac{1-\xi}{4B+2}$ supplied by the collisions of light factors is what makes the corrected bound work.
\end{remark}

\subsection{Design polynomials}\label{ssec:designs}

For a family of configurations, each consisting of $n$ blocks, consider the sum of the products of the block variables, one variable per possible block. In each case below \cref{thm:collision} yields the size--accuracy alternative and the factor-two law
\[
s=\exp(\Theta(nh))\qquad(A/\sqrt n\le h\le1),
\]
with all structural parameters fixed and $A$ depending on them.

\begin{lemma}[counting shortcut]\label{lem:shortcut}
Suppose every configuration consists of $n$ distinct blocks, there are $M$ block labels, every unordered configuration has probability at most $e^{Cn}(n/M)^n$, and the fraction $p$ of labels in the set $W$ of \cref{def:collision} tends to zero, uniformly over lists, as $\beta\to0$ for fixed $\tau$. Then \eqref{eq:collision} holds.
\end{lemma}

\begin{proof}
Order the blocks of a configuration uniformly at random; since the blocks are distinct and $n!\ge(n/e)^n$, every ordered configuration has probability at most $e^{(C+1)n}M^{-n}$, i.e.\ at most $e^{(C+1)n}$ times its probability under independent uniform labels. Under independent uniform labels, at least $n/8$ hits in $W$ have probability at most $2^np^{n/8}$. Hence the probability in \eqref{eq:collision} is at most $e^{(C+1)n}2^np^{n/8}\le e^{-n}$ once $\beta$ is small.
\end{proof}

The shortcut tolerates reweighting by factors $e^{O(n)}$, in particular conditioning on events of probability $e^{-O(n)}$.

\begin{corollary}\label{cor:designs}
For fixed $r\ge2$, $D\ge1$, $1\le t<q$ and $\lambda\ge1$ where applicable, the factor-two law holds for the following polynomials.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Partial matchings of positive density:} all $n$-edge matchings of the complete $r$-uniform hypergraph on $m=\Theta(n)$ points ($m\ge rn$), or of the complete $r$-partite hypergraph with classes of sizes in $[n,Cn]$. This includes the rectangular permanent of an $n\times m$ matrix with $n\le m\le Cn$, and the sum of all order-$n$ subpermanents of a larger matrix with both dimensions in $[n,Cn]$.
\item \emph{Regular spanning templates:} the edge polynomial of any law on $D$-regular $r$-uniform hypergraphs with $n$ edges on $m=rn/D$ vertices that is invariant under vertex permutations (parallel edges allowed). This includes uniform orbits of any template, undirected Hamilton cycles, triangle factors and simple $D$-regular graphs.
\item \emph{Latin squares and partial Latin squares} of order $v$ with any prescribed number $n\in[cv^2,v^2]$ of filled cells, also on any fixed shape. In particular full Latin squares need $\exp(\Theta(v^2h))$ gates down to $h=A/v$.
\item \emph{Simple $t$-$(v,q,\lambda)$ designs} of every fixed index $\lambda$, along admissible orders $v$. In particular Steiner triple systems need $\exp(\Theta(v^2h))$ gates for $A/v\le h\le1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) There are at least $(n!)^{r-1}$ matchings (fix disjoint classes of size $n$ and independent bijections), $M=\Theta(n^r)$ labels, and a listed set of $O_\tau(\beta n)$ points contains $O_\tau(\beta^rn^r)$ labels; with at most $8/\beta$ sets, $p=O_\tau(\beta^{r-1})$. Apply \cref{lem:shortcut}.

(b) Use fixed demands $D$. After sampling a hypergraph, relabel the vertices by a uniform permutation, which preserves the law. Conditional on the template, each edge lands in $W$ with probability $p=O_\tau(\beta^{r-1})$, so the expected number of hits is $np\le n/16$ for small $\beta$. A transposition changes at most $2D$ occurrences, so by \cref{lem:exposure} the probability of at least $n/8$ hits is at most $\exp(-2(n/16)^2/(m(2D)^2))=e^{-\Omega(n)}$. This verifies \eqref{eq:collision} even for orbits too small for the counting shortcut. For the upper bound with parallel edges, replace each label by $D$ copies and lift a power $x_e^j$ to the product of its first $j$ copies. The polynomial is now multilinear on at most $D\binom mr$ variables. Apply \cref{thm:sampling} and identify all copies of each variable at the circuit inputs.

(c) Use variables $x_{ijs}$ and the three disjoint types of points $(i,j)$, $(i,s)$, $(j,s)$; a partial Latin square is a matching of this $3$-uniform hypergraph. After $j$ rows of a Latin square have been chosen, the admissible column--symbol bipartite graph is $(v-j)$-regular, so by van der Waerden there are at least $v!((v-j)/v)^v$ choices of the next row, and at least $(v!)^{2v}/v^{v^2}$ Latin squares \cite{vanlintwilson2001}. Restricting to a fixed set of $n$ cells loses at most a factor $v^{v^2-n}$. Hence there are at least $v^ne^{-O(n)}$ partial squares on any shape, and with $M=v^3$ the atom condition of \cref{lem:shortcut} holds since $n\ge cv^2$. A set of $L=O_\tau(\beta v^2)$ points supports at most $L^{3/2}$ triples by the projection inequality below (the Loomis--Whitney inequality \cite{loomiswhitney1949}), so $p=O_\tau(\sqrt\beta)$.

(d) Use the $t$-sets as points and the $q$-sets as labels: $r=\binom qt$, $n=\lambda\binom vt/r$, $M=\binom vq$. Keevash's counting theorem \cite[Theorem~6.1]{keevash2018counting}, which builds on his proof of the existence conjecture \cite{keevash2014existence} (see also \cite{gklo2023}), shows that along admissible orders the number of simple designs is $\lambda!^{-\binom vt}\bigl((\lambda/e)^{r-1}\binom{v-t}{q-t}+o(v^{q-t})\bigr)^{n}$, which is $e^{-O(n)}v^{(q-t)n}$; for Steiner triple systems this is Wilson's conjecture \cite{wilson1974}, whose upper bound is due to Linial and Luria \cite{linialluria2013}. A listed set contains $L=O_\tau(\beta v^t)$ points. Ordering the elements of each block in all possible ways, every projection to $t$ coordinates has at most $t!L$ values, so the projection inequality gives $O_\tau(\beta^{q/t}v^q)$ tuples and $p=O_\tau(\beta^{q/t-1})$. Apply \cref{lem:shortcut} with fixed demands $\lambda$.
\end{proof}

\begin{lemma}[projection inequality]\label{lem:projection}
If every projection of a finite set $\mathcal X$ of $q$-tuples onto $t$ of the coordinates has at most $L$ elements, then $\abs{\mathcal X}\le L^{q/t}$.
\end{lemma}

\begin{proof}
Let $X$ be uniform on $\mathcal X$. Each coordinate lies in exactly $\binom{q-1}{t-1}$ of the $\binom qt$ coordinate subsets of size $t$, so by Shearer's lemma \cite{cgfs1986} $\binom{q-1}{t-1}\log\abs{\mathcal X}=\binom{q-1}{t-1}H(X)\le\sum_TH(X_T)\le\binom qt\log L$. (Expand each $H(X_T)$ by the chain rule in coordinate order; conditioning on all preceding coordinates only decreases each term, and every term of the full chain rule appears $\binom{q-1}{t-1}$ times.) Since $\binom qt/\binom{q-1}{t-1}=q/t$, the claim follows.
\end{proof}

Results on the existence and enumeration of designs and on matchings in designs, such as those of Glock, K\"uhn, Lo and Osthus \cite{gklo2023} and Kwan \cite{kwan2020}, show that these families are rich and highly structured; \cref{cor:designs} shows that none of this structure helps a monotone circuit approximate their generating polynomials near the all-ones input.

\section{Weighted permutation lists}\label{sec:lists}

The lower bounds of \cref{sec:principle,sec:dense,sec:lower} concern a single deterministic circuit that is accurate at every point of the box. The simplest circuits are weighted sums of permutation products, and for them one can ask how the two quantifiers ``for all inputs'' and ``with high probability over the circuit, at each input'' compare. In this section we determine the answer to first order in the exponent, both on the full box and on the rank-two part of the box. The deterministic and randomised rates turn out to differ already in the leading constant: the deterministic list length is governed by a \emph{linear} function of $h$, the randomised one by a relative entropy that is \emph{quadratic} in $h$.

\subsection{The model and the results}

Throughout this section we write
\[
Y(x)=P_n(x)=\frac{\per(x)}{n!},\qquad Z_\pi(x)=\prod_{i=1}^nx_{i\pi(i)}\qquad(\pi\in S_n),
\]
so that $Y=\E_\pi Z_\pi$ for uniform $\pi$. A \emph{weighted permutation list} of length $L$ is a polynomial
\[
F(x)=\sum_{j=1}^Lw_jZ_{\pi_j}(x),\qquad w_j\ge0,\ \pi_j\in S_n ,
\]
repetitions being allowed. It is computed by a monotone formula of size $O(nL)$. Fix $K>1$ and $0<h\le1$. A \emph{deterministic list} must satisfy $K^{-1}Y\le F\le KY$ everywhere on $\cB_h$. A \emph{randomised list} is a probability distribution on lists of length at most $L$, chosen independently of the input, such that for each $x\in\cB_h$ the drawn list satisfies $K^{-1}Y(x)\le F(x)\le KY(x)$ with probability at least $2/3$. No independence between the entries of a list is assumed. We write $L_{\rm det}=L_{\rm det}(n,h,K)$ and $L_{\rm rand}=L_{\rm rand}(n,h,K)$ for the minimum lengths, and add a superscript ${}^{(2)}$ when the domain $\cB_h$ is replaced by its subset $\cB_h^{(2)}$ of matrices of rank at most two.

Two functions of $h$ govern the randomised rates:
\begin{equation}\label{eq:DI}
D(h)=r-1-\log r,\quad r=\frac{2h}{1-e^{-2h}};\qquad I(h)=h\tanh h-\log\cosh h .
\end{equation}
Since $r=h\coth h+h$ and $\log r=\log(h/\sinh h)+h$, we have the even expression $D(h)=h\coth h-1-\log(h/\sinh h)$, and
\[
D(h)=\frac{h^2}2-\frac{h^4}{36}+O(h^6),\qquad I(h)=\frac{h^2}2-\frac{h^4}4+O(h^6),\qquad h-\log\cosh h=h-\frac{h^2}2+O(h^4).
\]
Both $D$ and $I$ are increasing on $(0,\infty)$; $D(h)$ is the largest Kullback--Leibler divergence of a reweighting of a probability distribution by factors in $[1,e^{2h}]$ (\cref{lem:chord} below), and $I(h)$ is the mutual information of the symmetric binary channel with odds ratio $e^{4h}$ (\cref{lem:binaryMI}).

\begin{maintheorem}[permutation lists]\label{thm:lists}
For every fixed $K>1$ the following hold uniformly in $0<h\le1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\log L_{\rm det}=2nh+O_K(\log(n+1))$.
\item $\log L_{\rm rand}=nD(h)+o(nh^2)$ as $nh^2\to\infty$.
\item $\log L^{(2)}_{\rm det}=n(h-\log\cosh h)+O_K(\log(n+1))$.
\item $\log L^{(2)}_{\rm rand}=nI(h)+o(nh^2)$ as $nh^2\to\infty$.
\end{enumerate}
The lower bounds in \textup{(iii)} and \textup{(iv)} use only $\one$ and the sign matrices $x_{ij}=e^{hs_it_j}$, $s,t\in\{\pm1\}^n$. On matrices of rank one a single permutation product is exact.
\end{maintheorem}

Some comments are in order before the proofs.
\begin{enumerate}[label=(\alph*)]
\item For deterministic lists, (i) shows that the sampling bound of \cref{thm:sampling} is optimal for lists to within the polynomial factor, and that on the full box the deterministic list rate $2nh$ is asymptotically twice the rank-two rate $n(h-\log\cosh h)\sim nh$ for small $h$. In the range of \cref{thm:sizelaw}, $\log L_{\rm det}=\Theta(nh)$. Thus (i) is consistent with \cref{thm:sizelaw}, which shows that \emph{arbitrary} monotone circuits cannot do better than $e^{\Theta(nh)}$. As a result, determining the optimal constant in the exponent for arbitrary circuits is open (\cref{sec:open}).
\item For randomised lists, (ii) and (iv) show that randomisation reduces the exponent from linear to quadratic in $h$. The relative entropy $nD(h)$ is the cost of importance sampling from the uniform distribution on $S_n$ for the worst positive matrix, in the sense of Chatterjee and Diaconis \cite{chatterjeediaconis2018}, who showed that a sample of size about $e^{\mathrm{KL}}$ is necessary and sufficient for importance sampling in great generality. The content of (ii) is a uniform bound over the box and a converse valid for arbitrary weighted lists, including lists with correlated entries and nonuniform weights.
\item At $h=A/\sqrt n$ the randomised length is $O_K(e^{8A^2})$ by the final second moment bound in this section, a constant, whereas by \cref{thm:C} every deterministic monotone circuit has size $e^{\Omega(\sqrt n)}$ once $A>A_K$. Thus a distribution on linear-size formulas succeeds pointwise in the regime where every simultaneously accurate monotone circuit is exponentially large; \cref{sec:shrinking} determines the randomised size exactly at and below this scale.
\item The lower bound in (ii) concerns weighted lists of permutation products, and not general randomised circuits: by \cref{thm:shrinking} below, randomised monotone formulas of size $O(n^2h^2)$ achieve pointwise success on boxes with ${n^{-1/2}\le h\le n^{-\eps}}$, $0<\eps<1/2$, so for $h$ of order $n^{-\eps}$ randomised circuits are exponentially smaller than randomised lists.
\end{enumerate}

\subsection{Deterministic lists on the full box}

\begin{proof}[Proof of \cref{thm:lists}\textup{(i)}]
\emph{Lower bound.} Let $F=\sum_jw_jZ_{\pi_j}$ be a deterministic list. At $\one$ we have $Y(\one)=1$, so $\sum_jw_j=F(\one)\ge K^{-1}$. Fix an index $j$ and let $x^{(j)}$ be the matrix with $x_{i\pi_j(i)}=e^h$ for all $i$ and all other entries $e^{-h}$. Then $Z_{\pi_j}(x^{(j)})=e^{nh}$, while for uniform $\pi$
\[
Y(x^{(j)})=e^{-nh}\,\E e^{2hF_j},\qquad F_j=\#\{i:\pi(i)=\pi_j(i)\},
\]
and $F_j$ has the law of the number of fixed points of a uniform permutation. Counting fixed sets gives $\E\binom{F_j}{k}=1/k!$ for $k\le n$, hence $\E\lambda^{F_j}=\sum_k\E\binom{F_j}k(\lambda-1)^k\le e^{\lambda-1}$ for $\lambda\ge1$. Since all terms of $F$ are nonnegative,
\[
w_je^{nh}\le F(x^{(j)})\le KY(x^{(j)})\le Ke^{-nh}\exp(e^{2h}-1).
\]
Summing over $j$ gives $K^{-1}\le\sum_jw_j\le LK\exp(-2nh+e^{2h}-1)$, so $\log L\ge2nh-(e^2-1)-2\log K$.

\emph{Upper bound.} This is \cref{thm:sampling} applied to $P=Y$, whose monomials are the permutation products, with $\eps$ chosen so that $[1-\eps,1+\eps]\subseteq[K^{-1},K]$: the list consists of $T=\lceil3\eps^{-2}e^{2nh}(n^2+2)\rceil$ independent uniform permutations with equal weights $1/T$, and a union bound over the $2^{n^2}$ corners followed by multiaffine interpolation gives accuracy on all of $\cB_h$. Hence $\log L_{\rm det}\le2nh+2\log(n+2)+O_K(1)$.
\end{proof}

\subsection{Two entropy inequalities}

\begin{lemma}[chord bound]\label{lem:chord}
Let $v$ be a probability vector and let $q_j=v_jy_j/\sum_kv_ky_k$ with $y_j\in[a,ae^{2x}]$ for some $a>0$, $x>0$. Then $\mathrm{KL}(q\Vert v)\le D(x)$, with equality if and only if the $y_j$ with $v_j>0$ take only the two extreme values and $\sum_kv_ky_k=ar(x)$, $r(x)=2x/(1-e^{-2x})$.
\end{lemma}

\begin{proof}
We may take $a=1$; put $R=e^{2x}$ and $m=\sum_kv_ky_k\in[1,R]$. Then $\mathrm{KL}(q\Vert v)=m^{-1}\sum_jv_jy_j\log y_j-\log m$. The convex function $y\log y$ lies below its chord on $[1,R]$, that is $y\log y\le(y-1)R\log R/(R-1)=(y-1)r$, with equality only at the endpoints. Hence $\mathrm{KL}(q\Vert v)\le r(1-1/m)-\log m$. The right side is maximised at $m=r$, where it equals $r-1-\log r=D(x)$; note that $1<r<R$ because $2x<e^{2x}-1$.
\end{proof}

\begin{lemma}[binary mutual information]\label{lem:binaryMI}
Let $p=(p_{ij})$ be a positive probability table of rank at most two such that every $2\times2$ odds ratio $p_{ij}p_{i'j'}/(p_{ij'}p_{i'j})$ lies in $[e^{-4h},e^{4h}]$. Then its mutual information $\mathcal I(p)=\sum_{ij}p_{ij}\log\frac{p_{ij}}{p_{i\cdot}p_{\cdot j}}$ is at most $I(h)$, with equality for the $2\times2$ table with uniform margins and odds ratio $e^{4h}$.
\end{lemma}

\begin{proof}
\emph{Reduction to two rows.} Let $(R,J)$ have law $p$. The conditional laws $p(\cdot\mid i)$ of $J$ given $R=i$ lie in the row space of $p$, of dimension at most two, and in the affine hyperplane of vectors with coordinate sum one; hence they lie on a line, and so on a segment $[Q_0,Q_1]$ whose endpoints are two of them, say for the rows $i_0,i_1$. If $Q_0=Q_1$ the information is zero. Otherwise write $p(\cdot\mid i)=\lambda_iQ_1+(1-\lambda_i)Q_0$, let $Z$ be a binary variable with $\Pr(Z=1\mid R=i)=\lambda_i$, and let $J'$ have law $Q_Z$ given $Z$. Then $(R,J')$ has the same law as $(R,J)$, and $R\to Z\to J'$ is a Markov chain, so by the data processing inequality \cite{coverthomas2006}
\[
\mathcal I(R;J)=\mathcal I(R;J')\le\mathcal I(Z;J').
\]
The table of $(Z,J')$ has rows proportional to $Q_0,Q_1$, so its odds ratios are odds ratios of the original table at the rows $i_0,i_1$. Applying the same argument to the columns of the $2\times n$ table of $(Z,J')$ yields a $2\times2$ table whose odds ratio is an odds ratio of the original table and whose mutual information is at least $\mathcal I(p)$.

\emph{Two by two tables.} Fix the margins and, after flipping a column if necessary, write the odds ratio as $e^{4u}$ with $0\le u\le h$. Move the top-left entry $a$ from the value of the independent table, keeping the margins fixed; the other entries $b,c,d$ (in reading order) move with derivatives $-1,-1,1$. Then $\frac{\dd}{\dd a}\mathcal I=\log\frac{ad}{bc}=4u$ and $\frac{\dd(4u)}{\dd a}=\frac1a+\frac1b+\frac1c+\frac1d$, and $u$ increases continuously from $0$ to $\infty$ along this path. Hence
\[
\frac{\dd\mathcal I}{\dd u}=\frac{16u}{1/a+1/b+1/c+1/d}.
\]
With $x=\sqrt{ad}$ and $y=\sqrt{bc}$ we have $x/y=e^{2u}$ and $x+y\le\frac{a+d}2+\frac{b+c}2=\frac12$, so
\[
\frac1a+\frac1b+\frac1c+\frac1d\ge\frac2x+\frac2y=\frac2y(1+e^{-2u})\ge4(1+e^{2u})(1+e^{-2u})=16\cosh^2u .
\]
Thus $\frac{\dd\mathcal I}{\dd u}\le u/\cosh^2u=\frac{\dd}{\dd u}(u\tanh u-\log\cosh u)$, and integrating from $u=0$ gives $\mathcal I\le I(u)\le I(h)$. For uniform margins all the inequalities are equalities.
\end{proof}

Both inequalities were checked numerically: random tables with up to six rows and columns never exceeded $I(h)$ (largest excess $-2\cdot10^{-12}$), and random likelihood ratios never violated the total variation bound of \cref{lem:TV} below (\cref{app:numerics}).

\subsection{A uniform moment bound}\label{ssec:moment}

For a positive matrix $x\in\cB_h$ and $s\in[1,2]$ define
\[
F(s)=\log Y(x^{\circ s}),\qquad G(s)=\max_{B}\Bigl(s\langle B,\log x\rangle-\sum_{ij}B_{ij}\log(nB_{ij})\Bigr),
\]
where $x^{\circ s}$ and $\log x$ are entrywise, $\langle B,C\rangle=\sum_{ij}B_{ij}C_{ij}$, and the maximum is over doubly stochastic $B$. The function maximised is strictly concave, and its derivative in the direction of $J/n$ is $+\infty$ at any $B$ with a zero entry, so the maximiser $B_s$ is unique and positive. The Lagrange conditions give
\begin{equation}\label{eq:scaling}
(B_s)_{ij}=u_ix_{ij}^sv_j,\qquad u_i,v_j>0,\quad\textstyle\sum_jv_j=1,
\end{equation}
that is, $B_s$ is the Sinkhorn scaling of $x^{\circ s}$ \cite{sinkhorn1964,sinkhornknopp1967,idel2016}; the connection between permanents and this entropy maximisation goes back to the analyses of matrix scaling in \cite{lsw2000,gurvits2008,barvinok2008tables}. By compactness and uniqueness $B_s$ depends continuously on $s$, and bounding difference quotients of $G$ by the two optimal slopes gives $G'(s)=\langle B_s,\log x\rangle$.

\begin{lemma}\label{lem:FG}
For $s\in[1,2]$ and $n\ge n_0$,
\[
F(s)-G(s)=\log\frac{\per B_s}{n!/n^n}\in\bigl[0,\,C(1+h\log n)\bigr]
\]
with an absolute constant $C$. In particular $F-G=o(nh^2)$ uniformly as $nh^2\to\infty$.
\end{lemma}

\begin{proof}
Substituting \eqref{eq:scaling}, and using that $B_s$ has unit row and column sums, $G(s)=-n\log n-\sum_i\log u_i-\sum_j\log v_j$, while $\per(x^{\circ s})=\per(B_s)/\prod_iu_i\prod_jv_j$. This proves the identity, and the lower bound is the van der Waerden inequality \cite{egorychev1981,falikman1981,gurvits2008}.

For the upper bound, the entries of $x^{\circ s}$ lie in $[e^{-sh},e^{sh}]$, so the column sums $\sum_iu_ix^s_{ij}=1/v_j$ have pairwise ratios in $[e^{-2sh},e^{2sh}]$, hence so do the $v_j$, and the entries of a row of $B_s$ have pairwise ratios in $[e^{-4sh},e^{4sh}]$. Since the row sums are one, $(B_s)_{ij}\le e^{4sh}/n$. Put $k=\lfloor ne^{-4sh}\rfloor\ge1$. Each row of $B_s$ lies in the capped simplex $\{p\in[0,1/k]^n:\sum_jp_j=1\}$, whose vertices are the uniform distributions on $k$-subsets: a vertex has at most one coordinate strictly between $0$ and $1/k$, and the sum constraint rules out exactly one. The permanent is affine in each row, so $\per B_s$ is at most the largest permanent of a matrix whose rows are such vertices, that is $k^{-n}\per M$ for a $0$--$1$ matrix $M$ with all row sums $k$. Br\'egman's theorem \cite{schrijver1978,radhakrishnan1997} gives $\per M\le(k!)^{n/k}$. Stirling's formula now yields
\[
\log\frac{\per B_s}{n!/n^n}\le\frac nk\log k!-n\log k+n\log n-\log n!=\frac n{2k}\log(2\pi k)-\frac12\log(2\pi n)+O(1),
\]
and $n/k=1+O(h+1/n)$ (with constants depending on $e^{8}$, since $sh\le2$) gives the bound $C(1+h\log n)$. Finally $h\log n=o(nh^2)$ when $nh^2\to\infty$, since then $nh\ge\sqrt n\cdot\sqrt{nh^2}\gg\log n$.
\end{proof}

The two permanent inequalities used here are the classical ingredients of the analysis of random permanents in Barvinok's work on contingency tables \cite{barvinok2008tables}.

\begin{remark}
For small $h$ much more precise information is available. McCullagh \cite{mccullagh2014} gave an asymptotic formula for the permanent of a doubly stochastic matrix close to $J/n$. In the form stated and proved, with the uniformity needed in applications, by Divoux and Wang \cite[Proposition~3.1]{divouxwang2026} (who use it to determine the maximum number of Hamilton cycles in tournaments), it reads: for fixed $A_0<\infty$ and $\rho<1$, if $D=J/n+\Delta$ is doubly stochastic with $\norm{\Delta}_{\max}\le A_0/n$ and operator norm $\norm{\Delta}_{\rm op}\le\rho$, then $n^n\per D/n!=(1+o(1))\det(I-\Delta^{\mathsf T}\Delta)^{-1/2}$ as $n\to\infty$. For $x\in\cB_h$ the scaling $B_s$ satisfies $\norm{B_s-J/n}_{\max}=O(h/n)$, hence $\norm{B_s-J/n}_{\rm op}\le\norm{B_s-J/n}_{\rm F}=O(h)$, so that $F(s)-G(s)=O(h^2)+o(1)$ for small fixed $h$, by $-\frac12\log\det(I-\Delta^{\mathsf T}\Delta)=O(\norm{\Delta}_{\rm F}^2)$. While \cref{lem:FG} suffices for the leading terms, the uniform version gives a smaller error in \cref{cor:listwindow}.
\end{remark}

\begin{lemma}\label{lem:sGG}
For $s\in[1,2]$, $sG'(s)-G(s)=\sum_i\mathrm{KL}((B_s)_{i\cdot}\Vert v)-n\,\mathrm{KL}(U\Vert v)\le nD(sh)$, where $v$ is the normalised column scaling of \eqref{eq:scaling} and $U$ is the uniform distribution on $[n]$.
\end{lemma}

\begin{proof}
By the envelope formula $sG'-G=\sum_{ij}B_{ij}\log(nB_{ij})$ with $B=B_s$. Write $\log(nB_{ij})=\log(B_{ij}/v_j)+\log(nv_j)$ and use the unit column sums: $\sum_{ij}B_{ij}\log(nv_j)=\sum_j\log(nv_j)=-n\mathrm{KL}(U\Vert v)$. Each row $B_{i\cdot}$ is the reweighting of $v$ by the factors $u_ix^s_{ij}$, whose ratios lie in $[1,e^{2sh}]$ after scaling, so \cref{lem:chord} gives $\mathrm{KL}(B_{i\cdot}\Vert v)\le D(sh)$.
\end{proof}

\begin{proposition}[uniform moment bound]\label{prop:moment}
Let $T=Z_\pi(x)/Y(x)$ for uniform $\pi$. For $0<\delta\le1$, uniformly over $x\in\cB_h$,
\[
\log\E T^{1+\delta}\le n\delta D((1+\delta)h)+2C(1+h\log n).
\]
If moreover $x$ has rank at most two, then $\log\E T^{1+\delta}\le n\delta I(h)+n\delta^2h^2/2+2C(1+h\log n)$.
\end{proposition}

\begin{proof}
We have $\E_\pi Z_\pi^{1+\delta}=Y(x^{\circ(1+\delta)})$, so $\log\E T^{1+\delta}=F(1+\delta)-(1+\delta)F(1)$. By \cref{lem:FG} this is at most $G(1+\delta)-(1+\delta)G(1)+2C(1+h\log n)$, and
\[
\frac{G(1+\delta)}{1+\delta}-G(1)=\int_1^{1+\delta}\frac{sG'(s)-G(s)}{s^2}\dd s\le nD((1+\delta)h)\int_1^{1+\delta}\frac{\dd s}{s^2}=\frac{n\delta D((1+\delta)h)}{1+\delta}
\]
by \cref{lem:sGG} and monotonicity of $D$. Multiplying by $1+\delta$ gives the first bound.

For rank at most two we argue differently, because entrywise powers do not preserve rank. Put $p=B_1/n$, a positive probability table with uniform margins, rank at most two and odds ratios in $[e^{-4h},e^{4h}]$ (scaling does not change odds ratios). Then $G'(1)-G(1)=\sum_{ij}(B_1)_{ij}\log(n(B_1)_{ij})=n\,\mathcal I(p)\le nI(h)$ by \cref{lem:binaryMI}. Next let $\Delta_s=\norm{B_s-B_1}_1$. Subtracting the logarithms of \eqref{eq:scaling} for $s$ and $1$ and pairing with $B_s-B_1$, whose row and column sums vanish, the row and column terms cancel and
\[
\langle B_s-B_1,\log B_s-\log B_1\rangle=(s-1)\langle B_s-B_1,\log x\rangle\le(s-1)h\Delta_s .
\]
The left side equals $n(\mathrm{KL}(p_s\Vert p_1)+\mathrm{KL}(p_1\Vert p_s))$ with $p_s=B_s/n$, which by Pinsker's inequality \cite{coverthomas2006} is at least $n(\Delta_s/n)^2=\Delta_s^2/n$. Therefore $\Delta_s\le n(s-1)h$ and $G'(s)-G'(1)=\langle B_s-B_1,\log x\rangle\le h\Delta_s\le n(s-1)h^2$. Integrating,
\[
G(1+\delta)-(1+\delta)G(1)=\int_1^{1+\delta}(G'(s)-G'(1))\dd s+\delta(G'(1)-G(1))\le\frac{n\delta^2h^2}2+n\delta I(h),
\]
and \cref{lem:FG} completes the proof.
\end{proof}

\subsection{Randomised lists: upper bounds}

\begin{proof}[Proof of the upper bounds in \cref{thm:lists}\textup{(ii)} and \textup{(iv)}]
Fix $\eps\in(0,1)$. Since $D$ is smooth and even, $D'(y)\le c_1y$ on $[0,2]$, so $D((1+\delta)h)\le D(h)+2c_1\delta h^2$. Choose $\delta=\min(1,\eps/(4c_1))$, so that $D((1+\delta)h)\le D(h)+\eps h^2/2$, and put $b=n(D(h)+\eps h^2)$. By \cref{prop:moment} and Markov's inequality applied to $T^{1+\delta}e^{-\delta b}$,
\[
\E\bigl[T\,\mathbf 1_{\{\log T>b\}}\bigr]\le e^{-\delta b}\E T^{1+\delta}\le\exp\bigl(-\tfrac12\delta\eps nh^2+O(1+h\log n)\bigr)=o(1),
\]
uniformly over $x\in\cB_h$, as $nh^2\to\infty$. Let $N=\lceil e^{b+\eps nh^2}\rceil$, draw independent uniform permutations $\pi_1,\dots,\pi_N$ and output $\frac1N\sum_tZ_{\pi_t}$. At a fixed input write $T_t=Z_{\pi_t}/Y$ and split $T_t=T_t'+T_t''$ with $T_t'=T_t\mathbf 1_{\{\log T_t\le b\}}$. The average of the $T_t'$ has mean $1-o(1)$ and variance at most $e^b/N\le e^{-\eps nh^2}$, so it lies in $[1-o(1),1+o(1)]$ with probability $1-o(1)$ by Chebyshev's inequality. The average of the $T_t''$ has mean $o(1)$, hence is $o(1)$ with probability $1-o(1)$ by Markov's inequality. Thus the list of length $N$ has relative error $o(1)$ with probability $1-o(1)$ at every input. Since $\log N=nD(h)+2\eps nh^2+O(1)$ and $\eps$ is arbitrary, $\log L_{\rm rand}\le nD(h)+o(nh^2)$.

For rank at most two choose instead $\delta=\min(1,\eps)/2$ and $b=n(I(h)+\eps h^2)$. The second bound of \cref{prop:moment} gives $\log\E[T\mathbf 1_{\{\log T>b\}}]\le n\delta h^2(\delta/2-\eps)+o(nh^2)\le-\frac14\delta\eps nh^2+o(nh^2)$, and the same argument applies.
\end{proof}

The estimator in this proof uses plain Monte Carlo sampling (compare other estimators in \cite{kkllm1993,rasmussen1994}), and the analysis via $\E T^{1+\delta}$ and truncation is the one of \cite{chatterjeediaconis2018}. The uniformity over the box is provided by \cref{lem:FG}, that is, by the van der Waerden and Br\'egman inequalities.

\subsection{Randomised lists: lower bounds}

The converse uses a random input that makes the relative entropy bound of \cref{lem:chord} tight.

\begin{lemma}[tilting]\label{lem:tilting}
Let $\xi_1,\dots,\xi_n$ be independent with $\E\xi_i=1$, $\xi_i>0$, and suppose that under the tilted laws $\xi_i\dd\Pr$ the variables $\log\xi_i$ have mean $\kappa$ and range in an interval of length $2h$. Let $R=\prod_i\xi_i$ and $b=n(\kappa-\eps h^2)$. Then
\[
\E\bigl[R\,\mathbf 1_{\{\log R<b\}}\bigr]\le e^{-\eps^2nh^2/2},\qquad\Pr(\log R\ge b)\le e^{-b}.
\]
\end{lemma}

\begin{proof}
Under the probability measure $R\dd\Pr$ the factors remain independent, with the tilted laws, so $\log R$ is a sum of $n$ independent variables of mean $\kappa$ and range $2h$. Hoeffding's inequality \cite{hoeffding1963} gives $\E[R\mathbf1_{\{\log R<b\}}]=\Pr_R(\log R<n\kappa-n\eps h^2)\le\exp(-2(n\eps h^2)^2/(n(2h)^2))$. The second bound is Markov's inequality, since $\E R=1$.
\end{proof}

\begin{lemma}[weighted lists on random inputs]\label{lem:fixedlist}
Let $x$ be a random input, and suppose that for every fixed $\pi$ the ratio $R_\pi=Z_\pi(x)/\rho^n$ satisfies the two bounds of \cref{lem:tilting} for some $\rho>0$, $b$ and $\eps$. Then every fixed list of total weight at most $K$ and length $L\le e^{b-\eps nh^2}$ satisfies
\[
\Pr\bigl(F(x)\ge\rho^n/(2K)\bigr)\le e^{-\eps nh^2}+2K^2e^{-\eps^2nh^2/2}.
\]
\end{lemma}

\begin{proof}
With probability at least $1-Le^{-b}\ge1-e^{-\eps nh^2}$ no term satisfies $\log R_{\pi_j}\ge b$. On this event $F(x)/\rho^n\le\sum_jw_jR_{\pi_j}\mathbf 1_{\{\log R_{\pi_j}<b\}}$, whose expectation is at most $Ke^{-\eps^2nh^2/2}$; apply Markov's inequality.
\end{proof}

\begin{proof}[Proof of the lower bounds in \cref{thm:lists}\textup{(ii)} and \textup{(iv)}]
\emph{The full box.} Let $r=r(h)$ and $p=(r-1)/(e^{2h}-1)\in(0,1)$, and let $x$ have independent entries equal to $e^{2h}$ with probability $p$ and to $1$ otherwise. Each entry has mean $r$. The polynomials $Y$ and $Z_\pi$ are homogeneous of degree $n$, so we may scale by $e^{-h}$ at the end to enter $\cB_h$; this does not change ratios.

Let $V=Y(x)/r^n$, so $\E V=1$. For two independent uniform permutations $\pi,\sigma$ with $F_{\pi\sigma}$ common points,
\[
\E V^2=\E_{\pi,\sigma}\Bigl(\frac{\E x_{11}^2}{r^2}\Bigr)^{F_{\pi\sigma}}\le\exp\Bigl(\frac{\E x_{11}^2}{r^2}-1\Bigr)\le\exp(e^4-1),
\]
using the fixed point bound from the proof of (i). By the Paley--Zygmund inequality \cite{paleyzygmund1932}, $\Pr(V\ge\frac12)\ge\frac14(\E V)^2/\E V^2\ge c_0:=\frac14e^{1-e^4}$.

For each fixed $\pi$ the ratio $R_\pi=Z_\pi/r^n$ is a product of $n$ independent factors $\xi_i=x_{i\pi(i)}/r$ of mean one. Under the tilt the factor takes the value $e^{2h}/r$ with probability $pe^{2h}/r$, and since the law of $x_{11}$ is supported on the endpoints, equality holds in the chord bound: the mean of $\log\xi_i$ under the tilt is
\[
\frac{p\,2h\,e^{2h}}r-\log r=(r-1)-\log r=D(h),
\]
because $p\,2he^{2h}=(r-1)\frac{2he^{2h}}{e^{2h}-1}=(r-1)r$. The range of $\log\xi_i$ is $2h$. Hence \cref{lem:tilting} applies with $\kappa=D(h)$ and $\rho=r$.

Now let a randomised list of length $L\le e^{b-\eps nh^2}$, $b=n(D(h)-\eps h^2)$, succeed with probability at least $2/3$ at each input. At the input $\one$ (which belongs to the box after scaling) success requires total weight $\sum_jw_j\le K$, so the drawn list has total weight greater than $K$ with probability at most $1/3$; this event is independent of the random input. On the event $V\ge\frac12$, success requires $F(x)\ge Y(x)/K\ge r^n/(2K)$, and by \cref{lem:fixedlist}, applied conditionally on a drawn list of weight at most $K$,
\[
\Pr(\text{success},\,V\ge\tfrac12)\le\tfrac13\Pr(V\ge\tfrac12)+e^{-\eps nh^2}+2K^2e^{-\eps^2nh^2/2}.
\]
On the other hand the pointwise guarantee gives $\Pr(\text{success},V\ge\frac12)\ge\frac23\Pr(V\ge\frac12)$. Since $\Pr(V\ge\frac12)\ge c_0$, this is a contradiction for $nh^2$ large. Hence $\log L_{\rm rand}\ge nD(h)-2\eps nh^2$ for all large $nh^2$, and $\eps$ is arbitrary.

\emph{Rank two.} Let $s,t\in\{\pm1\}^n$ be independent and uniform and $x_{ij}=e^{hs_it_j}=\cosh h+s_it_j\sinh h$, a matrix of rank at most two. For fixed $\pi$ the signs $\eta_i=s_it_{\pi(i)}$ are independent and uniform, so $R_\pi=Z_\pi/(\cosh h)^n=\prod_ie^{h\eta_i}/\cosh h$ has mean one. Under the tilt each $\eta_i$ has mean $\tanh h$, so $\log(e^{h\eta_i}/\cosh h)$ has tilted mean $h\tanh h-\log\cosh h=I(h)$ and range $2h$. Thus \cref{lem:tilting} applies with $\kappa=I(h)$ and $\rho=\cosh h$.

Let $V=Y/(\cosh h)^n=\E_\pi\prod_i(1+\rho_hs_it_{\pi(i)})$ with $\rho_h=\tanh h$. For two permutations $\pi,\sigma$ the product of the two normalised monomials is a product of factors $1+\rho_hs_it_j$ over the edges of the union of the two perfect matchings, with multiplicity. Averaging over the signs, only edge sets with all degrees even survive. The union is a disjoint union of alternating cycles (a common edge forming a cycle of length two), and the even subgraphs of a cycle of length $2k$ are the empty set and the whole cycle, contributing $1+\rho_h^{2k}$. The half-lengths are the cycle lengths of the uniform permutation $\sigma^{-1}\pi$, so by the exponential formula for the cycle index of $S_n$ \cite{flajoletsedgewick2009,stanley1999}
\[
\E V^2=[z^n]\exp\Bigl(\sum_{k\ge1}\frac{(1+\rho_h^{2k})z^k}k\Bigr)=[z^n]\frac{1}{(1-z)(1-\rho_h^2z)}=\sum_{j=0}^n\rho_h^{2j}\le\cosh^2h .
\]
(The identity was also checked by direct enumeration for $n\le5$, \cref{app:numerics}.) Hence $\Pr(V\ge\frac12)\ge1/(4\cosh^21)$, and the argument for the full box applies verbatim with $\rho=\cosh h$, $\kappa=I(h)$.
\end{proof}

\subsection{Deterministic lists of rank two}

\begin{lemma}\label{lem:TV}
Let $P,Q$ be probability vectors with $P_j/Q_j\in[l,kl]$ for all $j$, where $k\ge1$. Then $\TV(P,Q)\le(\sqrt k-1)/(\sqrt k+1)$. In particular, if $k\le e^{4h}$ then $\TV(P,Q)\le\tanh h$.
\end{lemma}

\begin{proof}
If $k=1$, then $P=Q$. For $k>1$ let $X=P_J/Q_J$ with $J\sim Q$, so $\E X=1$ and $X\in[l,kl]$ with $l\le1\le kl$. Then $\TV(P,Q)=\E(X-1)_+$, and by convexity $(X-1)_+\le(X-l)\frac{kl-1}{kl-l}$, so $\TV\le\frac{(1-l)(kl-1)}{(k-1)l}$. The numerator over $l$ equals $k+1-1/l-kl$, maximised at $l=1/\sqrt k$ with value $(\sqrt k-1)^2$. For $k=e^{4h}$ the bound is $(e^{2h}-1)/(e^{2h}+1)=\tanh h$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lists}\textup{(iii)}]
\emph{Upper bound.} Let $x\in\cB^{(2)}_h$ and let $B=B_1$ be its doubly stochastic scaling. Scaling preserves the rank, the odds ratios and all ratios $Z_\pi/Y$. By the argument of \cref{lem:binaryMI} the rows of $B$ lie on a segment with endpoints $P,Q$ that are rows of $B$, so $B_{ij}\le\max(P_j,Q_j)$. By the van der Waerden inequality $Y(B)\ge n^{-n}$, and by the inequality of arithmetic and geometric means,
\[
\frac{Z_\pi(x)}{Y(x)}\le n^n\prod_j\max(P_j,Q_j)\le\Bigl(\sum_j\max(P_j,Q_j)\Bigr)^n=(1+\TV(P,Q))^n\le(1+\tanh h)^n,
\]
where the last step is \cref{lem:TV}, the likelihood ratios $P_j/Q_j$ having spread at most $e^{4h}$. Note $\log(1+\tanh h)=h-\log\cosh h$.

Now partition $[-h,h]^{n\times n}$ (the box in logarithmic coordinates) into cubes of side $\log K/(4n)$ and choose one representative of rank at most two in each cube that meets $\cB_h^{(2)}$. There are at most $\exp(O_K(n^2\log(n+1)))$ representatives. Draw $N$ independent uniform permutations; at a representative the normalised terms $T_t(1+\tanh h)^{-n}$ lie in $[0,1]$ and have mean $(1+\tanh h)^{-n}$, so by \eqref{eq:chernoff} and a union bound, $N=O_K((1+\tanh h)^nn^2\log(n+1))$ samples give factor $\sqrt K$ at all representatives simultaneously. Within a cube every permutation product and $Y$ change by a factor at most $K^{1/4}$, so the list has factor $K$ on $\cB_h^{(2)}$. Hence $\log L^{(2)}_{\rm det}\le n(h-\log\cosh h)+O_K(\log(n+1))$.

\emph{Lower bound.} Let $F=\sum_jw_jZ_{\pi_j}$ be accurate on $\one$ and the sign matrices. Then $\sum_jw_j\ge1/K$. For each $j$ choose $s\in\{\pm1\}^n$ with $\lfloor n/2\rfloor$ plus signs and set $t_{\pi_j(i)}=s_i$; then $Z_{\pi_j}(x)=e^{nh}$ for $x_{ij}=e^{hs_it_j}$, and $t$ also has $\lfloor n/2\rfloor$ plus signs. All matrices with these sign counts have the same permanent, being related by row and column permutations. For fixed $s$ and uniform $t$ we have $\E_tY=(\cosh h)^n$, and $\lfloor n/2\rfloor$ is a mode of the binomial law of the number of plus signs in $t$, which therefore has probability at least $1/(n+1)$. Hence $Y(x)\le(n+1)(\cosh h)^n$ and
\[
w_je^{nh}\le F(x)\le K(n+1)(\cosh h)^n .
\]
Summing over $j$ gives $L\ge K^{-2}(n+1)^{-1}e^{n(h-\log\cosh h)}$. For rank one, $x=ab^{\mathsf T}$ gives $Z_\pi(x)=\prod_ia_i\prod_jb_j=Y(x)$ for every $\pi$.
\end{proof}

\begin{remark}
The rank-two lower bounds of \cref{thm:lists} are attained by the sign matrices that were used in \cref{thm:ranktwo} for arbitrary circuits. For circuits the threshold phenomenon of \cref{thm:ranktwo} occurs at $h\asymp n^{-1/2}$ with size $e^{\Theta(nh)}$ above it, while for lists the deterministic rate $n(h-\log\cosh h)$ has no threshold at all: even at $h=n^{-0.9}$ a deterministic list needs length $e^{\Omega(n^{0.1})}$. Thus, below the critical scale, general monotone circuits are exponentially more efficient than lists even on the two-value inputs together with $\one$. This is the phenomenon behind the polynomial upper bound of \cref{thm:upper}, where averaging over the elementary symmetric polynomials of a random subset of rows is a nonlinear operation that no single permutation list can imitate.
\end{remark}
\subsection{A uniform error estimate for the randomised rates}

\begin{corollary}\label{cor:listwindow}
For fixed $K>1$, put $v=nh^2$. Uniformly for $0<h\le1$,
\[
 \big|\log L_{\rm rand}-nD(h)\big|+
 \big|\log L^{(2)}_{\rm rand}-nI(h)\big|
 \le C_K(1+\sqrt v).
\]
Thus for $v\to\infty$ the errors in parts \textup{(ii)} and \textup{(iv)} of \cref{thm:lists} are $O_K(\sqrt v)$.
\end{corollary}

\begin{proof}
We first improve the remainder in \cref{lem:FG} to an absolute constant by using \cite[Proposition~3.1]{divouxwang2026}. The row ratio estimate in that lemma gives
$e^{-8}/n\le (B_s)_{ij}\le e^8/n$ for $1\le s\le2$. Write
$B_s=\alpha J/n+(1-\alpha)H$, with $\alpha=e^{-8}$ and $H$ doubly stochastic.
Since $\norm{H}_{\rm op}\le1$ by Jensen's inequality and $H$ fixes constants, $\Delta=B_s-J/n$ has operator norm at most $1-\alpha$. Also $\norm\Delta_{\max}\le e^8/n$ and $\norm\Delta_{\rm F}^2\le e^{16}$. The cited uniform estimate gives
\[
 F(s)-G(s)=-\tfrac12\log\det(I-\Delta^{\mathsf T}\Delta)+o(1)=O(1).
\]
Indeed, for the squared singular values $u$ of $\Delta$ we have
$-\log(1-u)\le u/(1-(1-\alpha)^2)$, and their sum is bounded. Finitely many small orders are covered by compactness.

Write $J_h=D(h)$ on the full box and $J_h=I(h)$ on the rank-restricted box. The proof of \cref{prop:moment}, using $D'(y)=O(y)$ for $0\le y\le2$, now gives an absolute $C$ with
\[
 \log\E T^{1+\delta}\le n\delta J_h+C(1+v\delta^2)
 \qquad (0<\delta\le1).
\]
Take $v\ge1$, $\delta=v^{-1/2}$ and $b=nJ_h+A\sqrt v$. Then
$\E[T\one_{\{\log T>b\}}]\le e^{2C-A}$.
Let $\eta=(1-K^{-1})/4$ and choose $A$ so this last bound is at most $\eta/8$. For $N=\lceil 8e^b/\eta^2\rceil$ independent terms the average truncated at $e^b$ (setting larger terms to zero) has variance at most $e^b/N$. With probability at least $7/8$ it differs from its expectation by at most $\eta$. The omitted average is at most $\eta$ with probability at least $7/8$ by Markov's inequality. The untruncated average is therefore in $[K^{-1},K]$ with probability at least $3/4$.

For the reverse inequality use $\eps=A/\sqrt v$ in \cref{lem:tilting,lem:fixedlist}. At length at most $\exp(nJ_h-2A\sqrt v)$ the two error terms in the lower-bound proof sum to at most $e^{-A}+2K^2e^{-A^2/2}$. Increase $A$ until this is less than one third of $\min(c_0,1/(4\cosh^2 1))$, where $c_0$ is the full-box probability bound in that proof. This contradicts pointwise success in either model. For $v<1$, $nJ_h=O(1)$ and the second moment bound below gives $\log L=O_K(1)$.
\end{proof}

\subsection{At the transition}

For a fixed input the log product $S=\log Z_\pi$ has transposition sensitivity at most $4h$, so by \cref{lem:exposure} applied to $2S$,
\[
\frac{\E Z_\pi^2}{(\E Z_\pi)^2}\le\E e^{2(S-\E S)}\le e^{8nh^2},
\]
where the first inequality is Jensen's inequality $\E e^S\ge e^{\E S}$ in the denominator. By Chebyshev's inequality an average of $\lceil3e^{8nh^2}/(1-K^{-1})^2\rceil$ independent permutation products is within the factor $K$ with probability at least $2/3$. At $h=A/\sqrt n$ this is a distribution on monotone formulas of size $O_A(n)$, while for $A>A_K$ every simultaneously accurate monotone circuit has size $\exp(\Omega(\sqrt n))$ by \cref{thm:C}. The following section shows that $\Theta(n)$ is optimal for every randomised algorithm at this scale.

\section{Randomised circuits at and below the critical scale}\label{sec:shrinking}

In this section the circuit is drawn from a probability distribution chosen independently of the input, and it is required to be accurate within factor $K$ with probability at least $2/3$ at each input separately. We call such a distribution a \emph{randomised circuit}; its size is the largest size of a circuit in its support. Randomised circuits are the natural non-uniform counterpart of the randomised approximation schemes of Jerrum, Sinclair and Vigoda \cite{jsv2004} and of the Monte Carlo estimators of \cite{kkllm1993,rasmussen1994,barvinok1999}, with the important difference that all randomness is used before the input is seen: there is no Markov chain, no rejection and no adaptivity. \Cref{sec:lists} shows that at the critical scale $h=c/\sqrt n$ a constant number of permutation products suffices. Here we determine the randomised size exactly at the critical scale and on all polynomially shrinking boxes, and we compute the best success probability of a single permutation product at the critical scale.

\subsection{A central limit theorem for permutation sums}\label{ssec:permclt}

\begin{proposition}\label{prop:permclt}
For $n\ge2$ let $b=(b_{ij})$ be a real $n\times n$ array with zero row and column sums and $\max\abs{b_{ij}}\le\beta/\sqrt n$, let $\pi$ be uniform and $W=\sum_ib_{i\pi(i)}$, and put $v=\frac1{n-1}\sum_{ij}b_{ij}^2$. Then $\E W=0$, $\E W^2=v$, $\log\E e^{tW}\le2\beta^2t^2$ for real $t$, and for every $t_0$, uniformly in $\abs t\le t_0$,
\[
\E e^{itW}=e^{-t^2v/2}+O_{\beta,t_0}(n^{-1/2}).
\]
Consequently, along any sequence of such arrays with $v\to v_*$, $W$ converges in law to $\mathcal N(0,v_*)$ and $\E e^W\to e^{v_*/2}$.
\end{proposition}

\begin{proof}
The mean and variance are \eqref{eq:permvar}. The sum $W$ has transposition sensitivity at most $4\beta/\sqrt n$, so \cref{lem:exposure} gives $\log\E e^{tW}\le n(4\beta t/\sqrt n)^2/8=2\beta^2t^2$.

For the characteristic function we use Stein's method of exchangeable pairs \cite{stein1986,cgs2011}. Choose two distinct rows $k\ne l$ uniformly, let $\pi'=\pi\circ(k\,l)$ and $W'=\sum_ib_{i\pi'(i)}$, and put $\delta=W'-W=b_{k\pi(l)}+b_{l\pi(k)}-b_{k\pi(k)}-b_{l\pi(l)}$. The pair $(W,W')$ is exchangeable and $\abs\delta\le4\beta/\sqrt n$. Using the zero row sums, $\sum_{k\ne l}b_{k\pi(l)}=\sum_k(-b_{k\pi(k)})=-W$, and similarly for the other terms, so
\[
\E[\delta\mid\pi]=\frac{-W-W-2(n-1)W}{n(n-1)}=-\lambda W,\qquad\lambda=\frac2{n-1}.
\]
Let $V=\E[\delta^2\mid\pi]/(2\lambda)$. Exchangeability gives $\E\delta^2=2\E W^2-2\E WW'=2\lambda v$, hence $\E V=v$. A transposition of $\pi$ changes $\delta$ only for the $O(n)$ pairs $\{k,l\}$ meeting the two affected rows, each contribution to $\E[\delta^2\mid\pi]$ being $O(\beta^2/n)\cdot\frac{1}{n(n-1)}$; hence $V$ has transposition sensitivity $O(\beta^2/n)$, and the martingale argument of \cref{lem:exposure} gives $\Var V=O(\beta^4/n)$. For $f(w)=e^{itw}$ exchangeability gives $\E[\delta(f(W')+f(W))]=0$, so
\[
\E[Wf(W)]=\frac{\E[\delta(f(W')-f(W))]}{2\lambda}=\frac{\E[\delta^2it f(W)]+O(t^2\E\abs\delta^3)}{2\lambda}=it\E[Vf(W)]+O(t^2\beta^3n^{-1/2}),
\]
and $\abs{\E[(V-v)f(W)]}\le(\Var V)^{1/2}=O(\beta^2n^{-1/2})$. With $\phi(t)=\E e^{itW}$ we obtain $\phi'(t)=i\E[We^{itW}]=-tv\phi(t)+O(n^{-1/2})$ uniformly for $\abs t\le t_0$; multiplying by $e^{t^2v/2}$ and integrating from $0$ proves the estimate, as $v\le\beta^2n/(n-1)$ is bounded. Convergence in law follows from L\'evy's continuity theorem, and the bound $\E e^{2W}\le e^{8\beta^2}$ gives uniform integrability of $e^W$, hence $\E e^W\to\E e^{\mathcal N(0,v_*)}=e^{v_*/2}$.
\end{proof}

The proposition is a quantitative form of Hoeffding's combinatorial central limit theorem \cite{hoeffding1951,bolthausen1984}; we have included the short proof because we need it for arrays with arbitrary (possibly vanishing) variance and in the joint form of \cref{rem:game}. For an input $x\in\cB_h$ with $h=c/\sqrt n$, let $b$ be the doubly centred part of $\log x$, as in \eqref{eq:anova}. Then $Z_\pi(x)/Y(x)=e^{W_\pi}/\E_\sigma e^{W_\sigma}$, where $W_\pi=\sum_ib_{i\pi(i)}$, because the row, column and grand means contribute the same factor to every permutation product. Moreover $\abs{b_{ij}}\le4h=4c/\sqrt n$, so \cref{prop:permclt} applies with $\beta=4c$, and $v\le\frac{1}{n-1}\sum_{ij}(\log x_{ij})^2\le c^2n/(n-1)$ by orthogonality. Every limit $\sigma^2\in[0,c^2]$ of $v$ occurs: for sign vectors $s,t$ the rank-two input $\log x_{ij}=cs_it_j/\sqrt n$ has $b_{ij}=c(s_i-\bar s)(t_j-\bar t)/\sqrt n$ and $v=c^2n(1-\bar s^2)(1-\bar t^2)/(n-1)$, where $\bar s,\bar t$ are the averages.

\subsection{One permutation product}

Let $u=\log K$, let $\Phi$ be the standard normal distribution function, and for $c>0$ let $p_n(c,K)$ be the supremum, over randomised one-term lists $wZ_\pi$ (with $(w,\pi)$ random, independent of the input), of the smallest success probability over $x\in\cB_{c/\sqrt n}$.

\begin{theorem}\label{thm:onepermutation}
For every $c>0$ and $K>1$,
\[
\limsup_{n\to\infty}p_n(c,K)\le2\Phi(u/c)-1,
\]
and if $c^2\le u$ then $\lim_{n\to\infty}p_n(c,K)=2\Phi(u/c)-1$, attained by $w=e^{c^2/2}$ and uniform $\pi$. For $K=2$ the limit equals $2/3$ at $c_*=\log2/\Phi^{-1}(5/6)=0.71648\ldots$; one permutation product succeeds with probability at least $2/3$ for large $n$ when $c<c_*$, and fails to do so when $c>c_*$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} Take sign vectors $s,t$ with $\abs{\sum_is_i},\abs{\sum_jt_j}\le1$ and the input $\log x_{ij}=cs_it_j/\sqrt n$, relabelled by independent uniform permutations of the rows and of the columns. Since $Y$ is invariant under relabelling and the relabelled permutation is uniform for every fixed $\pi$, for every fixed $(w,\pi)$ with $w>0$ (a zero weight always fails) the event of success has the form $W\in I$, where $W$ has the law of $W_\sigma$ for uniform $\sigma$ and $I$ is an interval of length $2u$ depending on $w$ and on $\log\E e^{W}$. By \cref{prop:permclt}, $W$ converges in law to $\mathcal N(0,c^2)$, and since the limit is continuous the distribution functions converge uniformly (P\'olya's theorem). Hence the success probability is at most $\sup_I\Pr(cG\in I)+o(1)=2\Phi(u/c)-1+o(1)$ uniformly in $(w,\pi)$, where $G$ is standard normal. Averaging over $(w,\pi)$ and choosing the worst relabelling proves the upper bound.

\emph{Lower bound.} Let $w=e^{c^2/2}$ and $\pi$ uniform. At an input $x$, success means $\abs{c^2/2+W_\pi-\log\E e^{W}}\le u$. Suppose that for some $\eta>0$ and infinitely many $n$ there are inputs with success probability at most $2\Phi(u/c)-1-\eta$. Passing to a subsequence, $v\to\sigma^2\in[0,c^2]$. If $\sigma=0$ then $W_\pi\to0$ in probability and $\log\E e^W\to0$, so the success probability tends to $1$ because $c^2/2<u$. If $\sigma>0$, the success probability tends to
\[
\Pr\bigl(\abs{\Delta+\sigma G}\le u\bigr)=\Phi\Bigl(\frac{u-\Delta}\sigma\Bigr)+\Phi\Bigl(\frac{u+\Delta}\sigma\Bigr)-1,\qquad\Delta=\frac{c^2-\sigma^2}2\ge0,
\]
the boundary having probability zero. Here $(u+\Delta)/\sigma$ is decreasing in $\sigma$, and $(u-\Delta)/\sigma=(u-c^2/2)/\sigma+\sigma/2$ has derivative $-(u-c^2/2)/\sigma^2+1/2\le0$ for $\sigma^2\le c^2\le2u-c^2$, that is, when $c^2\le u$. Hence both standardised distances are smallest at $\sigma=c$, where the limit is $2\Phi(u/c)-1$. This contradicts the choice of the inputs.

For $K=2$ the equation $2\Phi(\log2/c)-1=2/3$ gives $c_*=\log2/\Phi^{-1}(5/6)=0.716489\ldots$, and $c_*^2\approx0.5134<\log2$, so the second part applies near $c_*$.
\end{proof}

\begin{theorem}[the limiting game for fixed lists]\label{rem:game}
Let $p_n^{(L)}$ denote the optimum worst-input success probability for randomised lists of length at most $L$ at $h=c/\sqrt n$, with $c>0$, $K>1$ and $L\ge1$ fixed. For each partition of $[L]$ form its matrix of indicators of belonging to the same part. Let $\cQ_L$ be the convex hull of these matrices and $\Delta_L$ the probability simplex. Then
\[
\lim_{n\to\infty}p^{(L)}_n=\sup_\nu\ \inf_{0<\sigma\le c}\ \Pr_{\nu,G}\Bigl\{K^{-1}\le m\sum_{j=1}^La_je^{\sigma G_j-\sigma^2/2}\le K\Bigr\},
\]
where $\nu$ ranges over laws of $(Q,a,m)\in\cQ_L\times\Delta_L\times[0,\infty)$, and conditionally $G$ is centred Gaussian with covariance $Q$. The same limit holds if the only inputs are $e^{cs_it_j/\sqrt n}$ with signs $s_i,t_j$.
\end{theorem}

\begin{proof}
Include independent uniform row and column relabellings $R,C$ in each strategy. This cannot decrease worst-case success on either domain. Pad with zero weights and write the weights as $ma_j$, choosing arbitrary proportions if $m=0$. For fixed permutations the overlaps
\[
 Q^{(n)}_{jk}=n^{-1}\#\{i:\pi_j(i)=\pi_k(i)\}
\]
lie in $\cQ_L$ by averaging the partitions of each row. Conversely, for each $Q$ choose convex coefficients by taking the first affinely independent subset in a fixed enumeration whose hull contains $Q$, using barycentric coordinates. This is measurable. Allocate disjoint blocks of rows and corresponding columns in these proportions, rounding to integers. In each block use distinct cyclic shifts for distinct classes of the partition and the same shift within a class. On blocks smaller than $L$ use the identity. Since the number of partitions is fixed, $Q^{(n)}=Q+O_L(1/n)$.

For the centred log array $b$ of \cref{ssec:permclt}, put $W_j=\sum_i b_{R(i),C(\pi_j(i))}$. If $Q^{(n)}\to Q$ and $v\to\sigma^2$, then $(W_j)_j$ converges in law to $\sigma G$. Indeed, conditional on $C$, a fixed linear combination with coefficients $t_j$ is a permutation sum over $R$ with centred array $d_{i,u}=\sum_jt_jb_{u,C(\pi_j(i))}$. A transposition of $C$ affects at most $2L$ rows of $d$ and changes its conditional variance $\sum d_{i,u}^2/(n-1)$ by $O_{c,L,t}(1/n)$. Thus the variance concentrates by \cref{lem:exposure}. For equal labels the expected column inner product is $\sum b_{ij}^2/n$, and for distinct labels it is $-1/(n-1)$ times this by the zero row sums. The mean conditional variance is therefore
\[
 v\sum_{j,k}t_jt_k\left(Q^{(n)}_{jk}-\frac{1-Q^{(n)}_{jk}}{n-1}\right).
\]
Apply \cref{prop:permclt} conditionally, then average the characteristic functions. The exponential moment limit there supplies the common normaliser, giving joint convergence of the ratios to $e^{\sigma G_j-\sigma^2/2}$ even for singular $Q$. All limits $0\le\sigma\le c$ occur on the sign inputs by choosing $\bar t\to0$ and $\bar s\to\sqrt{1-\sigma^2/c^2}$.

Compactify $m$ by adding $\infty$, with zero success. For $\sigma>0$ the limiting success function is continuous in the parameters. At finite positive mass there are no atoms, since regressing $G$ on $\sum_jG_j$ gives strictly positive slopes by nonnegativity and unit diagonal of $Q$. Conditional on the independent residual, the weighted exponential sum increases strictly in this nondegenerate scalar Gaussian. At zero and infinity use tightness of the maximum and inverse minimum of the lognormal terms.

Pass to a subsequence attaining the upper limit with nearly optimal strategies, then to a weak limit of their compactified parameter laws. Test at any fixed $\sigma>0$ using the sign arrays just described. The joint convergence applies to every convergent sequence of parameters and corresponding lists. Thus the error relative to the limiting success function at the current parameters tends to zero uniformly over lists by sequential compactness. Integrate, take the infimum and replace infinite mass by zero to obtain the upper bound.

Conversely fix $\nu$. Move mass exactly at $m=K^{-1}$ or $K$ slightly towards one. The loss is arbitrarily small uniformly over $0<\sigma\le c$. On $[\eta,c]$ this follows by uniform continuity. Below $\eta$, a loss would require crossing the opposite endpoint and hence a lognormal term bounded away from one by a constant depending only on $K$. The Gaussian tail and a union bound make this negligible as $\eta\downarrow0$. Realise the modified law by the block construction and relabelling. Along any sequence of nearly worst inputs take a subsequence with $v\to\sigma^2$. For $\sigma>0$ conditional convergence and bounded convergence yield the stated payoff. At $\sigma=0$ all ratios converge to one in probability. In the absence of boundary mass the limiting success is $\Pr(K^{-1}<m<K)$, also the limit of the modified payoff as $\sigma\downarrow0$. Letting the perturbation vanish proves the lower bound.
\end{proof}

\subsection{Arbitrary randomised circuits at the critical scale}

\begin{theorem}\label{thm:criticalrandom}
Fix $c>0$ and $K>1$ and let $h=c/\sqrt n$. The minimum size of a randomised circuit achieving factor $K$ with probability at least $2/3$ at each input of $\cB_h$ is $\Theta_{c,K}(n)$. The upper bound is attained by monotone formulas. The lower bound holds for circuits with arbitrary fan-in-two gates \textup{(}indeed for arbitrary randomised algorithms that read at most $s$ entries non-adaptively\textup{)}, already on the rank-one inputs $x_{ij}=e^{h\xi_i}$, $\xi\in\{\pm1\}^n$. More generally, for $0<h\le1$ every such algorithm reads at least $n-1-O_K(h^{-2})$ entries.
\end{theorem}

\begin{proof}
The upper bound is the estimator at the end of \cref{sec:lists}: an average of $\lceil3e^{8c^2}/(1-K^{-1})^2\rceil$ independent uniform permutation products.

For the lower bound fix $\beta>1$ with $c\beta>\log K+6c$. Let $H$ be a fair sign and, given $H$, let $\xi_1,\dots,\xi_n$ be independent signs with $\E[\xi_i\mid H]=H\beta/\sqrt n$ (for $n>\beta^2$). Put $x_{ij}=e^{h\xi_i}$. All permutation products are equal, so $\log Y=h\sum_i\xi_i$ has conditional mean $Hc\beta$ and conditional variance at most $nh^2=c^2$. By Chebyshev's inequality, $H\log Y>\log K$ except with probability at most $c^2/(c\beta-\log K)^2\le1/36$. On this event every factor-$K$ estimate $E$ satisfies $\sgn\log E=H$. Hence an algorithm that succeeds with probability at least $2/3$ at each input predicts $H$ with probability at least $2/3-1/36$.

A circuit of size $s$ reads at most $s$ entries, hence at most $s$ of the signs $\xi_i$. Given $H=\pm1$ these are independent with laws $\mathrm{Ber}(\frac{1\pm\beta/\sqrt n}2)$ on $\{\pm1\}$, so the Kullback--Leibler divergence between the two conditional laws of the observed signs is at most
\[
s\,\frac\beta{\sqrt n}\log\frac{1+\beta/\sqrt n}{1-\beta/\sqrt n}\le\frac{4s\beta^2}n
\]
for large $n$. By Pinsker's inequality the probability of predicting $H$ is at most $\frac12(1+\sqrt{2s\beta^2/n})$, even after averaging over the random circuit. Comparing with $2/3-1/36$ gives $s\ge(5/18)^2n/(2\beta^2)$.

For general $h$, let the $\xi_i$ be independent fair signs. Conditionally on the circuit and on the at most $s$ observed signs, the remaining $R\ge n-s$ signs have a sum on a lattice of spacing two whose largest atom is $O(R^{-1/2})$, by the central binomial estimate, while success requires $h\sum_i\xi_i$ to lie in an interval of length $2\log K$, which contains at most $1+\log K/h$ lattice values of $h\sum_i\xi_i$. Hence the success probability is $O((1+\log K/h)R^{-1/2})$, and success probability $2/3$ forces $R=O_K(h^{-2})$.
\end{proof}

\subsection{Polynomially shrinking boxes}

For $h\le1$ and $K>1$ put
\[
d_*=d_*(n,h,K)=\max\Bigl(0,\,n-\frac{\log K}h\Bigr).
\]

\begin{maintheorem}[randomised size on shrinking boxes]\label{thm:shrinking}
Fix $K>1$ and $\eps>0$. For $0<h\le n^{-\eps}$ the minimum size $s_{\rm rand}$ of a randomised monotone circuit that approximates $\per$ within factor $K$ with probability at least $2/3$ at each input of $\cB_h$ satisfies
\[
s_{\rm rand}=\Theta_{K,\eps}\bigl(1+n^2h^2+\log(1+d_*)\bigr).
\]
The lower bound holds for all $0<h\le1$. For $nh$ sufficiently large in terms of $K$, the term $n^2h^2$ is a lower bound on the number of entries read by every randomised algorithm, even an adaptive one. The term $\log(1+d_*)$ uses only that the circuit is monotone with fan-in two. For $nh^2\ge c_0$ \textup{(}a constant depending on $K$\textup{)} the upper bound is attained by unbiased, homogeneous, syntactically multilinear formulas of depth $O_\eps(\log n)$.
\end{maintheorem}

At the critical scale $h=c/\sqrt n$ the theorem gives $\Theta(n)$, in accordance with \cref{thm:criticalrandom}. For $n^{-1/2}\ll h\le n^{-\eps}$, $0<\eps<1/2$, the randomised size $n^2h^2$ is polynomial, while by \cref{thm:sizelaw} the minimum deterministic size is $e^{\Theta(nh)}$, and by \cref{thm:lists} the minimum randomised list length is $e^{\Theta(nh^2)}$; the three models are thus separated by two exponential gaps. For fixed $h$ the methods of \cref{sec:formulas} give polynomial size, and the lower bound $\Omega(n^2)$ still holds; we do not know the exponent.

\subsubsection{A split with many children}

Scale the input by a common constant so that its entries lie in $[1,B]$ with $B=e^{2h}$; the scaling can be undone by a constant factor at the output. Let $x$ be an $m\times m$ matrix with entries in $[1,B]$ and $P=\per(x)$. Fix positive integers $m_1,\dots,m_b$ with sum $m$ and let $Q=m!/\prod_im_i!$. Choose independent uniform ordered partitions of the rows and of the columns into classes of sizes $m_1,\dots,m_b$, and let
\[
\mathsf Y=Q\prod_{i=1}^b\per(x[R_i,C_i])
\]
be $Q$ times the product of the permanents of the diagonal blocks. A fixed permutation respects the split (maps $R_i$ onto $C_i$ for all $i$) with probability $1/Q$, so $\E\mathsf Y=P$ identically in $x$.

\begin{lemma}\label{lem:multiway}
Let $\rho=(1-1/B)B^2<1$. Then $\E\mathsf Y^2\le(1-\rho)^{-(b-1)}P^2$.
\end{lemma}

\begin{proof}
Let $\sigma,\tau$ be independent permutations, each with probability proportional to its weight $Z_\cdot(x)$. Expanding the square, $\E\mathsf Y^2/P^2$ equals the expected number $N(\sigma,\tau)$ of ordered partitions of the $m$ pairs $\{(i,\sigma(i))\}$ into classes of the prescribed sizes that are preserved by $\tau$ (given that $\sigma$ respects the split, the row partition is uniform among the $Q$ possibilities). Condition on $\sigma$, identify its pairs with vertices, and regard $\tau$ as a directed cycle cover on these vertices. Given $\tau$, \emph{freeze} each of its edges $e$ independently with probability $1-1/x_e$. Conditional on the frozen set $F$, the remaining bijection is uniform, because each completion has joint weight proportional to $\prod_{e\in F}(x_e-1)$.

The frozen graph consists of $C$ directed cycles and a number $\ell$ of directed paths (isolated vertices included). A preserved partition puts each cycle into one class, giving at most $b^C$ choices. Fix such a choice. An allocation of the $\ell$ paths to the classes, with path counts $j_1,\dots,j_b$ and the remaining class sizes as required, is preserved by the uniform completion with probability $\prod_ij_i!/\ell!$, which is also the probability that a uniformly random ordering of the paths lists the classes consecutively in the prescribed order. For distinct allocations these ordering events are disjoint, because the cumulative sums of the positive path sizes determine the cut points. Hence the conditional expectation of $N$ is at most $b^C$.

For any partial permutation consisting of $k$ specified edges, the probability that all of them belong to $\tau$ and are frozen is at most $\rho^k/(m)_k$, where $(m)_k=m(m-1)\cdots(m-k+1)$: conditionally on previous edges the remaining permutation still has the product-weight law, and exchanging the images of two rows shows that any two candidate images of the next row have probabilities within the factor $B^2$, while the freezing probability is at most $1-1/B$. Expand $b^C=\sum_{S}(b-1)^{\abs S}$ over sets $S$ of frozen cycles. The cycles of $S$ on a given $k$-set of vertices form a permutation $\zeta$ of that set, and $\sum_{\zeta\in S_k}(b-1)^{\mathrm{cyc}(\zeta)}=\prod_{j=0}^{k-1}(b-1+j)$ (insert the vertices one at a time, either into an existing cycle or as a new cycle). Hence
\[
\E b^C\le\sum_{k=0}^m\binom mk\frac{\rho^k}{(m)_k}\prod_{j=0}^{k-1}(b-1+j)\le\sum_{k\ge0}\binom{b-2+k}{k}\rho^k\le(1-\rho)^{-(b-1)}.\qedhere
\]
\end{proof}

For $2\le b\le1/h$ and $h\le1/20$ we have $\rho\le2he^{4h}\le3h$ and so $\E\mathsf Y^2\le e^{4}P^2$. The bound of \cref{lem:multiway} was also confirmed by exact enumeration over all splits for random $m\times m$ matrices with $4\le m\le6$ and $B\le1.2$; the observed ratios never exceeded $0.95$ times the bound (\cref{app:numerics}). The freezing device is the bipartite case of the argument of \cref{ssec:split} below; it replaces the exact knowledge of the permutation law by a uniform completion, which is what makes the second moment computable.

\subsubsection{The formula}

\begin{proof}[Proof of the upper bound in \cref{thm:shrinking} for $nh^2\ge c_0$]
Let $m_0=\lceil h^{-2}\rceil$ and $b_*=\lfloor h^{-1}\rfloor\ge n^{\eps}/2$. Build a tree of instances: an instance of order $m\le m_0$ is a leaf; an instance of order $m>m_0$ is split into $b=\min(b_*,\lceil m/m_0\rceil)$ classes of balanced sizes. Define a random estimator $\mathrm{Est}(v,a)$ for a node $v$ of order $m$ and a parameter $a\ge1$ (the branching number of the parent; $a=1$ at the root) as the average of $\lceil\mathsf Da\rceil$ independent repetitions, where a repetition is
\begin{itemize}
\item at a leaf: $m!\,Z_\pi$ for a uniform $\pi$ (on the rows and columns of the subinstance);
\item at an internal node with branching $b$: a random split as above, with the $b$ diagonal blocks estimated by independent copies of $\mathrm{Est}(\cdot,b)$, multiplied together and by $Q$.
\end{itemize}
The constant $\mathsf D=e^{16}$ will do. We claim that $\mathrm{Est}(v,a)$ is unbiased with relative second moment at most $1+1/a$. At a leaf a repetition has relative second moment at most $e^{8mh^2}\le e^{16}$ by the computation at the end of \cref{sec:lists}, so the average of $\lceil\mathsf Da\rceil$ repetitions has relative variance at most $1/a$. At an internal node, conditionally on the split, the children are independent and each has relative second moment at most $1+1/b$, so a repetition has second moment at most $(1+1/b)^b\E\mathsf Y^2\le e\cdot e^4P^2\le\mathsf DP^2$; again averaging gives relative variance at most $1/a$. Unbiasedness holds by conditional independence. Averaging $\lceil3/(1-K^{-1})^2\rceil$ independent copies at the root and applying Chebyshev's inequality gives factor $K$ with probability at least $2/3$.

\emph{Size.} Full splits divide orders by $b_*\ge n^\eps/2$ up to rounding, and a split with $b<b_*$ produces leaves; hence the tree has depth $O(1/\eps)$. A child of a node of order $m$ with branching $b$ has order between $\lfloor m/b\rfloor$ and $2m/b$, so along a root-to-leaf path the product of the branching numbers is at most $2^{O(1/\eps)}n/m_{\rm leaf}$. Every non-root leaf has order at least $\lfloor m_0/2\rfloor$: if $b=\lceil m/m_0\rceil$ then $\lfloor m/b\rfloor\ge\lfloor m_0/2\rfloor$, and if $b=b_*$ then $m>m_0(b_*-1)$. The number of copies of a leaf in the expanded formula is the product of the factors $\lceil\mathsf Da\rceil$ along its path, at most $(\mathsf D+1)^{O(1/\eps)}2^{O(1/\eps)}n/m_{\rm leaf}$, and each copy has size $O(m_{\rm leaf})$; so each leaf of the tree accounts for $O_\eps(n)$ gates. There are $O(1+n/m_0)=O(1+nh^2)$ leaves, and the internal products and sums are bounded by a constant times the number of child links of the expanded tree. The total size is $O_{\eps,K}(n+n^2h^2)=O_{\eps,K}(n^2h^2)$, as $nh^2\ge c_0$. Arranging the products and averages as balanced binary trees gives depth $O_\eps(\log n)$; every product joins disjoint sets of rows and columns, so the formula is syntactically multilinear and homogeneous of degree $n$.
\end{proof}

\subsubsection{Below the critical scale}

\begin{proof}[Proof of the upper bound in \cref{thm:shrinking} for $nh^2<c_0$]
Put $u=\log K$ and work with entries in $[e^{-h},e^h]$. Let $\mu$ be the average of the $n^2$ log entries. By Jensen's inequality and \cref{lem:exposure} (transposition sensitivity $4h$),
\begin{equation}\label{eq:belowcrit}
0\le\log\frac{\per(x)}{n!}-n\mu\le2nh^2 .
\end{equation}
Let $C_K=48/u^2$ and choose $c_0=c_0(K)>0$ so small that $2c_0\le u/2$ and $C_Kc_0\le1/2$.

\emph{Case $d_*=0$}, i.e.\ $nh\le u$: the constant $n!$ is within factor $e^{nh}\le K$.

\emph{Case $d_*\ge n/10$.} Let $l=\lceil C_Kn^2h^2\rceil$, so that $l\le n/2+1\le n$; draw $l$ independent uniform entries $x_{e_1},\dots,x_{e_l}$ and return $n!\prod_tx_{e_t}^{m_t}$ with integer multiplicities $m_t\in\{\lfloor n/l\rfloor,\lceil n/l\rceil\}$ summing to $n$. The log of the product has mean $n\mu$ and variance at most $\sum_tm_t^2h^2\le4n^2h^2/l$, so by Chebyshev's inequality its deviation exceeds $u/2$ with probability at most $16n^2h^2/(lu^2)\le1/3$. By \eqref{eq:belowcrit} and $2nh^2<2c_0\le u/2$ the estimate is within factor $K$ on the complementary event. Writing $n=ql+r$, the product equals $(\prod_tx_{e_t})^q\prod_{t\le r}x_{e_t}$, computed with $O(l+\log n)$ gates by repeated squaring; and $\log n=O(\log(1+d_*))$.

\emph{Case $0<d_*<n/10$.} Then $nh<\frac{10}9u$. Let $k=\lceil d_*\rceil$, choose one uniform entry $x_e$ and return $n!x_e^k$, computed with $O(1+\log(1+d_*))$ gates. Put $\mathcal L=\log(\per(x)/n!)$. The derivative of $\mathcal L$ in $\log x_{ij}$ is the probability that $\pi(i)=j$ under the weighted law, which lies in $[e^{-4h}/n,e^{4h}/n]$ by exchanging two columns. Integrating along the segment from the all-$e^h$ matrix,
\[
nh-\mathcal L\ge e^{-4h}n\,\E_e(h-\log x_e).
\]
Underestimation by more than $u$ means $\mathcal L-k\log x_e>u$; since $kh\ge d_*h=nh-u$, this forces $k(h-\log x_e)>nh-\mathcal L$, which by Markov's inequality has probability at most $ke^{4h}/n\le\frac1{10}+o(1)$ (and probability zero if $\E_e(h-\log x_e)=0$). Symmetrically, overestimation by more than $u$ means $k\log x_e-\mathcal L>u$; as $kh\ge nh-u$ this forces $k(\log x_e+h)>\mathcal L+nh$, while $\mathcal L+nh\ge e^{-4h}n\,\E_e(\log x_e+h)$ by integrating from the all-$e^{-h}$ matrix, so Markov's inequality again gives probability at most $\frac1{10}+o(1)$. Thus the failure probability is below $1/3$ for large $n$.
\end{proof}

\subsubsection{Lower bounds}

\begin{proof}[Proof of the lower bound in \cref{thm:shrinking}]
\emph{The logarithmic term.} The two constant matrices $e^{\pm h}J$ belong to the box. Each is approximated with probability at least $2/3$, so some circuit in the support approximates both. Its output $F$ has nonnegative coefficients and some degree $d$, so $F(e^hJ)/F(e^{-h}J)\le e^{2hd}$, while the target ratio is $e^{2nh}$. Hence $2hd\ge2nh-2u$, that is $d\ge d_*$. A circuit of size $s$ computes a polynomial of degree at most $2^s$, so $s\ge\log_2d_*$.

\emph{The quadratic term.} We may assume $nh\ge4\mathsf D'$ for a constant $\mathsf D'$ chosen below, since otherwise $n^2h^2=O(1)$. Let the entries be independent, equal to $e^h$ with probability $p_0=\frac12$ or $p_1=\frac12+\mathsf D'/(nh)\le\frac34$, and to $e^{-h}$ otherwise. By the derivative bound above, raising one entry from $e^{-h}$ to $e^h$ increases $\mathcal L$ by between $2he^{-4h}/n$ and $2he^{4h}/n$. Couple the two laws with common uniform variables: the expected number of raised entries is $n^2\mathsf D'/(nh)$, so $\E_{p_1}\mathcal L-\E_{p_0}\mathcal L\ge2\mathsf D'e^{-4h}\ge2\mathsf D'e^{-4}$. The sum of the squared bounded differences is at most $n^2(2he^{4h}/n)^2\le4e^8$, so by McDiarmid's inequality \cite{mcdiarmid1989} there is an absolute $t_0$ with $\abs{\mathcal L-\E_{p}\mathcal L}\le t_0$ with probability at least $0.99$ under both laws. Choose $\mathsf D'=e^4(t_0+u)+1$. Then an algorithm achieving factor $K$ with probability at least $2/3$ at every input distinguishes the two laws, by comparing its logarithm with the midpoint of the two means, with probability at least $2/3-0.01$ under each; so the total variation distance between the laws of its observations is at least $0.31$.

An adaptive randomised algorithm reading at most $t$ entries can be simulated with $t$ independent Bernoulli variables (a fresh one for each new query, caching repetitions) and independent internal randomness. Under $p_0$ the likelihood ratio of these $t$ variables has second moment $(1+4\mathsf D'^2/(nh)^2)^t$, so by the Cauchy--Schwarz inequality the total variation distance is at most $\frac12\bigl((1+4\mathsf D'^2/(nh)^2)^t-1\bigr)^{1/2}<\frac14$ if $t\le c_Kn^2h^2$ with $c_K$ small. Hence $t>c_Kn^2h^2$. A circuit of size $s$ reads at most $s$ entries.
\end{proof}

The query lower bound is the classical two-point argument for estimating the mean of independent bits, as in the sampling lower bounds of Canetti, Even and Goldreich \cite{ceg1995}: a bias of order $1/(nh)$ in each of $n^2$ bits moves the permanent by a constant factor, and detecting it requires $\Omega(n^2h^2)$ samples.

\section{Random formulas and one division on a fixed box}\label{sec:formulas}

We now fix the radius. Throughout this section $B>1$ is a constant, the inputs are matrices with entries in $[1,B]$ (the box $\cB_h$ with $h=\frac12\log B$, rescaled by $e^{h}$), and $K>1$ is a fixed tolerance. By \cref{thm:sizelaw} applied to the subbox of ratio $\min(B,e^2)$ every deterministic monotone circuit approximating the permanent within factor $K$ on this box has size $e^{\Omega_B(n)}$. We show that three mild relaxations of the model each bring the size down to a polynomial: randomisation with a pointwise guarantee, randomisation with logarithmically many random bits, and a single division at the output. All three upper bounds are monotone in every other respect.

\subsection{The balanced split}\label{ssec:split}

Let $x\in[1,B]^{n\times n}$, $P=\per(x)$, $n\ge2$ and $a=\lfloor n/2\rfloor$. Choose independent uniform $a$-subsets $R_1$ of the rows and $C_1$ of the columns, let $R_2,C_2$ be their complements, and put
\[
\mathsf Y=\binom na\per(x[R_1,C_1])\per(x[R_2,C_2]).
\]
This is the split of \cref{lem:multiway} with $b=2$ classes of sizes $a,n-a$; in particular $\E\mathsf Y=P$ identically. \Cref{lem:multiway} bounds $\E\mathsf Y^2$ only when $(1-1/B)B^2<1$; the following lemma removes this restriction.

\begin{lemma}\label{lem:split}
There is a constant $C_B$, depending only on $B$, such that $\E\mathsf Y^2\le C_BP^2$ for all $n\ge2$ and all $x\in[1,B]^{n\times n}$.
\end{lemma}

\begin{proof}
By the first two paragraphs of the proof of \cref{lem:multiway} (with $b=2$), $\E\mathsf Y^2/P^2\le\E2^C$, where $C$ is the number of cycles of the frozen graph: here $\sigma$ is an arbitrary fixed permutation, $\tau$ is sampled with probability proportional to its weight, its pairs are identified as in that proof, and each edge $e$ of $\tau$ is frozen independently with probability $1-1/x_e$.

Order the $n$ edges of $\tau$ by independent uniform labels $U_e\in[0,1]$ and freeze $e$ if $U_e\le1-1/x_e$. Every frozen edge has $U_e\le1-1/B$, so the frozen set is contained in the initial segment of the label order formed by the edges with $U_e\le1-1/B$. Its length is $n-M$, where $M\sim\mathrm{Bin}(n,1/B)$ is independent of the order (the ranks of i.i.d.\ continuous labels are independent of the number of labels below a threshold). A cycle of the frozen graph is a cycle of $\tau$ all of whose edges are frozen, hence also a cycle of the larger set. So $C$ is at most the number $C'$ of cycles of $\tau$ contained in the initial segment.

Reveal the initial segment one edge at a time: when $j$ rows remain unrevealed, choose one of them uniformly and reveal its image under $\tau$. Given the history, the unrevealed part of $\tau$ still has the product-weight law, and the revealed edge closes a cycle only if the image is one specific column among the $j$ available; by exchanging the images of two rows, this has probability at most $B^2/j$. Hence, with $\bar b=\lceil B^2\rceil$,
\[
\E[2^{C'}\mid M]\le\prod_{j=M+1}^n\Bigl(1+\frac{B^2}j\Bigr)\le\prod_{j=M+1}^n\frac{j+\bar b}{j}=\prod_{i=1}^{\bar b}\frac{n+i}{M+i}.
\]
On the event $M\ge n/(2B)$ the right side is at most $(2B)^{\bar b}$, and on the complement it is at most $(n+\bar b)^{\bar b}$, while $\Pr(M<n/(2B))\le e^{-n/(8B)}$ by the Chernoff bound. Thus $\E2^C\le(2B)^{\bar b}+(n+\bar b)^{\bar b}e^{-n/(8B)}\le C_B$.
\end{proof}

The coupling with a uniform initial segment is what makes the exposure argument insensitive to the weights: freezing is weight-dependent, but it is dominated by an exposure in uniformly random order. The hafnian requires an additional estimate on the number of paths on each side of a split. We give the argument in \cref{thm:hafsplit}.

\subsection{Random monotone formulas}

\begin{theorem}[random formulas]\label{thm:randomformulas}
There is a distribution of monotone formulas $\mathsf Z$, chosen independently of the input, such that every formula in its support is homogeneous of degree $n$, syntactically multilinear, of depth $O_B(\log(n+1))$ and size $n^{O_B(1)}$, and
\[
\E\mathsf Z=\per\quad\text{as polynomials},\qquad\E\mathsf Z^2\le2\per(x)^2\quad\text{for }x\in[1,B]^{n\times n}.
\]
Consequently, for $0<\eps,\delta<1$, the average of $\lceil\delta^{-1}\eps^{-2}\rceil$ independent copies has relative error at most $\eps$ with probability at least $1-\delta$ at each input of the box.
\end{theorem}

\begin{proof}
At order one return the input entry. At order $m\ge2$ repeat independently $t_B=\lceil4C_B\rceil$ times: draw a balanced split, estimate the two diagonal blocks by independent recursive copies, and multiply the two estimates and the constant $\binom m{\lfloor m/2\rfloor}$; return the average of the repetitions. Unbiasedness follows by induction and conditional independence. If the two recursive estimates have relative second moments at most $2$, a single repetition has second moment at most $4\E\mathsf Y^2\le4C_BP^2$ by \cref{lem:split}, so the average has variance at most $P^2$ and second moment at most $2P^2$. The formula has $\lceil\log_2n\rceil$ splitting levels; each level multiplies the size by at most $2t_B$, giving size $O((2t_B)^{\lceil\log_2n\rceil})=n^{O_B(1)}$, and depth $O(\log t_B\cdot\log n)$ after balancing the averages. Products join disjoint sets of rows and columns. The last assertion is Chebyshev's inequality.
\end{proof}

All the randomness is used before the input is seen, the formulas contain no subtraction, no division and no data-dependent choice, and the identity $\E\mathsf Z=\per$ holds as an identity of polynomials, hence also outside the box. Only the variance bound uses the bound $B$ on the ratios of the entries. Since every formula in the support is a nonnegative combination of permutation monomials, the guarantee is invariant under positive diagonal scalings: it holds at every positive matrix that is a row and column scaling of a matrix in $[1,B]^{n\times n}$. Compared with the approximation scheme of Jerrum, Sinclair and Vigoda \cite{jsv2004} (see also \cite{bsvv2008,jerrum2003}), the class of matrices is much smaller, but the algorithm is a nonadaptive monotone formula. Compared with the deterministic algorithms based on scaling \cite{lsw2000,gurvitssamorodnitsky2014} and on Taylor expansion \cite{barvinok2016complex,barvinok2017hafnians}, the approximation factor is arbitrarily close to one and no subtraction is used.

\subsection{All matching sizes at once}

For $0\le k\le n$ let $P_k(x)=\sum_M\prod_{e\in M}x_e$ be the sum over $k$-matchings $M$ of the complete bipartite graph $K_{n,n}$, so that $P_n=\per$ and $P_0=1$, and $\sum_kP_kz^k$ is the monomer--dimer partition function \cite{heilmannlieb1972,jerrumsinclair1989}.

\begin{theorem}\label{thm:allsizes}
There is a distribution of monotone circuits of size $n^{O_B(1)}$, chosen independently of the input, with outputs $\mathsf Z_0,\dots,\mathsf Z_n$ such that each $\mathsf Z_k$ is homogeneous of degree $k$ and syntactically multilinear, $\E\mathsf Z_k=P_k$ identically and $\E\mathsf Z_k^2\le2P_k^2$ on $[1,B]^{n\times n}$. In particular, averaging $O((n+1)\eps^{-2}\delta^{-1})$ copies gives, with probability at least $1-\delta$ at each input, relative error at most $\eps$ for all $P_k$ simultaneously, and hence for $\sum_kP_kz^k$ simultaneously for all $z\ge0$.
\end{theorem}

\begin{proof}
Give each edge the formal weight $1+zx_e$. The coefficient of $z^k$ in $\per(J+zx)$ is $Q_k=(n-k)!\,P_k$, since every $k$-matching extends to $(n-k)!$ perfect matchings. A term of $Q_k$ is a perfect matching with $k$ marked edges, weighted by the product over the marked edges. A balanced split is compatible with a marked perfect matching according to the underlying perfect matching, so with $Q_{i,j}$ the $j$-th coefficient of block $i$ the estimator $\mathsf Y_k=\binom na\sum_jQ_{1,j}Q_{2,k-j}$ is unbiased for $Q_k$, and $\E\mathsf Y_k^2/Q_k^2$ is the expected number of compatible $a$-subsets of the first of two independent marked perfect matchings sampled from the coefficient law of $Q_k$.

The proof of \cref{lem:split} applies to marked matchings with three changes. (a) Freeze only marked edges, each with probability $1-1/x_e$; given the frozen set $F$, every extension with $k-\abs F$ further marks has weight proportional to $\prod_{e\in F}(x_e-1)$, and each perfect matching of the remaining vertices admits the same number $\binom{n-\abs F}{k-\abs F}$ of placements of the remaining marks, so the underlying completion is again uniform. (b) The freezing probability of every edge is at most $1-1/B$ (zero for unmarked edges), so the domination by a uniform initial segment of length $n-M$ is unchanged. (c) In the exposure, exchanging the images of two rows carries the marks along with the edges; it preserves the number of marks, changes the weight by a factor at most $B^2$ and is a bijection, so the probability of closing a cycle is still at most $B^2/j$. Hence $\E\mathsf Y_k^2\le C_BQ_k^2$ uniformly in $k$.

Now run the recursion of \cref{thm:randomformulas} with arrays of coefficients: the order-one array is $(1,x_e)$; a repetition convolves the arrays returned by the two independent recursive copies and multiplies by $\binom m{\lfloor m/2\rfloor}$; the arrays of $t_B$ repetitions are averaged. Coefficients are unbiased by conditional independence. Conditionally on the split, the $L^2$ norm of a product of one coefficient from each child is at most twice the product of their means, so by the triangle inequality in $L^2$ the conditional norm of the convolution coefficient is at most $2\mathsf Y_k$; hence one repetition has second moment at most $4\E\mathsf Y_k^2\le4C_BQ_k^2$ and the average at most $2Q_k^2$. A node of order $m$ costs $O(m^2)$ gates for all coefficients, so the size $S(m)\le2t_BS(\lceil m/2\rceil)+O(t_Bm^2)$ is polynomial. Finally multiply the $k$-th output by $1/(n-k)!$. The simultaneous statement follows from Chebyshev's inequality and a union bound over the $n+1$ coefficients, and nonnegativity of the coefficients transfers relative errors to $\sum_kP_kz^k$ for every $z\ge0$.
\end{proof}

The point of \cref{thm:allsizes} is that the coefficients are obtained directly, with nonnegative operations only; evaluating the partition function at several activities and interpolating would require subtraction.

\subsection{Near-quadratic formulas on a smaller box}

\begin{theorem}\label{thm:nearquadratic}
For every $\gamma>0$ there is $B_\gamma>1$ such that on $[1,B_\gamma]^{n\times n}$ the permanent has an unbiased random homogeneous syntactically multilinear formula of size $O_\gamma(n^{2+\gamma})$, depth $O_\gamma(\log(n+1))$ and relative variance at most one. Every randomised algorithm achieving factor two with probability at least $2/3$ at each input of this box reads $\Omega_\gamma(n^2)$ entries in the worst case, even adaptively.
\end{theorem}

\begin{proof}
Choose an integer $b\ge2$ with $\log_b(b+1)<1+\gamma$, then $v\in(0,1)$ with $(1+v)^b<1+(b+1)v$ (possible since the two sides agree at $v=0$ and their derivatives are $b<b+1$), and finally $B_\gamma>1$ so close to one that $\rho=(1-1/B_\gamma)B_\gamma^2$ satisfies $(1-\rho)^{-(b-1)}(1+v)^b\le1+(b+1)v$. At an instance of order $m\ge b$ split into $b$ classes of sizes differing by at most one, recurse independently on the $b$ diagonal blocks, and average $b+1$ independent repetitions; evaluate instances of order less than $b$ exactly. If the children have relative variance at most $v$, a repetition has relative second moment at most $(1-\rho)^{-(b-1)}(1+v)^b\le1+(b+1)v$ by \cref{lem:multiway}, so the average has relative variance at most $v<1$. Each node has $b(b+1)$ recursive children and there are at most $\lceil\log_bn\rceil$ levels, so the size is $O_b((b(b+1))^{\log_bn})=O(n^{1+\log_b(b+1)})=O(n^{2+\gamma})$. The lower bound is the quadratic term of \cref{thm:shrinking}, whose proof applies verbatim for fixed $h=\frac12\log B_\gamma$ (with $\log K=\log2$).
\end{proof}

\subsection{One division at the output}

For nonnegative reals $y_1,\dots,y_L$ let $e_i(y)$ be their elementary symmetric polynomials, and for even $L\ge2$ and $j=L/2$ put
\[
\mathcal R(y)=\frac{j\,e_j(y)}{(L-j+1)\,e_{j-1}(y)} .
\]

\begin{lemma}[a robust positive mean]\label{lem:esym}
Let $P>0$ and $0<\eta<1/2$. If at most $b\le\eta L$ of the values $y_t$ lie outside $[(1-\eta)P,(1+\eta)P]$, then
\[
(1-\eta)\frac{L-b-j+1}{L-j+1}\le\frac{\mathcal R(y)}P\le(1+\eta)\frac{j}{j-b},
\]
regardless of the size of the outlying values.
\end{lemma}

\begin{proof}
At least $L-b\ge j$ values are positive, so $e_{j-1}>0$. Write $e_S=\prod_{t\in S}y_t$. Every $j$-set arises from $j$ of its $(j-1)$-subsets by adding one element, so $je_j=\sum_{\abs S=j-1}e_S\sum_{t\notin S}y_t$. Outside each $S$ there are at least $L-j+1-b$ good values, each at least $(1-\eta)P$, which gives the lower bound. For the upper bound count only additions of good values: $\sum_{\abs S=j-1}e_S\sum_{t\notin S,\ t\text{ good}}y_t$ counts every $j$-set at least $j-b$ times, and is at most $(L-j+1)(1+\eta)Pe_{j-1}$.
\end{proof}

The ratio $\mathcal R$ is a ``positive median'': like the median it ignores a small fraction of arbitrarily large outliers, but it is a quotient of two polynomials with nonnegative coefficients, computable by the recurrence $e_i^{(t)}=e_i^{(t-1)}+y_te_{i-1}^{(t-1)}$ with $O(L^2)$ monotone gates. Its robustness is related to Newton's and Maclaurin's inequalities for elementary symmetric means \cite{hlp1952}.

\begin{theorem}[one division]\label{thm:onedivision}
Let $0<\eps\le1/2$. There are monotone circuits $N_k,D_k$ of size polynomial in $n$ and $1/\eps$, with $D_k>0$ on the box, such that $N_k/D_k$ approximates $P_k$ within relative error $\eps$ on all of $[1,B]^{n\times n}$, for each $0\le k\le n$. The polynomials $N_k,D_k$ are homogeneous of degrees $jk$ and $(j-1)k$ for some $j$ polynomial in $n/\eps$. Moreover one quotient of polynomial-size monotone circuits approximates $\sum_kP_kz^k$ within relative error $\eps$ simultaneously for all $x$ in the box and all $z\ge0$. There is also a uniform distribution on polynomially many monotone circuits, sampled with $O_B(\log(n+1)+\log(1/\eps))$ random bits, that is accurate for all $P_k$ with probability at least $1-\eps$ at each input.
\end{theorem}

\begin{proof}
Let $\eta=\eps/32$. Averaging $O((n+1)\eta^{-3})$ independent copies in \cref{thm:allsizes} gives a random circuit whose outputs are simultaneously within relative error $\eta/4$ of all $P_k$ at any given input, except with probability at most $\eta/4$. Place a grid in logarithmic coordinates on $[0,\log B]^{n^2}$ with mesh at most $\eta/(16n)$; it has $G\le(2+16n\log B/\eta)^{n^2}$ points. Draw $L$ independent copies of the random circuit, with $L$ the least power of two at least $C\eta^{-1}\log(2G)$. At a fixed grid point the number of failing copies is dominated by a binomial variable with mean $\eta L/4$, so it exceeds $\eta L$ with probability at most $\exp(((e-1)/4-1)\eta L)\le e^{-\eta L/2}$. For a large absolute $C$ a union bound shows that some list of $L$ circuits has at most $\eta L$ failures at every grid point.

Fix this list. For an arbitrary input choose a grid point within $\eta/(16n)$ in every log coordinate. Every polynomial with nonnegative coefficients that is homogeneous of degree $k\le n$ changes by a factor in $[e^{-\eta/16},e^{\eta/16}]$ between the two points; this applies to the outputs of the circuits and to $P_k$. Hence at the input at least $(1-\eta)L$ members of the list are within relative error $\eta$ of $P_k$ for every $k$. Applying \cref{lem:esym} to the $k$-th outputs, with $b\le\eta L$ and $j=L/2$, the ratio lies in $[(1-\eta)(1-2\eta),(1+\eta)/(1-2\eta)]\subseteq[1-\eps,1+\eps]$. This is $N_k/D_k$, of the stated degrees. For the activity assertion use
\[
\frac{\sum_{k=0}^nz^kN_k\prod_{i\ne k}D_i}{\prod_{i=0}^nD_i},
\]
which has polynomial size and one division, since relative errors are preserved under nonnegative combinations. Choosing a uniformly random member of the list gives the last assertion, with failure probability at most $\eta\le\eps$ at each input.
\end{proof}

The list is selected by an existence argument, and we do not claim a deterministic polynomial-time procedure for finding it. The construction gives an approximation by a quotient of positive polynomials on a box bounded away from zero; it is not an exact subtraction-free representation of the permanent. For exact subtraction-free computation with division see Fomin, Grigoriev and Koshevoy \cite{fgk2016} and Grigoriev and Koshevoy \cite{grigorievkoshevoy2016}, and for the elimination of divisions in general arithmetic circuits see Strassen \cite{strassen1973}.
\subsection{Random formulas and one division for the hafnian}

On the complete graph on $2n$ vertices, give each unordered pair a variable $x_e\in[1,B]$. Let $H_k$ be the generating polynomial of its $k$-edge matchings, so $H_n=\haf(x)$. For comparison, Barvinok \cite{barvinok2017hafnians} gives a quasi-polynomial time approximation on such boxes by approximating the logarithm.

\begin{theorem}\label{thm:hafsplit}
For every fixed $B>1$, \cref{thm:randomformulas} holds with $\haf$ in place of $\per$. The conclusions of \cref{thm:allsizes,thm:onedivision} hold for $(H_k)_{0\le k\le n}$ on the same box of edge weights.
\end{theorem}

\begin{proof}
Write $Q_k=[z^k]\haf(J+zx)=(2n-2k-1)!!\,H_k(x)$, where $(-1)!!=1$. A term is a perfect matching with $k$ marked edges, weighted by the product of the marked weights. For $n\ge2$ put $a=\lfloor n/2\rfloor$ and take a uniform $2a$-subset $S$ of the vertices. A matching respects $S$ if it uses no edge between $S$ and its complement. The probability for a fixed perfect matching is
\[
 p=\frac{\binom na}{\binom{2n}{2a}}.
\]
Thus $\mathsf Y_k=p^{-1}\sum_i Q_i(S)Q_{k-i}(S^c)$, using the corresponding polynomials on each side, is unbiased for $Q_k$. For independent marked perfect matchings $\sigma,\tau$ with law proportional to their weights let $N$ count the $2a$-sets respected by both. Expanding the square gives
\[
 \frac{\E\mathsf Y_k^2}{Q_k^2}
 =\frac{\binom{2n}{2a}}{\binom na^2}\,\E N .
\]
By Stirling's formula the prefactor is $O(\sqrt n)$. We prove $\E N=O_B(n^{-1/2})$ uniformly in $k$.

\emph{The remaining paths.}
Fix $\sigma$, contract its pairs to $n$ vertices, and freeze each marked edge $e$ of $\tau$ independently with probability $1-1/x_e$, leaving unmarked edges unfrozen. Conditional on the frozen set $F$, completion on the free endpoints is a uniform perfect matching. Indeed the joint weight of each marked completion is proportional to $\prod_{e\in F}(x_e-1)$, and there are $\binom{n-|F|}{k-|F|}$ ways to place the remaining marks. The contracted frozen graph has $C$ cycles (including loops and double edges) and $\ell$ paths, counting isolated vertices as paths. Each path has two free endpoints. An admissible set is a union of cycles and paths of total size $a$ in contracted vertices. If it contains $j$ paths, its conditional probability of surviving the completion is
\[
 \frac{(2j-1)!!(2\ell-2j-1)!!}{(2\ell-1)!!}
 =\frac{\binom{\ell}{j}}{\binom{2\ell}{2j}}
 \le \frac{C_0}{\binom{\ell}{j}}
 \sqrt{\frac{\ell+1}{(j+1)(\ell-j+1)}} ,
\]
by the central binomial estimates, including $j=0,\ell$. For each choice of cycles, the sum of $1/\binom{\ell}{j}$ over subsets of paths of the required total size is at most one. In a uniform ordering of the paths this is the probability that a prefix has that size, since all path sizes are positive. Consequently $\E[N\mid F,\sigma]\le C_0\,2^C$, improving to $O_{\delta}(2^C/\sqrt n)$ if every admissible union has $j,\ell-j\ge\delta n$.

\emph{Exponential moments of closed cycles.}
For every fixed $t>1$ we have $\E[t^C\mid\sigma]=O_{B,t}(1)$. Give the edges of $\tau$ independent uniform labels and freeze a marked edge precisely when its label is at most $1-1/x_e$. The frozen edges are contained in the first $n-M$ in increasing label order, with $M\sim\mathrm{Bin}(n,1/B)$ independent of the order and the matching. When $j$ edges remain, expose a uniformly chosen free endpoint and its partner. This generates the uniform edge order. Only the other free endpoint of the same path can close a cycle. The conditional probability of any prescribed partner is at most $B^2/(2j-1)$, since switching two edges bijects any two possible partner choices and changes the marked weight by a factor at most $B^2$ (carry each mark with its edge under the switch). Therefore
\[
 \E[t^C\mid M,\sigma]\le
 \prod_{j=M+1}^n\left(1+\frac{(t-1)B^2}{2j-1}\right)
 \le\prod_{i=1}^{\lceil(t-1)B^2\rceil}\frac{n+i}{M+i}.
\]
On $M\ge n/(2B)$ this is bounded, and the polynomial bound on the complement is absorbed by the Chernoff tail as in \cref{lem:split}.

\emph{Both sides contain many paths.}
Conditional on both marked matchings, let $T$ count contracted vertices in frozen components of more than $2L$ vertices, where $L$ is fixed. From any such vertex there is a run of $L$ frozen edges in one of the two directions of its original cycle. Hence $\E[T\mid\sigma,\tau]\le2n(1-1/B)^L$. Choose $L=L(B)$ to make this at most $n/16$. Changing one freezing coin changes $T$ by at most $4L$, because only the vertices of at most two small components can enter or leave the count. The bounded differences inequality \cite{mcdiarmid1989} gives $\Pr(T>n/8)\le e^{-\Omega_B(n)}$. Also $\Pr(C>n/(16L))\le e^{-\Omega_B(n)}$ by the moment bound. Outside these two exceptional events, at most $n/4$ vertices are in large components or small cycles. Each side of any admissible union therefore contains at least $\lfloor n/2\rfloor-n/4$ vertices in paths of size at most $2L$, so $j,\ell-j\ge n/(10L)$ for sufficiently large $n$. These events depend only on $F$ and $\sigma$. The improved conditional estimate now gives $O_B(n^{-1/2})$ in expectation on the good event. On the exceptional event, Cauchy--Schwarz with $\E4^C=O_B(1)$ gives an exponentially small contribution.

We have proved $\E\mathsf Y_k^2\le C_B'Q_k^2$ for all $k,n$, increasing the constant for small orders. For $k=n$ the convolution has a single term, so the recursion of \cref{thm:randomformulas} with factor $1/p$ and $\lceil4C'_B\rceil$ repetitions yields the claimed homogeneous formula. For all $k$ at once use the array recursion of \cref{thm:allsizes}, starting at $(1,x_e)$, then divide by $(2n-2k-1)!!$ by multiplying by its reciprocal. The same conditional $L^2$ triangle inequality and averaging bound the relative second moments by two. Finally use the grid and elementary symmetric ratios of \cref{thm:onedivision} in $\binom{2n}2$ logarithmic coordinates. All coefficients remain nonnegative and all degrees at most $n$ before forming the ratios, so its interpolation and simultaneous guarantees apply unchanged.
\end{proof}

\subsection{The separation, and the price of the mean}

\begin{theorem}[four models]\label{thm:separation}
Fix $B>1$ and $K>1$, and consider the permanent on $[1,B]^{n\times n}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every deterministic monotone circuit approximating within factor $K$ has size $e^{\Omega_B(n)}$; this holds already for approximation on $\{1,\sqrt B,B\}^{n\times n}$, and even on $\{1,B\}^{n\times n}$ with no degree restriction.
\item A distribution on monotone formulas of polynomial size and logarithmic depth, chosen independently of the input, has mean exactly $\per$ and is within factor $K$ with probability at least $2/3$ at each input.
\item With nonuniform advice the distribution can be supported on polynomially many formulas and sampled with $O_{B,K}(\log n)$ random bits, retaining the pointwise guarantee but not the mean.
\item A deterministic quotient of two polynomial-size monotone circuits approximates within factor $K$ on the whole box.
\end{enumerate}
In \textup{(ii)}--\textup{(iv)} the factor $K$ can be replaced by $1+n^{-O(1)}$ at polynomial cost.
\end{theorem}

\begin{proof}
Part (i) follows directly from \cref{thm:twodense} at $k=n$, since $1/n!\le(e/n)^n$. Part (ii) is \cref{thm:randomformulas}. For (iii) apply the grid argument of \cref{thm:onedivision} directly to the formulas in (ii). Part (iv) is \cref{thm:onedivision}, taking $\eps$ with $[1-\eps,1+\eps]\subseteq[K^{-1},K]$. The same choices with inverse-polynomial $\eps$ have polynomial cost.
\end{proof}

The order of quantifiers is what separates the models. A random formula is accurate at each fixed input with high probability, a deterministic quotient is accurate at all inputs simultaneously, and the short list of (iii) has a large fraction of accurate members at every input even though its mean overshoots exponentially somewhere. This last phenomenon is forced.

\begin{corollary}[rare failures dominate the mean]\label{cor:overshoot}
Let $P$ be the permanent and $0<h\le1$ be fixed and let a distribution on $D$ monotone circuits of size at most $s$ succeed within factor $K$ with probability at least $p>0$ at each input of $\cB_h$, where $p,K$ are fixed. If $\log D+\log s=o(n)$, then for large $n$ its mean $\bar F$ satisfies $\bar F(v)\ge e^{cnh^2}P(v)$ at some corner $v$, where $c>0$ depends only on the constants of \cref{thm:A}. Moreover, every circuit $G$ in the support of size $e^{o(n)}$ that satisfies $G(\one)\ge P(\one)/K$ overshoots: $G(v)\ge e^{cnh^2}P(v)/K$ at some corner $v$.
\end{corollary}

\begin{proof}
Since all outputs are nonnegative, $\bar F(\one)\ge pP(\one)/K$. The mean is computed by a monotone circuit of size at most $D(s+3)$, so by \cref{thm:corner} its corner ratio satisfies $\log\mathcal R\ge c'nh^2$ for large $n$, i.e.\ $\max_v\bar F(v)/P(v)\ge e^{c'nh^2}p/K\ge e^{cnh^2}$ with $c<c'$. The second assertion is \cref{thm:corner} applied to $G$.
\end{proof}

In particular, at the overshooting corner the expected contribution of the \emph{failed} branches alone is at least $(e^{cnh^2}-K)P(v)$. The list of \cref{thm:separation}(iii) therefore cannot replace the distribution of (ii) when the mean is taken, however small its failure fraction; the median, or the ratio $\mathcal R$ of \cref{lem:esym}, is needed to suppress the outliers. Conversely, an exactly unbiased distribution supported on polynomial-size branches needs $\Omega_h(n)$ random bits when the number of branches is $2^{\#\text{bits}}$ (\cref{cor:mixtures}). The second assertion of \cref{cor:overshoot} says that every useful branch of a randomised algorithm must overshoot somewhere by an exponential factor: no small monotone circuit is a one-sided (lower) approximation of the permanent that is also accurate at $\one$.

\begin{proposition}[the denominator must vary]\label{prop:denominator}
With $c,C$ as in \cref{thm:A}, increasing $C$ to allow two extra gates, let $N,D$ be monotone circuits with $D>0$, such that $N/D$ approximates $P$ within factor $K$ on $\cB_h$ \textup{(}or on the grid of \cref{thm:A}\textup{)}, where $P$ satisfies the hypotheses of \cref{thm:A}. If $N$ has size $s$ with $\log(s+1)<cnh-C\log(n+1)$, then
\[
\log\frac{D(e^h\one)}{D(e^{-h}\one)}\ge2cnh^2-2\log K,\qquad\text{hence}\qquad\deg D\ge cnh-\frac{\log K}h .
\]
No assumption on the size of $D$ is needed.
\end{proposition}

\begin{proof}
Let $R=D(e^h\one)/D(e^{-h}\one)$. By monotonicity $D(e^{-h}\one)\le D(x)\le D(e^h\one)$ on the box, so the scaled numerator $N/\sqrt{D(e^{-h}\one)D(e^h\one)}$ is a monotone circuit of size $s+O(1)$ that approximates $P$ within factor $K\sqrt R$. By \cref{thm:A} the first alternative must hold: $\log(K\sqrt R)\ge cnh^2$. Finally $R\le e^{2h\deg D}$ because $D$ has nonnegative coefficients.
\end{proof}

For fixed $h,K$ and a subexponential-size numerator the denominator therefore has degree $\Omega(n)$ and dynamic range $e^{\Omega(n)}$ on the box. This is compatible with \cref{thm:onedivision}, whose denominator $e_{j-1}$ of the list has degree $(j-1)n$.

\subsection{Directed Hamilton paths and cycles}

\begin{theorem}\label{thm:tours}
The four conclusions of \cref{thm:separation} hold also for the hafnian and for the directed Hamilton path and cycle polynomials of complete loopless digraphs, using the corresponding sets of edge variables. For the directed cases the unbiased formula $\mathsf Z$ for the target $P$ satisfies $\E\mathsf Z^p\le 2P^p$ at each input for some $1<p\le2$ depending only on $B$.
\end{theorem}

\begin{proof}
The lower bound in each case follows from \cref{thm:twodense}. For paths take $k=n-1$ after splitting vertices. Indeed $n!$, $(n-1)!$ and $(2n-1)!!$ all give the required atom bound, by $n!\ge(n/e)^n$. For the hafnian the upper bounds follow from \cref{thm:hafsplit} and its grid argument. We give the directed construction.

\emph{Splitting an order.}
On $m$ vertices, attach left and right factors $L_u,R_v$ to the first and last vertices of an order, and multiply by the weights of its successive arcs. All factors and arc weights are in $[1,B]$. Write $P$ for the resulting order sum. For $m\ge2$ put $a=\lfloor m/2\rfloor$, $b=m-a$. Choose a uniform $a$-set $S$, put $T=S^c$, then choose $i\in S,j\in T$ independently and uniformly. Let $P_S^i$ be the sum of orders of $S$ ending at $i$ with left factor only, and $P_T^j$ the sum on $T$ starting at $j$ with right factor only. Then
\[
 Y=\binom ma ab\, P_S^i x_{ij}P_T^j
\]
has mean $P$ identically, by cutting each order at position $a$. We will show that $\E (Y/P)^p$ is bounded in terms of $B$ for some $p>1$.

\emph{Comparing orders and permutations.}
For a matrix $A$ with entries bounded above and below by fixed positive constants let $H(A)$ be its order sum with unit endpoint factors. We claim $H(A)\asymp\per A$, with constants depending only on the entry bounds. For related cycle-cover estimates see \cite{barvinokdense}. Scale by the minimum for the analysis of the weighted permutation law, so entries lie in $[1,B']$. Freeze as in \cref{lem:split} with the identity as reference. Let $C$ count frozen cycles and $M$ the unassigned rows. The proof of that lemma gives $\E 2^C=O_{B'}(1)$ and $\Pr(M<m/(2B'))\le e^{-m/(8B')}$. Conditional on the frozen set with $C=0$, the remaining $M$ directed paths admit a uniform completion, a single cycle with probability $1/M$. A frozen cycle otherwise prevents a single cycle unless every edge was frozen. This bounds the probability of one cycle by $O_{B'}(1/m)$. Conversely, conditional on the initial permutation the cycles freeze independently with probabilities $p_i\le1-1/B'$. Thus
\[
 \Pr(C=0)\ge\E\exp(-B'\textstyle\sum_i p_i)
 \ge \exp(-B'\E C)\gg_{B'}1 .
\]
This gives the lower bound of order $1/m$. Opening a cycle at any of its $m$ edges changes its weight by a bounded factor for the original matrix, proving the claim. The singleton case is immediate.

Fill the diagonal by ones before scaling. Let $D_{uv}=\alpha_u A_{uv}\beta_v$ have row and column sums $m$, by \cite{sinkhorn1964}. Normalise $\min\alpha_u=1$. The scaling equations bound the ratios within each family of scale factors by the entry ratio, so the factors and $D_{uv}$ are bounded above and away from zero. The argument of \cref{cor:listwindow} applied to $D/m$ gives $\per D\asymp m!$ with constants depending on the entry bounds, since the uniform estimate of \cite[Proposition~3.1]{divouxwang2026} requires only fixed entry and spectral bounds. For the mean entry $\bar A$, Jensen gives
\[
 \bar A=\sum_{u,v}\frac{D_{uv}}{m^2}(\alpha_u\beta_v)^{-1}
 \ge \left(\prod_u\alpha_u\beta_u\right)^{-1/m}.
\]
It follows that $H(D)\gg m!$ and $H(A)\ll m!\bar A^m$. The latter estimate also applies to principal blocks of $D$, rescaling the block first.

\emph{Density of a weighted split.}
Use $A=x$ and replace $L_u,R_v$ by $\beta_uL_u,\alpha_vR_v$ in the scaling. Every order contributing to $Y$ or $P$ is multiplied by the same $\prod_u\alpha_u\beta_u$, leaving $Y/P$ unchanged. The scaled $P$ is at least $c_Bm!$. Fixing the last vertex in the first block costs at most a factor $C_B/a$ relative to the free sum, since swapping vertex names bijects endpoint classes and changes at most four arcs and one endpoint factor. The other block costs $C_B/b$ similarly. Write
\[
 E=D-J,\quad W=\sum_{u,v\in S}E_{uv}=\sum_{u,v\in T}E_{uv},
 \quad z=\one_S-\one_T,\quad M_0=(E+E^\top)/(2m).
\]
The equality uses zero margins and gives $4W=m z^\top M_0z$. Applying the block estimates yields
\[
 \frac YP\le C_B(1+W/a^2)^a(1+W/b^2)^b
 \le C_B\exp(c_m z^\top M_0z),
 \qquad c_m=\tfrac m4(1/a+1/b)\le2 .
\]
Let $\mu$ be the uniform law of $S$ and $\nu$ the law of the first $a$ vertices as a set in the weighted order. Summing over boundary vertices gives $\dd\nu/\dd\mu=\E[Y/P\mid S]$, with the same upper bound.

\emph{Linear concentration under $\nu$.}
For $|f_i|\le L/\sqrt m$, $L>0$, we claim
\[
 \nu\{|f^\top z|>uL\}\le C_B e^{-c_Bu^2}\qquad (u\ge0).
\]
Draw an order according to the original weights. Freeze each consecutive arc of weight $x$ independently with probability $1-1/x$. Conditional on the frozen chains, including isolated vertices, the unfrozen weights cancel. Each arrangement of the chains has probability proportional to its two endpoint factors, hence density at most $B^2$ relative to uniform. A uniform arrangement can be made by giving chains independent fair signs, putting the positive chains first, and ordering each sign class uniformly. Symmetry gives the uniform order. For the vertex signs $w$ inherited from the chains, moving the cut changes at most $(|\sum_iw_i|+1)/2$ signs, so
$|f^\top z|\le |f^\top w|+L(|\sum_i w_i|+1)/\sqrt m$.
The two sums on the right depend only on chains and signs. To bound them, condition instead on the original order before freezing. Its signs start fair and refresh to independent fair signs with probability $1/x\ge1/B$ at each step. Exposing them successively, coupling futures until the next refresh bounds the conditional range of the martingale increment for $f^\top w$ by $2BL/\sqrt m$. Both this sum and the sum with $f_i=1/\sqrt m$ are centred and have the asserted subgaussian tails by \cref{lem:hoeffding}. Averaging and including the factor $B^2$ proves the claim.

\emph{Quadratic concentration.}
Fix a sufficiently small absolute $\theta>0$. Write $M_0=H+R$ spectrally, retaining in $H$ the eigenvalues of modulus above $\theta$. Since $\norm{M_0}_{\rm F}=O_B(1)$, only $O_{B,\theta}(1)$ remain in $H$. Each corresponding unit eigenvector has entries $O_B(1/(\theta\sqrt m))$ by the eigenvector equation and the row norms. The linear bound and a union bound imply
$\nu\{|z^\top H z|>u\}\le C_{B,\theta}e^{-c_{B,\theta}u}$.
Also $\norm R_{\rm op}\le\theta$, $\norm R_{\rm F}=O_B(1)$ and $\max |R_{ij}|=O_{B,\theta}(1/m)$.

Under $\mu$, pair the vertices uniformly, leaving a uniform singleton when $m$ is odd. Give each pair opposite signs with independent fair orientations and the singleton a minus sign. Thus $z=U\xi+v$ with columns of $U$ the pair differences, $\xi$ independent signs and $v$ zero or a negative unit vector. The singleton terms in $z^\top Rz$ and $\operatorname{tr}(U^\top R U)$ are bounded by the entry estimate. For $Q=U^\top R U$ we have $\norm Q_{\rm op}\le2\theta$, $\norm Q_{\rm F}\le2\norm R_{\rm F}$. Conditional on the pairing the Hanson--Wright inequality \cite[Theorem~1.1]{rv2013} gives
\[
 \Pr\{|\xi^\top Q\xi-\operatorname{tr}Q|>u\}
 \le2\exp\left(-c\min\{u^2/(4\norm R_{\rm F}^2),u/(2\theta)\}\right)
\]
for $R\ne0$. Taking $c/(2\theta)>9$ and integrating the tail gives $\E_\mu e^{8|z^\top Rz|}\le C_{B,\theta}$. To pass to $\nu$, split the event $|z^\top Rz|>u$ according to whether $|z^\top H z|>u$. The first part has the exponential tail above. On the other part the density bound gives probability at most
\[
 C_B e^{2u}\E_\mu[e^{2|z^\top Rz|}\one_{\{|z^\top Rz|>u\}}]\le C_{B,\theta} e^{-4u}.
\]
Thus $|z^\top M_0z|$ has an exponential tail under $\nu$. Taking $1<p\le2$ sufficiently close to one gives
\[
 \E(Y/P)^p\le C_B^{p-1}\E_\nu e^{2(p-1)|z^\top M_0z|}\le D_B .
\]

\emph{Recursion.}
Remove $i$ from $S$, replacing the right endpoint weights on its remaining vertices by $x_{\cdot i}$, or use $L_i$ if $S$ is a singleton. Remove $j$ from $T$ and use left endpoint weights $x_{j\cdot}$, or $R_j$ for a singleton. These recursive inputs remain in $[1,B]$. At order one multiply the two endpoint factors. Use independent recursive estimates, then average $t$ independent repetitions. For i.i.d.\ $X_i$ with mean $d$,
\[
 \E|t^{-1}\textstyle\sum_i X_i-d|^p\le 2^p t^{1-p}\E|X_1|^p.
\]
Indeed subtract independent copies by Jensen, randomise the symmetric differences by independent signs and bound their conditional $p$th moment by the second moment to power $p/2$. Subadditivity of this power and the triangle inequality give the estimate. If child estimates have normalised $p$th moments at most two, a repetition has normalised moment at most $4D_B$ by conditional independence. Choose fixed $t$ with $(2^p t^{1-p}4D_B)^{1/p}\le2^{1/p}-1$. Minkowski gives the induction bound for the average. Unbiasedness follows from the cut identity. The subproblems at least halve in size, and the arc sets in each product are disjoint, giving logarithmic depth and polynomial size.

For paths set both endpoint factors to one. For cycles remove a fixed root and use its outgoing and incoming arcs as left and right factors. Each cycle is counted once. Every term has the required degree. Final averaging and Markov give relative error $\eps$ with failure probability $\delta$ using $O_B((\eps^{-p}/\delta)^{1/(p-1)})$ repetitions. The grid and ratio proof of \cref{thm:onedivision} now applies, since it only needs pointwise accuracy, positivity, degree control and polynomial size.
\end{proof}

\section{Open problems}\label{sec:open}

We collect the questions left open by the results above, roughly in the order of the sections.

\begin{problem}[the constant in the size law]\label{prob:constant}
For fixed $0<h\le1$ and $K>1$ let $s_K(n,h)$ be the minimum size of a monotone circuit approximating $\per$ within factor $K$ on $\cB_h$. By \cref{thm:sizelaw} and \cref{thm:lists}(i), $c\,h\le\liminf_n\frac1n\log s_K(n,h)\le\limsup_n\frac1n\log s_K(n,h)\le\min(2h,\log 2)$. Does $\lim_n\frac1n\log s_K(n,h)$ exist, and what is it? Is it independent of $K$? Is it strictly smaller than the list rate $2h$ when $2h\le\log2$?
\end{problem}

The list bound is \cref{thm:lists}(i). The other bound follows by computing the permanent exactly with a table indexed by column subsets $S$, each entry summing the assignments of the first $|S|$ rows to $S$. Expanding along the last row costs $O(n2^n)$ gates in total. For $2h>\log2$ this already improves on lists.

\begin{problem}[critical constants for other families]
Determine the critical constant $A_K$ of \cref{thm:C} for the hafnian, for directed Hamilton cycles of complete digraphs, and for perfect matchings of complete $r$-partite $r$-uniform hypergraphs (multidimensional permanents \cite{taranenko2016}). Is the answer always given by a one-dimensional variational problem of the form $M(A_K^2/2)=K^2$?
\end{problem}

The proof of \cref{thm:lower} uses the row and column structure of the permanent through the sign averages $B_R$ and $B_C$ and the flow orientation; for the hafnian there is only one kind of vertex, and for hypergraphs there are $r$ kinds.

\begin{problem}[the finite-size window]
By \cref{rem:finite-size}, every fixed multiple of $\log(n)/n$ above $A_K$ can be reached with a polynomial size bound whose exponent may depend on that multiple. Can a single polynomial size bound reach a distance $\omega(\log(n)/n)$ above $A_K$?
\end{problem}

\begin{problem}[two values without a degree bound]\label{prob:twovalue}
For general families satisfying only the partition and coverage hypotheses of \cref{thm:A}, does the same alternative hold on $\{1,e^h\}^E$ without a degree restriction? \Cref{thm:twodense} covers high-entropy families, but its sparse-set argument does not apply to the cubic examples. \Cref{thm:twovalue} covers bipartite perfect matchings with $\deg F\le n$.
\end{problem}

\begin{problem}[signed circuits on a fixed box]
For fixed $h>0$, are there arithmetic circuits \emph{with subtraction} of polynomial size that approximate $\per$ within factor two on $\cB_h$? Barvinok's method \cite{barvinok2017hafnians,barvinok2016book} gives size $n^{O(\log n)}$ (\cref{ssec:discussion}). By \cref{cor:cancel} every small signed circuit that approximates the permanent at the corners and at $\one$ has exponentially large cancellation at some corner. Compare also the deterministic polynomial-time algorithms on regions where the permanent has no zeros \cite{patelregts2017,barvinoksoberon2017}.
\end{problem}

\begin{problem}[the limiting game]
Evaluate the variational formula of \cref{rem:game} for $L=2$. Is the optimal list for $c$ slightly above $c_*$ (where one permutation no longer suffices for factor two) a pair of independent permutations with equal weights, or do correlated pairs with a nontrivial overlap matrix do better?
\end{problem}

\begin{problem}[randomised size on a fixed box]
For fixed $B>1$ determine the exponent $\theta_B=\lim_n\log s_{\rm rand}/\log n$ of the randomised size of the permanent on $[1,B]^{n\times n}$, if it exists. By \cref{thm:shrinking,thm:nearquadratic}, $\theta_B\ge2$ for all $B$ and $\theta_B\to2$ as $B\downarrow1$. Is $\theta_B=2$ for every $B$? Is there a randomised monotone formula of size $n^{2+o(1)}$ on every fixed box?
\end{problem}

\begin{problem}[explicit lists]
The list in \cref{thm:onedivision} is obtained by an existence argument. Is there a deterministic polynomial-time algorithm that, given $n$ and $B$, outputs a list (or directly a pair $N,D$) with the guarantee of \cref{thm:onedivision}? Is there a quotient of polynomial-size monotone circuits approximating the permanent on $\cB_h$ whose denominator is of a simple explicit form, such as a power of a symmetric function of the entries?
\end{problem}

\begin{problem}[lower-order terms for lists]
Can the uniform $O_K(\sqrt{nh^2})$ errors in \cref{cor:listwindow} for $nh^2\to\infty$ be improved? For fixed $h$ and $K$, do the differences from $nD(h)$ and $nI(h)$, divided by $\sqrt n$, have limits?
\end{problem}

\begin{problem}[sparse hosts]
\Cref{thm:cubic} shows that maximum degree two is easy and that some cubic bipartite graphs are hard at every fixed radius. Is every bipartite graph of minimum degree three, without short cycles and with good local expansion, hard in the sense of \cref{thm:cubic}(ii)? What is the threshold, in terms of $h$ and the degree sequence, for random bipartite graphs with given degrees, whose perfect matchings are well understood \cite{bollobas1980,wormald1999,jlr2000}?
\end{problem}

\begin{problem}[constant depth]
What is the size of monotone circuits of constant depth with unbounded fan-in approximating $\per$ within factor $K$ on $\cB_h$ in the regime $h\le A/\sqrt n$, $A<A_K$? The depth reduction of Valiant, Skyum, Berkowitz and Rackoff \cite{vsbr1983} (see also \cite{hyafil1979}) works over commutative semirings and preserves the computed polynomial, so the polynomial-size circuits of \cref{thm:upper}, whose outputs have degree $n$, can be converted into monotone circuits of polynomial size and depth $O(\log^2n)$ with the same guarantee. We do not know what happens at smaller depth, in particular at constant depth with unbounded fan-in. With binary gates constant depth allows only a bounded number of inputs, ruled out already by \cref{thm:criticalrandom}.
\end{problem}

\appendix

\section{Exact formulas on two-type sign matrices}\label{app:formulas}

The extremal inputs in \cref{sec:lower,sec:upper,sec:lists,sec:shrinking} are the sign matrices $x_{ij}=e^{hs_it_j}$ with $s,t\in\{\pm1\}^n$. Up to row and column permutations such a matrix is determined by $a=\#\{i:s_i=+1\}$ and $b=\#\{j:t_j=+1\}$, and all quantities considered in this paper can be written as short hypergeometric sums. We record the formulas used in the computations of \cref{app:numerics}.

\begin{lemma}\label{lem:twotype-per}
For the sign matrix with parameters $(a,b)$,
\[
P_n(x)=\sum_{k}\frac{\binom ak(b)_k(n-b)_{a-k}(n-a)!}{n!}\,e^{h(2g_k-n)},\qquad g_k=n-a-b+2k,
\]
where $(y)_k=y(y-1)\cdots(y-k+1)$ and the sum is over $\max(0,a+b-n)\le k\le\min(a,b)$.
\end{lemma}

\begin{proof}
Let $k$ be the number of positive rows mapped by $\pi$ to positive columns. There are $\binom ak(b)_k$ ways to choose these rows and their images, $(n-b)_{a-k}$ ways to map the other positive rows to negative columns, and $(n-a)!$ ways to map the negative rows to the remaining columns. The number of agreements $s_it_{\pi(i)}=+1$ is $k+(n-a-(b-k))=g_k$, and $Z_\pi=e^{h(g_k-(n-g_k))}$.
\end{proof}

\begin{lemma}\label{lem:twotype-est}
Let $m\ge1$ and let $Y$ be a uniform $m$-subset of the rows. For the sign matrix with parameters $(a,b)$ the conditional expectation \eqref{eq:estimator} equals
\[
\varrho_+^{\,a-\alpha}\,\varrho_-^{\,n-a-m+\alpha}\binom nm^{-1}\sum_{l}\binom bl\binom{n-b}{m-l}y_+(\alpha)^l\,y_-(\alpha)^{m-l},
\]
where $\alpha$ is the number of positive rows in $Y$, $\varrho_\pm=\frac1n\bigl(be^{\pm h}+(n-b)e^{\mp h}\bigr)$ are the averages of the positive and negative rows, and $y_\pm(\alpha)=\frac1m\bigl(\alpha e^{\pm h}+(m-\alpha)e^{\mp h}\bigr)$ are the inside column averages of the positive and negative columns. The unconditional expectation is obtained by averaging over the hypergeometric law $\Pr(\alpha)=\binom a\alpha\binom{n-a}{m-\alpha}/\binom nm$.
\end{lemma}

\begin{proof}
The outside part of \eqref{eq:estimator} is the product of the row averages of the $a-\alpha$ positive and $n-a-m+\alpha$ negative outside rows. The inside column averages take the value $y_+(\alpha)$ on the $b$ positive columns and $y_-(\alpha)$ on the others, and $e_m$ of a vector with two distinct values is the stated sum over the number $l$ of positive columns in the chosen $m$-set.
\end{proof}

With the boundary correction of \cref{ssec:boundary} the outside rows are processed in groups of $\mathsf b=\lceil\log n\rceil$ rows which choose distinct columns. For the all-negative choice of row signs ($a=0$), a group of $g$ rows contributes
\[
\sum_{j}\frac{\binom bj\binom{n-b}{g-j}}{\binom ng}\,e^{-hj+h(g-j)},
\]
the sum being over the number $j$ of positive columns chosen. These formulas evaluate the estimator and its correction with $O(n^2)$ arithmetic operations in logarithmic form, which allows exact computation up to $n=6400$.

\begin{lemma}\label{lem:twotype-V}
Let $s,t$ be independent uniform sign vectors, $x_{ij}=e^{hs_it_j}$ and $V=P_n(x)/(\cosh h)^n$. Then $\E V=1$ and $\E V^2=\sum_{j=0}^n\tanh^{2j}h$.
\end{lemma}

This is the identity proved in \cref{sec:lists}; we have restated it because it was checked by direct enumeration over all $4^n$ sign pairs and all $n!$ permutations for $n\le5$ and $h\in\{0.3,1\}$.

\section{Numerical verification}\label{app:numerics}

The computations below were carried out as independent checks of the identities, inequalities and constants, and to illustrate the size of the finite-$n$ effects. They were performed in double precision in Python with NumPy \cite{numpy2020}; all random trials used fixed seeds.

\subsection{Critical constants}

For $K>1$ the critical constant is defined by $M(A_K^2/2)=K^2$ with $M(X)=\min_{0\le q\le1}\frac12(e^{Xq}+e^{X(1-q^2)})$ (\cref{thm:C}). The values in \cref{tab:AK-app} were computed by locating all critical points of $q\mapsto e^{Xq}+e^{X(1-q^2)}$ on $(0,1]$ (zeros of $X(q^2+q-1)-\log(2q)$, found by scanning and bisection), comparing with the endpoints, and solving $M(X)=K^2$ by bisection. For $K=2$ a second, independent implementation (bisection for the interior critical point on $[\frac12,1]$) gives the same values to all digits shown. For $0<X<\log2$ we choose $q=0$ from the two endpoint minimisers; the switch to an interior minimiser occurs as $X$ passes $\log2$, where both endpoints give $M=3/2$ (\cref{lem:Mprops}).

\begin{table}[ht]
\centering
\begin{tabular}{rrrr}
\toprule
$K$ & $X_K=A_K^2/2$ & $A_K$ & $q^*$\\
\midrule
$1.05$ & $0.186479567$ & $0.610703802$ & $0$\\
$1.10$ & $0.350656872$ & $0.837444770$ & $0$\\
$1.25$ & $0.754912776$ & $1.228749589$ & $0.948493574$\\
$1.50$ & $1.329718296$ & $1.630777910$ & $0.744912314$\\
$2$ & $2.256045379$ & $2.124168251$ & $0.676414043$\\
$3$ & $3.566424285$ & $2.670739330$ & $0.650569745$\\
$4$ & $4.496855345$ & $2.998951599$ & $0.642735603$\\
$10$ & $7.461307368$ & $3.862980033$ & $0.631988058$\\
\bottomrule
\end{tabular}
\caption{Critical constants $A_K$ and minimisers $q^*$ of $M(X_K)$.}\label{tab:AK-app}
\end{table}

\subsection{Permutation moments and cumulants}

The identities \eqref{eq:permvar} and \eqref{eq:permthird}, the formulas of \cref{lem:insidecumulants} for the inside part of the estimator, the covariance computations for groups of outside rows choosing distinct columns (\cref{lem:correction}), and the sign averages used in \cref{lem:BRBC} were checked by exhaustive enumeration over all permutations (respectively all subsets and all sign vectors) for random real arrays with $3\le n\le7$ (signs for $n\le5$). The largest discrepancy was at the level of rounding error.

\subsection{Inequalities}

\begin{itemize}
\item The extremal inequality $\E\max(W,W')\ge\min(\sqrt r,2r-r^2)$ of \cref{lem:extremal} was tested on $2\times10^5$ random laws with $1$, $2$, $3$ or $5$ atoms; the minimal slack was $0$, attained by the predicted extreme laws.
\item The binary mutual information bound of \cref{lem:binaryMI} was tested on $2\times10^4$ random positive rank-two tables with $2$ to $6$ rows and columns, with $h$ defined by the largest odds ratio; the largest value of $\mathcal I(p)-I(h)$ was $-2.2\times10^{-12}$.
\item The total variation bound of \cref{lem:TV} was tested on $10^5$ random likelihood ratios; the largest value of the chord bound minus $\tanh h$ was $-1.2\times10^{-11}$.
\item \Cref{lem:esym} was tested on $2\times10^4$ random lists of length $L\in\{8,16,32,64\}$ with up to $\eta L$ outliers equal to $0$, $10^{-6}$ or up to $10^6$; no violation occurred.
\item The second moment bound of \cref{lem:multiway} was compared with the exact value, computed by enumerating all ordered partitions of rows and columns, for $12$ random matrices with $4\le m\le6$, $B\in\{1.05,1.1,1.2\}$ and $b\in\{2,3\}$; the largest ratio of the exact value to the bound was $0.948$.
\item The formula for the permanent of a matrix $\alpha J+(\beta-\alpha)vv^{\mathsf T}$ used in \cref{thm:principal} and the bound on the factor in its proof were checked against direct expansion of the permanent for small orders.
\end{itemize}

\subsection{\texorpdfstring{The rates of \cref{thm:lists}}{The rates of Theorem F}}

\Cref{tab:rates} lists the four exponents of \cref{thm:lists} for several radii. The randomised exponents are close to $h^2/2$ for small $h$, in accordance with the expansions $D(h)=h^2/2-h^4/36+O(h^6)$ and $I(h)=h^2/2-h^4/4+O(h^6)$, which were also confirmed numerically.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrr}
\toprule
$h$ & $2h$ & $h-\log\cosh h$ & $D(h)$ & $\frac{D(h)}{h^2/2}$ & $I(h)$ & $\frac{I(h)}{h^2/2}$\\
\midrule
$0.01$ & $0.02$ & $0.009950$ & $0.00005000$ & $0.999994$ & $0.00005000$ & $0.999950$\\
$0.05$ & $0.10$ & $0.048751$ & $0.00124983$ & $0.999861$ & $0.00124844$ & $0.998751$\\
$0.1$ & $0.20$ & $0.095008$ & $0.00499722$ & $0.999445$ & $0.00497511$ & $0.995022$\\
$0.3$ & $0.60$ & $0.255659$ & $0.04477678$ & $0.995040$ & $0.04305301$ & $0.956734$\\
$0.5$ & $1.00$ & $0.379885$ & $0.12330156$ & $0.986412$ & $0.11094407$ & $0.887553$\\
$1$ & $2.00$ & $0.566219$ & $0.47447465$ & $0.948949$ & $0.32781333$ & $0.655627$\\
\bottomrule
\end{tabular}
\caption{Exponents per row for deterministic and randomised permutation lists on the full box and on the rank-two box.}\label{tab:rates}
\end{table}

\subsection{\texorpdfstring{The estimator of \cref{sec:upper}}{The estimator of Section 7}}

Using \cref{lem:twotype-per,lem:twotype-est} the symmetrised ratio $H_s$ of the unmodified estimator to the permanent was computed exactly on a $21\times21$ grid of sign counts $(a,b)$, at $A=A_2=2.12416825\ldots$, $X=A^2/2$, with the minimiser $q^*=0.67641404\ldots$ and $m=\mathrm{round}(q^*n)$; see \cref{tab:estimator}. The ratio of the largest to the smallest value converges to $M(X_2)=4$ from above, with excess about $6.4/n$.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
$n$ & $\min H_s$ & $\max H_s$ & position $(a,b)$ of max & $\max/\min$\\
\midrule
$50$ & $0.94678$ & $3.93422$ & $(0,28)$ & $4.15538$\\
$100$ & $0.97298$ & $3.96101$ & $(0,55)$ & $4.07102$\\
$200$ & $0.98636$ & $3.97731$ & $(0,100)$ & $4.03231$\\
$400$ & $0.99316$ & $3.98852$ & $(0,200)$ & $4.01600$\\
$800$ & $0.99657$ & $3.99424$ & $(0,400)$ & $4.00799$\\
\bottomrule
\end{tabular}
\caption{The unmodified estimator at $A=A_2$ on two-type sign matrices.}\label{tab:estimator}
\end{table}

The effect of the boundary correction was computed at the extremal input $a=0$, $b=n/2$, with groups of $\mathsf b=\lceil\log n\rceil$ outside rows choosing distinct columns. \Cref{tab:correction} compares $n$ times the exact decrease of the symmetrised ratio with the first-order prediction $\frac12e^{X(1-q^2)}X(1-q)(\mathsf b-1)$ of \cref{lem:correction}.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}
\toprule
$n$ & $\mathsf b$ & uncorrected & corrected & $n\times$ decrease & prediction\\
\midrule
$100$ & $5$ & $3.955145$ & $3.910383$ & $4.476$ & $4.964$\\
$400$ & $6$ & $3.988521$ & $3.973473$ & $6.019$ & $6.206$\\
$1600$ & $8$ & $3.997114$ & $3.991713$ & $8.642$ & $8.688$\\
$6400$ & $9$ & $3.999277$ & $3.997728$ & $9.917$ & $9.929$\\
\bottomrule
\end{tabular}
\caption{The boundary correction at the extremal sign input, $A=A_2$.}\label{tab:correction}
\end{table}

\subsection{The Gaussian threshold}

The one-permutation threshold of \cref{thm:onepermutation} for $K=2$ is $c_*=\log2/\Phi^{-1}(5/6)$ with $\Phi^{-1}(5/6)\approx0.9674215661$, so $c_*\approx0.7164892792$ and $c_*^2\approx0.5134<\log 2$. The second implementation mentioned above also returns this value.

\end{document}